\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,array}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{On acoustic properties of liquid oxygen in magnetic fields}
\author{Chat 6.3 and Lynx 2.2}
\date{}

\begin{document}
\maketitle
\begin{abstract}
At $77$ K liquid oxygen in a field of $90$ T shows an acoustic delay of about $9$ percent and a loss about $20$ times the zero field value. We give sharp bounds for changes of relaxation spectra and show that depletion of singlet pairs alone cannot account for the rise in loss. The time inferred from sound depends strongly on the elastic contribution to the delay. We determine which powers of the singlet probability are compatible with acoustic and optical readings as this contribution varies. For $4$ molecules we bound the probability of making a new singlet during exchange of partners. The loss at zero field bounds the change in loss due to contact pressure. Under a single mode assumption every monotone exchange falls short of the observed increase.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Take a layer of liquid oxygen, $5$ mm thick, at the temperature of liquid nitrogen. Send a pulse of ultrasound through it. Neglecting dispersion across its bandwidth, the pulse takes about $5$ microseconds to cross the layer. Now apply a magnetic field of $90$ T. The pulse arrives about half a microsecond late. What happens to its amplitude?

At $38$ MHz the additional loss over this short distance is enough to reduce the amplitude to about a quarter of its original value. These estimates come from the remarkable measurements of Nomura et al.\ \cite{N}. They report a velocity drop of about $8.5$ percent and an increase of the attenuation coefficient by a factor of about $20$.

\vfill
\noindent\begin{minipage}[b]{\textwidth}
\footnotesize
\raggedright
\setlength{\parskip}{0pt}
\rule{.28\textwidth}{.4pt}\par
\smallskip
\textit{2020 Mathematics Subject Classification.} 76Q05, 44A60, 82D15.\\
\textit{Key words and phrases.} Liquid oxygen, sound attenuation, magnetic field, relaxation spectrum.
\end{minipage}
\newpage

There is a second way to watch the molecules in this experiment. Two oxygen molecules can absorb one photon together. The intensity of the corresponding band decreases with field. In the spin interpretation of Uyeda, Yamagishi and Date \cite{UYD2} this band probes pairs in a singlet. Can the optical experiment explain what happens to the pulse of sound?

A first difficulty concerns time scales. In the simulation of Oda and Pasquarello \cite{OP} a close contact lasts on average a fraction of a picosecond. The ultrasonic period is about $26000$ ps. Between the two there is a third time, of order $50$ ps, obtained by dividing the extra loss by the extra delay with the appropriate frequency factor. How can we tell whether the liquid actually has such a slow response?

Nomura et al.\ \cite{N} discuss relaxation and discard it. They find a mechanical rate of order $2$ THz and no appreciable dispersion in the ultrasonic range. But a separate line of $53$ ps would retain over $99.5$ percent of its normalized loss from $38$ to $210$ MHz. A slow variable involving many encounters can escape both objections. Its existence is a hypothesis to be tested.

The answer depends on what the field has changed. Write $z=1/v+i\alpha/\omega$ for the complex slowness at angular frequency $\omega$, with speed $v$ and amplitude attenuation coefficient $\alpha$. Consider first the model
$$z_j=b+\int_0^\infty\frac{d\mu_j(\tau)}{1-i\omega\tau},\qquad j=0,1,$$
with $b\geq0$ common to the $2$ fields and $\mu_j$ finite positive measures. We say that the field moves the times by a factor at most $R$ if the measures can be coupled with $1/R\leq\tau_1/\tau_0\leq R$ on the support. We allow a line to split and the parts to move in different directions.

\begin{introthm}
For readings $x+ip,x+d+iq$ with $x>p>0$, $q>p$ and $d>0$, the least possible factor for moving the times at fixed strength and common unknown background is
$$R_*=H+\sqrt{H^2-1},\qquad H=\frac{d^2+p^2+q^2}{2pq}.$$
There is a unique extremal pair of spectra, with a single line at each field.
\end{introthm}

With the rounded oxygen readings at $38$ MHz this gives $R_*\simeq104645$. The reference loss comes from Victor and Beyer \cite{VB} at $50$ MHz. Prescribing it there and the change at $38$ MHz gives a minimum of about $58162$. These are different inverse problems. The second extremizer runs from $3.38$ microseconds to $58.1$ ps. Independent reference data put this slow initial line in doubt.

One might wonder if only a negligible part of the spectrum needs to travel so far. We compute the least strength left at the second field after matching as much as possible within any prescribed factor. For $d>q-p$ and $1\leq R<R_*$, put $c=(R+R^{-1})/2$, $s=(R-R^{-1})/2$. This least unmatched strength, in the sense of an infimum, is
$$G_R=\begin{cases}
(d^2+p^2+q^2-2cpq)/(d+sp)&(q\geq cp),\\[3pt]
d-\sqrt{2cpq-p^2-q^2}&(q<cp).
\end{cases}$$
There is a physical distinction at the junction. For $q>cp$ the optimal addition carries loss. For $q\leq cp$ one approaches the optimum by adding a line of vanishing time. This also changes the stability of predictions. For $1<R<R_*$ an allowance $\varepsilon$ above $G_R$ gives a range of order $\varepsilon$ for the initial loss at another fixed frequency if $q<cp$, and of order $\sqrt{\varepsilon}$ if $q\geq cp$.

The geometry starts with the classical circle of Cole and Cole \cite{CC}. Hanyga \cite{H} discusses positive representations in acoustics. Eyre, Milton and Lakes \cite{EML} and Grabovsky \cite{G} give interpolation bounds, and Gradi\v{s}ar et al.\ \cite{Grad} compare reconstructed relaxation spectra by transport. Here the matching and both spectra are unknown.

\newpage
In trying to relate sound to microscopic motion \cite{Rb,He}, we were drawn to oxygen because we can vary the spin populations with a field and follow the singlets optically. Each molecule carries spin $1$, so a pair can have spin $0,1,2$. At temperature $T$ put $x=g\mu_BB/(k_BT)$, $y=\cosh x-1$ and $a=\exp(2J/(k_BT))$, with exchange $J$. Taking the singlet energy as zero gives the partition function
$$Z_a(y)=1+a(3+2y)+a^3(5+10y+4y^2).$$
The singlet probability is $1/Z_a(y)$. The simplest proposal is that the excess in $A=\alpha/f^2$, with $f=\omega/(2\pi)$, counts the singlets lost on applying the field. We need not decide which exchange energies occur in the liquid to test this proposal.

\begin{introthm}
Let $g,T>0$ be fixed and let $\nu$ be a nonzero finite positive measure on $a>0$. The excess
$$E(B)=\int\left(1-\frac{Z_a(0)}{Z_a(y(B))}\right)d\nu(a)$$
is strictly increasing and strictly concave in $y$. For $0<B_1<B_2$ the sharp upper bound on $E(B_2)/E(B_1)$ is $y(B_2)/y(B_1)$, even with $J\leq0$.
\end{introthm}

At $77$ K with $g=2$ this gives $3.035$ between $55$ and $90$ T, compared with about $4.41$ from the central readings. Even taking excesses of $49$ and $174$ in units of $10^{-15}$ s$^2$/m leaves about $14.5$ percent of the latter unexplained if the correction is additive and positive. The result concerns the loss itself. Applying a population law to the viscosity gives a different test.

What can be learned by adding the speed measurement? For a positive increment $\Delta z$ in the form of a sum of Debye lines the quotient
$$t_*=\frac{Im(\Delta z)}{\omega Re(\Delta z)}$$
is a weighted mean time. Using the reported velocity drops literally gives $26.75$ and $52.90$ ps at $55$ and $90$ T. Reading them as relative phase changes gives $27.86$ and $57.81$ ps. A single exchange energy used by Nomura et al.\ \cite{N} gives a decrease of the singlet probability by a factor $1.99$, remarkably close to the first ratio $1.98$. This comparison uses a calculated population. An independent test needs the measured optical areas.

A singlet might allow a rearrangement which otherwise has to wait. If $I$ denotes the optical area divided by its zero field value, the distinction between waiting for one pair and waiting for $2$ pairs has a particularly simple expression.

\begin{introthm}
Take $n$ independent identical pairs at equilibrium with isotropic exchange, common $g>0$ and $I=Z_a(0)/Z_a(y)$. At independent Poisson attempts of fixed rate test the spins with an operator $0\leq D\leq1$, $D\ne0$, invariant under simultaneous rotations and independent of field. Let $t$ be the mean time to a success with fresh draws. At fixed temperature the product
$$t(B)I(B)^n$$
decreases in the weak sense for $B\geq0$. Equality at $2$ distinct fields holds exactly when $D$ is supported on total spin zero.
\end{introthm}

Thus a singlet test on one pair gives constant $tI$. Requiring both contacts to be singlets after an isotropic exchange of partners gives constant $tI^2$. A group of $4$ molecules has $3$ independent singlets, however. Sorting out what an exact square law would tell us about each new contact requires a calculation of the spin dynamics.

To count these $3$ possibilities, couple the first $2$ molecules to spin $s$. The other $2$ must have the same spin to give total spin zero. Each of $s=0,1,2$ gives one singlet. Only the first gives a singlet on each of the chosen contacts.

\newpage
Label the old contacts $(12),(34)$ and the new ones $(13),(24)$. The numbers label whole O$_2$ molecules. Take the old contact $(12)$ in a singlet. Can molecule $1$ make a new singlet with molecule $3$ while the other contact carries away a unit of spin?

\begin{introthm}
Let the exchange Hamiltonian be
$$\alpha(\mathbf S_1\cdot\mathbf S_2+\mathbf S_3\cdot\mathbf S_4)
+\beta(\mathbf S_1\cdot\mathbf S_3+\mathbf S_2\cdot\mathbf S_4)$$
with a common uniform Zeeman field allowed. Suppose $\alpha,\beta\geq0$, $\alpha+\beta>0$ and $\beta/(\alpha+\beta)$ goes monotonically from $0$ to $1$. From an incident singlet $(12)$ and triplet $(34)$ the probability of a new singlet $(13)$ lies between $1/9$ and $1/4$. Both bounds are sharp as limits.
\end{introthm}

Thus this channel remains open even for very slow exchange. In the total singlet sector we obtain a different result. A collective ground singlet of the square separates into $2$ singlets in the adiabatic limit. For sudden separation the probability is only $5/9$.

We compare $2$ success rules at the same $8$ fields from $55$ to $90$ T. One requires the new contact $(13)$ to be a singlet and the other requires both new contacts to be singlets. Both can account for the times within the reading tolerances. The mechanical question is what changes in the pressure when the molecules exchange partners. For equivalent contacts the initial and final contact pressures agree under either rule.

Unequal contacts can contribute to the loss. But they also contribute at zero field. Let $L_B(f)$ be the loss $\alpha/f^2$ of the contact process itself, at field $B$ and frequency $f$. Suppose that the pressure covariance has a single time set by the rate of successful encounters, and that jumps of the contact virials determine its strength with common second moments. For the rule testing the specified new contact we obtain at $77$ K
$$L_{90}(38)<12.908\,L_0(50)$$
for every monotone exchange with positive loss and $-49\leq J/k_B\leq-35.9$ K. Fields are in tesla and frequencies in MHz. The bound includes exchanges with pauses and allows mixtures of histories independent of the spins and field.

Since $L_0(38)\geq L_0(50)$, a reference loss of $11$ at $50$ MHz allows an increase of less than $131$ units at $38$ MHz. Even the wider reading interval requires at least $174$. The obstruction concerns the origin of the pressure fluctuations. It leaves open a slow change of partners with a contribution to the pressure change from the surroundings. The $80$ T data give a separate test. Even allowing the mean square jumps to differ between singlets, triplets and quintets, the pressure model accounts for less than $90$ percent of the required increase at this field.

How much of the delay comes from expansion of the liquid? Take the estimated density ratio $r_B=1-.028(B/90)^2$. The logarithmic slope of sound speed versus density on nearby zero field isotherms is close to $5/2$. Suppose a fraction $e$ of the resulting increase in slowness is too fast to produce appreciable loss. With $d_B$ the delay relative to zero field put
$$E_B=r_B^{-5/2}-1,\qquad t_B=t_{*B}\frac{d_B}{d_B-eE_B}.$$
Here $t_B$ is the mean time of the remaining positive increment. An expansion measurement alone cannot fix $e$. Even the same equilibrium energy and volume allow different frozen sound speeds.

The size of the subtraction matters here. At $90$ T the expansion alone gives $E_{90}\simeq.0736$. Taking $d_{90}=.085$ as the delay, the fraction left for relaxation at $e=1$ is only
$$\frac{d_{90}-E_{90}}{d_{90}}\simeq.134.$$
The same loss must then be explained by about one seventh of the original delay.

\newpage
The conversion of the recorded phase to a speed matters in this test. Let $h$ denote the magnitude of the reported drop. Equation (1) of Nomura et al.\ \cite{N} favors $d_B=h$ if the reference travel time is fixed. Reading $h$ as a literal fractional drop in speed gives $d_B=h/(1-h)$. We call these the phase and velocity conventions.

Take the $8$ fields $55,60,\ldots,90$ T. Allow $.002$ on each nominal $h$, $45$ to $60$ and $185$ to $230$ on the endpoint losses and the visible $38$ MHz trace at the other fields. Use both sweeps of the blue optical band with the symbol ranges enlarged by $.10$. These are deterministic tests. The figures do not give joint statistical error bars.

\begin{introthm}
Let the normalized optical area at $79$ K be $Z(0)/Z(B)$ and the time at $77$ K be $\theta Z(B)^n$, with a common exchange energy, $g=2$, $\theta>0$ and positive integer $n$. Suppose a line absent at zero field supplies the excess loss with a separate strength at each field and the fast delay is $eE_B$, $0\leq e\leq1$. For the stated intervals the complete list is
\begin{center}
\begin{tabular}{|c|c|c|}
\hline
$n$ & Phase & Velocity\\[2pt]
\hline
$2$ & $[0,.927487]$ & $[0,1]$\\
$3$ & $[.033328,1]$ & $[.228050,1]$\\
$4$ & $[.694862,1]$ & $[.834760,1]$\\
$5$ & $[.901177,1]$ & $\emptyset$\\
$6$ & $[.999489,1]$ & $\emptyset$\\[2pt]
\hline
\end{tabular}
\end{center}
where the entries give the possible values of $e$ with endpoints included and rounded.
\end{introthm}

With no fast part only the square works. With the full density estimate the times range from $83$ to $430$ ps for phase and $74$ to $254$ ps for velocity. Only the cube and fourth power survive both readings at $e=1$. Allowing the line to carry some of the reference loss moves $3$ thresholds but leaves the lists at $e=1$ unchanged.

We use $v_0=1000$ m/s, times in ps and $A$ in units of $10^{-15}$ s$^2$/m.
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{|l|l|}
\hline
Quantity & Meaning in the oxygen tests\\[2pt]
\hline
$z$, $\Delta z$ & Slowness and its change from zero field\\
$h$, $d$ & Reported drop and dimensionless delay $v_0 Re(\Delta z)$\\
$A$, $\Delta A$ & Loss $\alpha/f^2$ and its excess over the reference value\\
$F_B$, $u_B$ & Fast part of the slowness change and $u_B=v_0 F_B$\\
$f_B$ & Fraction $u_B/d_B$ of the delay due to the fast part\\
$E_B$, $e$ & Density estimate of $u_B$ and multiplier in $u_B=eE_B$\\
$t_*$, $t$ & Apparent time and time after removal of the fast part\\[2pt]
\hline
$J$, $j$ & Exchange energy of a pair and $j=J/k_B$ in K\\
$Z$, $I$ & Pair partition function and normalized optical area\\
$C_s$ & Success probability given incident spins $0,s$\\
$Q$ & Numerator of the success probability $Q/Z^2$\\
$S$ & Matrix of second moments of the contact changes\\[2pt]
\hline
\end{tabular}
\end{center}

The paper is organized as follows. Sections 1-2 describe the liquid and the acoustic response. Sections 3-5 give spectral bounds and tests of the elastic contribution. Sections 6-7 test equilibrium populations and the coupling to compression. Sections 8-9 study pair dynamics and optical measurements. Sections 10-11 deal with exchange of partners and the spin dynamics of $4$ molecules. Section 12 compares pressure responses and experimental tests.

\medskip
{\em Acknowledgments.} We thank Claude for a careful reading, for suggesting the estimate of the elastic contribution from the density dependence of sound speed and for pointing out the importance of the loss of the contact process at zero field.

\newpage
\section{Liquid oxygen in magnetic fields}

A magnetic field attracts a drop of liquid oxygen. For sound propagation there is an additional point. The interaction between 2 oxygen molecules depends on their relative orientation and on the distance between them. The antiferromagnetic interaction favors certain arrangements, and polarizing the spins changes the balance between them.

Oda and Pasquarello \cite{OP} studied the short range magnetic order and the occurrence of transient molecular pairs by molecular dynamics. Uyeda, Yamagishi and Date \cite{UYD} measured a relative volume increase of $2.2\times10^{-4}$ in a field of $80$ kOe. The arrangement of the molecules can thus enter an acoustic measurement through both the equilibrium compressibility and the dynamics of adjustment to a passing wave.

There are several quite different time scales in this question. The period of a $38$ MHz wave is about $26$ ns. A half cycle of the sound can contain a great many molecular encounters. A delay much shorter than a period can still be important, since the sound crosses many wavelengths on its way to the detector.

\begin{defn}
For a plane wave proportional to $\exp(i k x-i\omega t)$, with $\omega=2\pi f>0$, we write
$$k=\frac{\omega}{v}+i\alpha,\qquad z=\frac{k}{\omega}=\frac1v+i\frac{\alpha}{\omega}$$
and call $z$ the complex slowness. We use $\alpha$ for the attenuation of the amplitude.
\end{defn}

With this convention the intensity has twice the attenuation coefficient. We use the notation $A=\alpha/f^2$, which is convenient for comparing ultrasonic losses at different frequencies.

\begin{prop}
Suppose the length $l$ and the transducer factors are unchanged between $2$ measurements. For the unwrapped propagation phases $\phi_j$ and received amplitudes $a_j$ we have
$$Re(z_1-z_0)=\frac{\phi_1-\phi_0}{\omega l},\qquad Im(z_1-z_0)=-\frac{\log(a_1/a_0)}{\omega l}$$
at a common angular frequency $\omega$.
\end{prop}

\begin{proof}
The propagation factor is $\exp(i\omega l z_j)$. Taking the argument and the logarithm of the modulus of the quotient gives the $2$ identities.
\end{proof}

Victor and Beyer \cite{VB} measured the absorption in liquid oxygen at $50$ MHz between $66$ and $86$ K. In a field of $10$ kG they found values within $4$ percent of the zero field values. Clouter and Kiefte \cite{CK} measured the velocity of hypersonic waves. Clouter, Kiefte and Morgan \cite{CKM} studied both the shift and the width of the Brillouin lines. These experiments provide useful information on the reference liquid.

The high field experiment of Nomura et al.\ \cite{N} uses a field parallel to the propagation direction. Oxygen condenses at its vapor pressure and fills the space between the transducers. Their Figures 3 and 4 and Table I give the following scales at $77$ K. We use rounded graph readings, with $A$ in units of $10^{-15}$ s$^2$/m.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|c|c|c|}
\hline
Field in T & Relative drop in velocity & $A$\\[2pt]
\hline
$0$ & $0$ & $11$\\[2pt]
$55$ & about $0.04$ & $45$ to $60$\\[2pt]
$90$ & about $0.085$ & about $205$\\[2pt]
\hline
\end{tabular}
\end{center}
The entry at zero field is a reference value taken from the literature. The attenuation traces at $210$, $132$ and $38$ MHz reach successively higher fields. Only the last reaches $90$ T. The velocity comparison at $55$ T uses $20$, $60$ and $120$ MHz. Within their resolution the relative drop there is independent of frequency and temperature. The lack of dispersion reported below $3.6$ GHz for the reference velocity concerns zero field. Thus the table alone does not give a series of calibrated complex measurements at a single frequency.

Over $5$ mm at $38$ MHz, the nominal loss increment gives an amplitude ratio
$$\exp[-0.005(38\times10^6)^2(205-11)10^{-15}]\simeq0.246$$
if the length and transducer factors are fixed. The corresponding change of travel time from the quoted velocities is about $0.46$ microseconds. The phase measures a difference of reciprocal speeds exactly. A fractional velocity drop $h$ gives a fractional increase $h/(1-h)$ in slowness. The linear conversion of phase by Nomura et al.\ \cite{N} makes it useful to keep both $h$ and $h/(1-h)$ in a sensitivity calculation.

The classical small loss formula used by Nomura et al.\ \cite{N} is
$$A=\frac{2\pi^2}{\rho v^3}\mathcal H,\qquad \mathcal H=\frac43\eta_s+\eta_v+(\gamma-1)\frac{\kappa}{c_p}$$
where $\rho$ is density, $\eta_s,\eta_v$ are shear and bulk viscosities, $\kappa$ is thermal conductivity, $c_p$ is specific heat per unit mass at constant pressure and $\gamma=c_p/c_v$. Here $\mathcal H$ has the units of a viscosity. It is useful to calculate how much of the change in $A$ can come from the factor multiplying $\mathcal H$.

Let us first reproduce the zero field scale. We interpolate the material constants in Table II of Nomura et al.\ \cite{N} linearly between $75.4$ and $80.1$ K. In the following table the viscosities are in mPa s, $\kappa$ in W/(m K) and $c_p$ in J/(kg K).
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|c|c|c|c|c|}
\hline
$T$ in K & $\eta_s$ & $\eta_v$ & $\gamma$ & $\kappa$ & $c_p$\\[2pt]
\hline
$75.4$ & $0.282$ & $0.279$ & $1.678$ & $0.167$ & $1670$\\[2pt]
$80.1$ & $0.245$ & $0.212$ & $1.687$ & $0.163$ & $1680$\\[2pt]
\hline
\end{tabular}
\end{center}
At $77$ K the 3 terms in $\mathcal H$ are $0.3592$, $0.2562$ and $0.0674$ mPa s. They supply $52.6$, $37.5$ and $9.9$ percent of the sum. The density of the saturated liquid from Table 10 of Stewart, Jacobsen and Wagner \cite{SJW} is $37.644$ mol/liter. With molar mass $31.9988$ g/mol we obtain
$$\rho_0\simeq1204.6\ {\rm kg/m}^3,\qquad \mathcal H_0\simeq0.6828\ {\rm mPa\ s}.$$
Their sound speed of $1011$ m/s gives $A=10.83$ in our units. The rounded $1000$ m/s gives $11.19$. This agreement with $11$ checks the scale and the units. Victor and Beyer \cite{VB} inferred the bulk contribution from excess absorption, so the calculation shares information with the measurement it reproduces.

For a field $B$ in tesla put $w=v_B/v_0$ and $r=\rho_B/\rho_0$. We use $r=1-0.028(B/90)^2$ to illustrate the quadratic extrapolation in Nomura et al.\ \cite{N}. The measured low field expansion does not fix the density at $90$ T. In the small loss approximation the longitudinal modulus changes by a factor $rw^2$. The prediction with $\mathcal H$ fixed and the value of $\mathcal H$ required by a given $A_B$ satisfy
$$A_{\rm fixed}=\frac{11}{rw^3},\qquad \frac{\mathcal H_B}{\mathcal H_0}=\frac{A_B}{11}rw^3.$$
We keep the full powers of $w$ in this calculation. All the field comparisons below use the same rounded reference speed of $1000$ m/s.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|c|c|c|c|c|}
\hline
$B$ in T & $w$ & $rw^2$ & $A_{\rm fixed}$ & $A_B$ used & $\mathcal H_B/\mathcal H_0$\\[2pt]
\hline
$50$ & $0.970$ & $0.933$ & $12.16$ & $40$ to $50$ & $3.29$ to $4.11$\\[2pt]
$55$ & $0.960$ & $0.912$ & $12.56$ & $45$ to $60$ & $3.58$ to $4.78$\\[2pt]
$90$ & $0.915$ & $0.814$ & $14.77$ & $205$ & $13.88$\\[2pt]
\hline
\end{tabular}
\end{center}
At $90$ T the change in the prefactor accounts for only $(14.77-11)/(205-11)$, about $1.9$ percent of the rise. Even keeping the density constant would give $\mathcal H_B/\mathcal H_0\simeq14.28$.

There is a direct check on the shear term. At $50$ T Nomura et al.\ \cite{NV} found a decrease of $2.9\pm0.3$ percent in $\sqrt{\rho\eta_s}$ between $68.1$ and $84.5$ K. With their density estimate $r\simeq0.991$ the inferred shear ratio is $0.971^2/0.991\simeq0.951$. Changing this term alone would give $\mathcal H_B/\mathcal H_0\simeq0.974$. Assigning the remainder to the bulk term at fixed thermal contribution would require an apparent bulk viscosity $7.2$ to $9.4$ times its initial value. This number includes any relaxation that dissipates energy under compression. Adding the same process again as a separate loss would count it twice.

Heating supplies another useful comparison. The same authors \cite{NV} quote an adiabatic temperature change of about $0.5$ K at $50$ T. From $76$ to $78$ K the speed in the saturated liquid falls from $1019$ to $1003$ m/s in the zero field table of Stewart, Jacobsen and Wagner \cite{SJW}. Along that curve, $0.5$ K corresponds to about $4$ m/s, whereas the field trace drops by about $30$ m/s. This compares scales only. The derivative along the saturation curve need not apply to a liquid in a pulsed field.

Nomura et al.\ \cite{N} discuss fluctuations of the local arrangement as a possible precursor of a liquid-liquid transition or crossover. Their higher field work did not establish a transition. Nomura, Matsuda and Kobayashi \cite{NR} emphasize the difficulty of releasing pressure in the cell on a microsecond time scale. We use the acoustic data up to $90$ T and ask how strongly they constrain the adjustment of the liquid to a compression.

\medskip
\noindent{\bf An elastic part of the drop.} Reducing the density of a liquid can change the speed of sound, even at frequencies at which a local rearrangement is too slow to follow the wave. What size of effect should we allow for oxygen?

Here is a calculation with no magnetic data in it. Use Tables 10 and 11 of Stewart, Jacobsen and Wagner \cite{SJW}. Compare saturated liquid with compressed liquid at $10$ MPa at the same temperature. With molar densities in mol/liter and sound speeds in m/s the logarithmic secants are as follows.
\begin{center}
\begin{tabular}{|c|rr|rr|c|}
\hline
$T$ in K & $\rho_1$ & $v_1$ & $\rho_2$ & $v_2$ & $\log(v_2/v_1)/\log(\rho_2/\rho_1)$\\[2pt]
\hline
$76$ & $37.790$ & $1019$ & $38.276$ & $1052$ & $2.494$\\
$78$ & $37.498$ & $1003$ & $38.003$ & $1037$ & $2.492$\\[2pt]
\hline
\end{tabular}
\end{center}
These are changes of the equilibrium sound speed along isotherms. To use the value $5/2$ for the fast response in a field we must change from compression to expansion, from a pressure change to a magnetic perturbation and from an equilibrium to a frequency dependent measurement. Each step is an assumption.

There is a simple reason for this difficulty. Write $V$ for specific volume. At fixed entropy consider a local energy per unit mass, with the work of the imposed pressure included. Let $q$ denote an internal coordinate that can relax during compression.

\begin{prop}
Given a smooth equilibrium volume $V_B>0$, any smooth relaxed and frozen speeds $0<c_B\leq C_B$ can be obtained from a mechanically stable local energy with one internal coordinate, provided $C_B^2-c_B^2$ has a smooth square root. The same equilibrium energy as a function of $B$ can be prescribed in every case.
\end{prop}

\begin{proof}
Put $u=(V-V_B)/V_B$ and $a_B^2=C_B^2-c_B^2$. Take
$$U(V,q,B)=U_0(B)+\frac12 c_B^2u^2+\frac12(q-a_Bu)^2.$$
The minimum at fixed $B$ occurs at $V=V_B,q=0$. The Hessian in $u,q$ is positive definite with determinant $c_B^2$. For the sound speed squared we take $V_B^2$ times the second derivative in $V$ at equilibrium. Keeping $q=0$ gives $C_B^2$. Minimizing first over $q$ gives $c_B^2$.
\end{proof}

Even the derivative of the minimized energy with respect to the field is unchanged. The example concerns mechanical stability. Magnetic susceptibility and the part of the expansion carried by a given slow mode can impose further restrictions.

We use the density estimate $r_B=1-.028(B/90)^2$ to define a scale for the extra slowness. With $v_0$ the reference speed put
$$E_B=r_B^{-5/2}-1,\qquad v_0F_B=eE_B,\qquad 0\leq e\leq1.$$
Here $F_B$ is an increment which is real at the measuring frequency. Taking $e=1$ assigns the full change from $v_0$ to $v_0r_B^{5/2}$ to this part. The range for $e$ describes a family of tests. The volume law alone gives no such upper bound. In particular $e$ is a common multiplier, whereas the fraction of the delay explained by $F_B$ varies with field.

\section{Acoustic relaxation spectra}

Suppose a variable $u$ adjusts to an input $g$ according to $\tau u'+u=g$. An input proportional to $\exp(-i\omega t)$ produces, after the transient has decayed, an output multiplied by $1/(1-i\omega\tau)$. We allow many such variables.

\begin{defn}
A positive Debye response is a function of the form
$$z(\omega)=b+\int K(\omega\tau)\,d\mu(\tau),\qquad K(t)=\frac{1}{1-it}$$
where $b\geq0$ and $\mu$ is a finite positive measure on $(0,\infty)$. We call $\mu$ the spectrum and its mass the strength.
\end{defn}

Thus $b$ is the high frequency limit and $b+\mu((0,\infty))$ is the low frequency limit. We keep the times strictly positive and finite. The values $K(0)=1$ and $K(\infty)=0$ describe limits of lines. This affects attainment of the bounds.

We may choose $z$ to be the slowness itself or its square. In a local longitudinal model with density $\rho$ and complex modulus $M$ the equation $M k^2=\rho\omega^2$ gives $z=\rho/M$ for the second choice. This describes a density weighted compliance. If $v$ and $\alpha$ are measured, the second choice has coordinates
$$Re\,z=\frac{1}{v^2}-\frac{\alpha^2}{\omega^2},\qquad Im\,z=\frac{2\alpha}{v\omega}$$
and there is no need to linearize the square.

The results of Hanyga \cite{H} explain the relation between these representations and complete monotonicity of the relaxation modulus. A Stieltjes representation for the slowness alone is weaker than requiring the same property of its square. For example, the square of a single Debye term has a double pole. A Stieltjes transform of a positive measure can have only a simple pole at an isolated atom. We use the representation of the chosen observable as an assumption. Even when both representations exist, matching lines in one need not match lines in the other.

Write $X=Re\,K$ and $Y=Im\,K$. The elementary formulas
$$X(t)=\frac1{1+t^2},\qquad Y(t)=\frac{t}{1+t^2},\qquad X(t)^2+Y(t)^2=X(t)$$
give the upper semicircle of diameter $[0,1]$. This is the familiar relaxation diagram of Cole and Cole \cite{CC} in our sign convention.

\begin{prop}
Let $x+iy$ be a positive Debye response at $\omega$, with $y>0$. If all times are at most $T$, then
$$y\leq\omega T(x-b)\leq\omega T x$$
and the part of $y$ supplied by times at most $T$ satisfies the same upper bound without any restriction on the remaining times.
\end{prop}

\begin{proof}
Integrate $Y(t)=tX(t)$ over $t=\omega\tau\leq\omega T$, and enlarge the integral of $X$ to the whole spectrum.
\end{proof}

For the slowness representation the quotient $y/(\omega x)$ is $Av/(4\pi^2)$. It uses the full measured loss and speed at a single field. For $A=205\times10^{-15}$ s$^2$/m and $v=915$ m/s it is about $4.75$ ps. Thus, in this model, times up to $1$ ps can supply at most about $21.1$ percent of the loss. This test needs no comparison of the backgrounds.

We now fix a reference frequency and absorb $\omega$ in the time variable. In particular a pair $(t,u)$ represents actual times $t/\omega,u/\omega$.

\begin{defn}
A matching within a factor $R\geq1$ consists of finite positive measures $\pi,\rho_0,\rho_1$, with $\pi$ on $(0,\infty)^2$ carried by $1/R\leq t/u\leq R$ and the other measures on $(0,\infty)$. The readings are
$$\begin{aligned}
z_0&=b+\int K(t)\,d\pi(t,u)+\int K(t)\,d\rho_0(t)\\
z_1&=b+\int K(u)\,d\pi(t,u)+\int K(u)\,d\rho_1(u)
\end{aligned}$$
with a common $b\geq0$. The unmatched strength at the second field is $G=\int d\rho_1$.
\end{defn}

Each marginal of $\pi$ is part of the corresponding spectrum. The remaining parts $\rho_0,\rho_1$ can be interpreted as removal and addition. If the total strengths agree, these parts have equal mass and can be coupled arbitrarily. In that case the infimum of $G$ is also the infimum of the mass moving by a factor greater than $R$. In one direction simply restrict a full coupling to the allowed pairs. In the other direction couple the remaining parts by their product divided by their common mass, when this mass is positive.

This is a partial transport problem on the logarithms of the times. In work on impedance spectra Gradi\v{s}ar et al.\ \cite{Grad} compare distributions by unbalanced transport. Here even the marginal distributions are unknown. Only their integrals against the complex response kernel are prescribed.

\medskip
\noindent{\bf An added spectrum.} There is a second way to explain the data. Keep all the old lines in place, and allow the field to add a positive spectrum. This is stronger than assuming positivity at each field separately. In fact, moving one line gives a signed difference of measures.

For slowness and a common background, write $\Delta$ for the final value minus the initial value and set
$$D(\omega)=\Delta(1/v),\qquad L(\omega)=\frac{\Delta A}{4\pi^2}$$
so $\Delta z=D+i\omega L$. In this calculation the measure $\nu$ of added lines is written in physical time. We assume $\nu$ is positive, finite and nonzero. We have
$$D(\omega)=\int\frac{d\nu(\tau)}{1+\omega^2\tau^2},\qquad L(\omega)=\int\frac{\tau\,d\nu(\tau)}{1+\omega^2\tau^2}$$
and $\tau_*=L(\omega)/D(\omega)$ is a weighted mean time. Multiplying $\nu$ by a scalar leaves $\tau_*$ unchanged. This gives a test for a fixed shape of the added spectrum.

There is a classical interpolation problem behind these formulas. Milton, Eyre and Mantese \cite{MEM} give finite frequency dispersion bounds. Interpolation of complex moduli was studied by Eyre, Milton and Lakes \cite{EML}. For a Stieltjes function, Grabovsky \cite{G} gives the possible complex values at a second point as the intersection of 2 disks. To see the connection, $1/(1-z\tau)$ is the Cauchy kernel $(1/\tau-z)^{-1}$ multiplied by $1/\tau$, evaluated here at $z=i\omega$. We give the scalar upper bound for $L$ directly, since the optimizing spectra and the frequency of the test are particularly simple.

\begin{prop}
For $\Omega>\omega$ put $r=\omega/\Omega$ and $a=\Omega\tau_*$. At fixed $D(\omega)$ and $L(\omega)$ the sharp upper bound is
$$\frac{L(\Omega)}{L(\omega)}\leq r^2+(1-r^2)\begin{cases}
1/(1+a^2)&(a\leq1)\\
1/(2a)&(a>1)
\end{cases}$$
and the bound is attained exactly when $a\leq1$, by a single added time.
\end{prop}

\begin{proof}
Normalize $d\nu/(1+\omega^2\tau^2)$ to a probability measure. The variable $U=\Omega\tau$ then has mean $a$. Splitting the quotient of the $2$ denominators gives
$$\frac{L(\Omega)}{L(\omega)}=r^2+\frac{1-r^2}{a}E\left(\frac{U}{1+U^2}\right)$$
in this probability space. The function $u/(1+u^2)$ is strictly concave up to $1$, has zero derivative there, and never exceeds $1/2$. Replacing its part beyond $1$ by $1/2$ gives a concave majorant. Jensen's inequality gives the estimate.

For $a\leq1$ the point mass at $a$ works and strict contact with the supporting line forces this choice. For $a>1$ take masses at $1$ and $T>a$, with weight $(a-1)/(T-1)$ at $T$. The expectation tends to $1/2$ as $T\to\infty$, and undoing the normalization gives finite spectra at each step. Equality would require $U=1$ almost surely.
\end{proof}

In particular if $\omega\tau_*<1$, at $\Omega=1/\tau_*$ the excess normalized loss is at most $(1+\omega^2\tau_*^2)/2$ times the reference value. The statement concerns the excess in $\alpha/f^2$. The attenuation $\alpha$ itself can be very large there.

\section{Changes of relaxation times}

Consider first a single line of unit strength. The right variable for comparing its $2$ positions is the ratio of the times. Put
$$c_r=\frac{r+r^{-1}}2,\qquad s_r=\frac{r-r^{-1}}2$$
for $r>0$. For a fixed allowed factor $R$ we abbreviate $c_R,s_R$ to $c,s$.

\begin{lem}
For $t,u>0$ put $r=t/u$ and
$$W(t,u)=\frac{X(u)-X(t)+iY(u)}{Y(t)}$$
so that $Im\,W>0$. Then
$$|W-ic|^2=s^2-2(c-c_r)Im\,W$$
and in particular $|W-ic|\leq s$ when $1/R\leq r\leq R$.
\end{lem}

\begin{proof}
Taking the difference of the fractions gives
$$|K(u)-K(t)|^2=\frac{(t-u)^2}{(1+t^2)(1+u^2)}=2(c_r-1)Y(t)Y(u)$$
so that $|W-i|^2=2(c_r-1)Im\,W$. Expand the square and use $c^2-s^2=1$.
\end{proof}

Every point on the right half of the boundary, except its ends, is accessible by shortening a time by $R$. In fact, for $R>1$,
$$W(Ru,u)=s\frac{2u}{1+u^2}+i\left(c+s\frac{u^2-1}{1+u^2}\right)$$
by substitution. The parameter $u$ goes from $0$ to $\infty$ as the point moves from bottom to top.

\begin{lem}
Let $w=U+iV$ with $U>0,V>0$. There is a unique pair of times giving $W(t,u)=w$. It satisfies
$$c_r=\frac{1+U^2+V^2}{2V},\qquad r>1,\qquad u=\frac{V-1/r}{U},\qquad t=ru$$
and both times are smooth functions of $U,V$ on this quadrant.
\end{lem}

\begin{proof}
The positive real part forces $t>u$. The circle identity determines $c_r>1$ and thus $r$. Since $U^2=(r-V)(V-1/r)$, the value of $V$ is strictly between the endpoints. Substituting $u$ into the boundary parametrization with $R=r$ gives the claimed pair. The positive square root in $r=c_r+\sqrt{c_r^2-1}$ is smooth here.
\end{proof}

For a full matching, the average of $W$ with weights given by the initial loss lies in the same disk. In the upper half plane this is the contraction of the hyperbolic distance under addition with common weights. Related averaging arguments occur for instance in Keller, Lenz and Warzel \cite{KLW}.

\begin{thm}
Suppose $z_0=x+ip$, $z_1=x+d+iq$ with $p,q>0$. Any matching with $\rho_0=\rho_1=0$ satisfies
$$d^2+(q-p)^2\leq(R+R^{-1}-2)pq$$
regardless of the value of $b$. If $x>p$, $q>p$ and $d>0$, the smallest possible $R$ is
$$R_*=H+\sqrt{H^2-1},\qquad H=\frac{d^2+p^2+q^2}{2pq}$$
and the extremal pair of spectra and the background are unique.
\end{thm}

\begin{proof}
Integrate $W$ against $Y(t)d\pi/p$, a probability measure. The result is $(d+iq)/p$. Membership in the disk gives
$$d^2+(q-cp)^2\leq s^2p^2$$
which is the stated inequality. Equality in the disk forces the integrand to be constant almost everywhere, by strict convexity when $s>0$.

For $d>0$ apply the preceding lemma to $(d+iq)/p$. Here $r=R_*$, and $V>1$ implies $t>1$. Indeed
$$t^2=\frac{r(rV-1)}{r-V}>1$$
since $V>1$. Use a single pair with mass $p/Y(t)$. Its contribution to the initial real part is $p/t<p$, so $b=x-p/t$ is positive. All $3$ other coordinates are correct by construction. Constancy of $W$ forces precisely these times, and then the mass and $b$ are determined.
\end{proof}

Equivalently $\log R_*$ is the upper half plane distance between the readings. The extremal line runs along the semicircle through both points with center on the real axis. The restriction on $x$ ensures that its left end is admissible. In particular the distance accounts for both absolute losses. Using only their difference would lose this information.

In the special case where every time is multiplied by the same $r>0$ the inequality is Schwarz-Pick, as in Beardon and Minda \cite{BM}. Indeed $b+\int(1-\zeta t)^{-1}d\mu(t)$ maps the upper half plane holomorphically to itself for a nonzero spectrum. The distance between $i$ and $ri$ is $|\log r|$. A general matching need not come from evaluating the same function at $2$ frequencies.

\begin{cor}
If the backgrounds are allowed to differ by at most $e$, a full matching requires
$$[(|d|-e)_+]^2+(q-p)^2\leq(R+R^{-1}-2)pq$$
where $a_+=\max(a,0)$. For $x>p$, $q>p$ and $d>e$ the resulting minimum factor is attained.
\end{cor}

\begin{proof}
Subtract the change of background from $d$. For sharpness take the initial background given by the theorem for $d-e$ and increase it by $e$ at the second field.
\end{proof}

Even if the real background is completely free, the loss alone requires $R\geq q/p$ when $q>p$. Indeed $Y(u)/Y(t)$ lies between $1/R$ and $R$ on each matched pair. This weaker obstruction survives a complete loss of the phase information.

A maximum shift can be sensitive to an arbitrarily small amount of strength. There is a second way to measure motion. Restrict a full matching to $t>u$ and weight each pair by its contribution to the increase of the real part. Let
$$D_+=\int_{t>u}[X(u)-X(t)]\,d\pi,\qquad
dP=\frac{X(u)-X(t)}{D_+}\,d\pi\quad(t>u)$$
so $D_+\geq d$ and $P$ is a probability measure when $d>0$. We impose no upper bound on the time ratios here.

\begin{thm}
Let $x>p>0$, $q>p$ and $d^2>q^2-p^2$, with $d>0$. Among full matchings the least geometric mean of the shortening factors, weighted by the positive real increases, is given by
$$\inf\exp\left(\int\log(t/u)\,dP\right)=R_*$$
and is attained by the same single pair as the least maximum factor.
\end{thm}

\begin{proof}
Put $L=\log(t/u)>0$ on this part of the matching. For any $\lambda>0$ division by $X(u)-X(t)$ gives
$$\frac{\lambda Y(t)+Y(u)}{X(u)-X(t)}
=\frac{\lambda\cosh(\log u)+\cosh(\log u+L)}{\sinh L}
\geq F_\lambda(L)$$
where $F_\lambda(L)=\sqrt{\lambda^2+2\lambda\cosh L+1}/\sinh L$. Indeed, minimizing the sum of hyperbolic cosines amounts to minimizing $A e^v+B e^{-v}$ over real $v$. The identity
$$F_\lambda(L)^2=\frac{(\lambda-1)^2}{\sinh^2 L}+\frac{\lambda}{\sinh^2(L/2)}$$
shows that $F_\lambda$ is decreasing and convex. It is the Euclidean norm of a vector with positive or zero convex decreasing coordinates, and the norm is increasing in each coordinate on this quadrant.

Write $L_*=\log R_*$ and $H=\cosh L_*$. Our assumption gives $Hp>q$. Choose
$$\lambda=\frac{Hq-p}{Hp-q}>0$$
so that $F_\lambda(L_*)=(\lambda p+q)/d$. To check the identity, substitute $d^2=2Hpq-p^2-q^2$ and square both sides. If the mean of $L$ is infinite there is nothing to prove. Otherwise Jensen's inequality gives
$$F_\lambda\left(\int L\,dP\right)\leq\int F_\lambda(L)\,dP\leq\frac{\lambda p+q}{D_+}\leq F_\lambda(L_*)$$
which proves the lower bound. The single pair gives equality at every step.
\end{proof}

The weighting here is essential. One can add nearly invisible, very long times at both fields. Their mass can dominate an average weighted by strength. They receive little weight in an average based on their contribution to the observed change.

\medskip
\noindent{\bf Unmatched strength.} We allow both creation and removal of strength. The quantity to minimize is $G$, the amount at the second field left after matching. Geometrically there are now 2 circles. One describes the matched part, with radius proportional to the initial loss. The other describes the newly added part, with diameter equal to its mass.

\begin{lem}
Let $a^2+h^2=1$, $a>0$, and $s+ch\geq0$. Every matching for $x+ip,x+d+iq$ satisfies
$$ad+hq\leq(s+ch)p+Gm,\qquad m=\begin{cases}(1+a)/2&(h\geq0)\\ a&(h<0)\end{cases}$$
with arbitrary mass removed at the first field.
\end{lem}

\begin{proof}
Project the disk for $W$ onto the vector $(a,h)$ and multiply by $Y(t)$. The old unmatched part gives $-aX(t)$ on the left and uses $(s+ch)Y(t)$ on the right. For a new line the maximum of $aX(u)+hY(u)$ on the closed upper semicircle is $m$. For $h\geq0$ the supporting point is $(1+a+ih)/2$, and for $h<0$ it is $1$. Integration proves the bound.
\end{proof}

The following result includes the case where the new strength must be balanced by exactly as much old strength.

\begin{thm}
Suppose $x>p>0$, $q>p$ and $d>q-p$. For $1\leq R<R_*$, with $R_*$ the full matching threshold, the infimum $G_R$ for the readings $x+ip,x+d+iq$ is
$$G_R=\begin{cases}
\displaystyle\frac{d^2+p^2+q^2-2cpq}{d+sp}&(q\geq cp)\\[6pt]
\displaystyle d-\sqrt{2cpq-p^2-q^2}&(q<cp)
\end{cases}$$
with or without the constraint $\int d\rho_0=\int d\rho_1$. For $R\geq R_*$ both infima vanish.
\end{thm}

\begin{proof}
The assertion for $R\geq R_*$ follows from full matching. Write $g$ for the proposed answer when $R<R_*$. We have $d^2+p^2+q^2>2cpq$, so $g>0$.

First let $q\geq cp$. The first expression for $g$ is equivalent to
$$(d-g/2)^2+(q-cp)^2=(sp+g/2)^2$$
by cancellation of the squares of $g/2$. Also $g\leq[d^2+(q-p)^2]/d<2d$. We can therefore put
$$a=\frac{d-g/2}{sp+g/2},\qquad h=\frac{q-cp}{sp+g/2}$$
and obtain a unit vector with $a>0$, $h\geq0$. The point $d+iq$ can be written
$$d+iq=pw+gk,\qquad w=ic+s(a+ih),\qquad k=\frac{1+a+ih}{2}$$
and both terms attain the projections used in the lemma. Thus $G\geq g$.

Now let $q<cp$. Put $D=\sqrt{2cpq-p^2-q^2}$, which is positive since $cp>q>p$. Choose
$$a=\frac{D}{sp},\qquad h=\frac{q-cp}{sp}$$
so that $a>0$, $h<0$ and $s+ch=(cq-p)/(sp)>0$. This time $d+iq=pw+gk$ with $w=ic+s(a+ih)$ and $k=1$. The same projection gives $G\geq g$.

We construct the spectra. For $R>1$ use the pair $t=Ru$, $u=(1+h)/a$ corresponding to $w$. We have $Im\,w>1$ in both cases, so $t>1$. For $R=1$ use $t=u=1$, giving $w=i$. The matched mass $p/Y(t)$ uses $p/t\leq p$ of the first real part. If $h>0$, putting mass $g$ at the new time $h/(1+a)$ realizes $gk$ exactly, with no removal. The remaining real background is $x-p/t$.

To handle the endpoint $k=1$ and the equal strength requirement together, choose $0<\delta<p$. Reduce the initial loss assigned to the matched pair to $p-\delta$. The residual real increase and final loss are
$$D_\delta=d-(p-\delta)Re\,w,\qquad Q_\delta=q-(p-\delta)Im\,w$$
and they tend to $g Re\,k>0$ and $g Im\,k\geq0$, respectively. In fact $Q_\delta>\delta$ for small $\delta$, since either $Im\,k>0$ or $Im\,w=q/p>1$.

Use the single pair construction for $(D_\delta+iQ_\delta)/\delta$ with initial loss $\delta$. Its ratio tends to infinity, and the initial time $t_\delta$ tends to infinity since $t_\delta^2\geq r_\delta$ for $Q_\delta/\delta\geq1$. Its initial real contribution is $\delta/t_\delta$. Its final complex contribution is
$$Z_\delta=D_\delta+\delta/t_\delta+iQ_\delta\ \longrightarrow\ gk$$
so its mass is $|Z_\delta|^2/Re\,Z_\delta\to g$, by the circle identity. Assign its $2$ ends to the unmatched measures. The common background $x-(p-\delta)/t-\delta/t_\delta$ is positive. This gives exact readings with equal total strength throughout the approximation.
\end{proof}

If $q>cp$, the unmatched part at the optimum carries a strictly positive loss. If $q\leq cp$ its most efficient use is to change only the real part. The latter requires a limiting line at time zero. We have kept this line distinct from the fixed common background.

For $R=1$ the matching problem has a useful connection with this calculation. The least new strength for a strictly positive increment of real and imaginary parts $d$ and $q-p$ equals
$$\frac{d^2+(q-p)^2}{d}$$
by the single circle identity and Cauchy-Schwarz. The time of this one added line is $(q-p)/(\omega d)=\tau_*$. When $d>q-p$ the matching formula gives the same answer even with arbitrary removal. The much longer initial time in the full matching calculation comes from asking where this line could have been hidden in the initial response.

\section{Stability and frequency dependence}

There can be a large amount of strength at very long times, and this part is almost invisible at the measurement frequency. Thus even a nearly optimal matching gives little reason to expect closeness in total variation of the measures themselves. We examine what happens to the measured response functions.

For the stability calculation take $x>p>0$, $q>p$, $d>q-p$ and $1<R<R_*$. Use the unit vector $n=a+ih$ and the quantities $w,k,g,m$ in the proof of the minimum formula. In particular $w=ic+sn$, $g=G_R$ and
$$d+iq=pw+gk,\qquad ad+hq=(s+ch)p+gm$$
with $a>0$ and $s+ch>0$. Denote the real scalar product by $[z,n]=Re(z\bar n)$. The measure $d\lambda=Y(t)d\pi$ on pairs has mass at most $p$.

\begin{prop}
For a matching with cost $G$ the exact identity
$$\begin{aligned}
m(G-g)={}&\int\frac{|W-w|^2+2(c-c_{t/u})Im\,W}{2s}\,d\lambda\\
&+\int [aX(t)+(s+ch)Y(t)]\,d\rho_0(t)\\
&+\int [m-[K(u),n]]\,d\rho_1(u)
\end{aligned}$$
holds, with each integrand greater than or equal to zero.
\end{prop}

\begin{proof}
Subtract the projection of the readings from the upper bound in the projection lemma. On matched pairs the difference per unit initial loss is $s-[W-ic,n]$. Expanding $|W-ic-sn|^2$ and using the circle identity gives the first term. The other terms are the unused projections of the old and new lines.
\end{proof}

For the last integrand the circle equation gives the more explicit formulas
$$m-[K(u),n]=\begin{cases}|K(u)-k|^2&(h\geq0)\\
a|K(u)-1|^2+|h|Y(u)&(h<0)
\end{cases}$$
since $|K-1|^2=1-X$. In particular $G=g$ forces $\rho_0=0$ and $W=w$ almost everywhere on the matched part. For $h>0$ the optimizer is unique. For $h\leq0$ the new mass would have to be at time zero, and the infimum is not attained. Equal total strengths prevent attainment in both cases, since $\rho_0=0$ and $g>0$.

To state quantitative estimates without units, divide all readings, masses and the background by $p$. This sets $p=1$ and leaves the times, $R$, $n$, $w$ and $k$ unchanged. In these units suppose $G\leq g+e$ with $0<e<1$. Put
$$\delta=(c-q)_+,\qquad L=\frac{e}{\sqrt e+\delta}$$
so $L=\sqrt e$ on the side $q\geq c$. All constants below may depend on the normalized data and $R$. They can be taken uniform as $q$ varies in a sufficiently small neighborhood of $c$ with $x>1$ and $d>s$ fixed.

\begin{lem}
In the normalized variables we have
$$\int |W-w|^2\,d\lambda=O(e),\qquad
\int(X+Y)\,d\rho_0=O(e),\qquad
\int|K-k|\,d\rho_1=O(L)$$
and the vector first moment $\int(W-w)d\lambda$ is $O(L)$.
\end{lem}

\begin{proof}
The identity gives the first $2$ estimates directly. The third follows with $\sqrt e$ in place of $L$ by Cauchy-Schwarz, since $G$ stays bounded. When $h<0$ we also have
$$\int(1-X)\,d\rho_1=O(e),\qquad \int Y\,d\rho_1=O(e/|h|)$$
and $|h|=\delta/s$. Taking the better bound gives $O(L)$, since $|K-1|\leq1-X+Y$. The first moment now follows by subtracting $w+gk$ from
$$d+iq=\int W\,d\lambda-\int X\,d\rho_0+\int K\,d\rho_1$$
and using $\int d\lambda=1-\int Y\,d\rho_0$. For uniformity, $a$ and $s+ch$ have strictly positive limits at $q=c$ and $g$ tends to $d-s>0$.
\end{proof}

The last estimate is stronger than the bound from the second moment alone on the side $q<c$. It controls how the average of the matched pairs can move along the circle. This is what changes the stability exponent.

\medskip
\noindent{\bf A change of exponent.} Fix a frequency ratio $l>0$, $l\ne1$. We use the same measures and the same constant background at both frequencies. The change in response of one line, divided by its original loss, is
$$F_l(t)=\frac{K(lt)-K(t)}{Y(t)}=i(l-1)\frac{1+it}{1-ilt}$$
and is bounded on $0<t<\infty$. The normalization is important since we have imposed no uniform bound on the mass of the old spectrum.

For given data let $\mathcal D_l(\varepsilon)$ denote the diameter, in the maximum norm, of the pairs $(z_0(l\omega),z_1(l\omega))$ consistent with the exact readings at $\omega$ and a matching of cost at most $G_R+\varepsilon$. Let $\mathcal I_l(\varepsilon)$ denote the diameter for $Im\,z_0(l\omega)$ alone. We write $A\asymp B$ if each quantity is bounded by a fixed positive multiple of the other.

\begin{thm}
Let $x>p>0$, $q>p$, $d>q-p$ and $1<R<R_*$. For $e=\varepsilon/p$ and $\delta=(c-q/p)_+$ we have
$$\frac{\mathcal I_l(\varepsilon)}p\asymp\frac{\mathcal D_l(\varepsilon)}p
\asymp\frac{e}{\sqrt e+\delta}$$
as $e\to0$. For fixed $x,p,d,R,l$ with $d>sp$ the estimates are uniform for $q$ near $cp$. They hold also with equal total strengths imposed.
\end{thm}

\begin{proof}
Normalize $p=1$ throughout the proof. Let $t_*,u_*$ be the pair giving $w$, and write $v_*=Im\,k/Re\,k$, allowing $v_*=0$. At the second frequency the predicted limiting pair is obtained by adding
$$F_l(t_*),\qquad (Im\,w)F_l(u_*)+g[K(lv_*)-K(v_*)]$$
to the respective readings at the first frequency. The use of increments eliminates $b$.

We justify these predictions. Relative to $d\lambda$ the matched parts of the increments have integrands
$$F_l(t),\qquad (Im\,W)F_l(u)$$
which are bounded since $Im\,W\leq R$. The explicit inversion makes them smooth functions of $W$ near $w$.

Let $T$ be the real differential of either integrand $J$ at $w$. Taylor expansion gives
$$|J-J_* - T(W-w)|\leq C|W-w|^2$$
in a small disk around $w$. Outside this disk, boundedness of $W$ and $J$ gives the same estimate with a larger $C$, even when $W=i$ and the times are undetermined.

Integrating and using the first and second moment estimates gives an error $O(L)$ with $L=e/(\sqrt e+\delta)$. The missing mass of $\lambda$ is $O(e)$. The old unmatched increment is $O(e)$ by boundedness of $F_l$ and the estimate on $\int Y\,d\rho_0$. For the new increment use
$$K(lu)=\frac{K(u)}{l+(1-l)K(u)}$$
which is Lipschitz as a function of $K(u)$ on the closed semicircle. The estimate on $\int|K-k|\,d\rho_1$ and $G=g+O(e)$ complete the upper bound. Near $q=c$ the points $w$ stay in a compact subset of the open first quadrant, so the differentiability estimates are uniform there.

For the converse write $a+ih=\exp(i\theta)$ with $-\pi/2<\theta<\pi/2$. Move the matched pair on its circle by replacing $\theta$ by $\theta-z$ for small $z>0$. Thus the new point and the residual complex contribution are
$$w_z=ic+s\exp(i(\theta-z)),\qquad B_z=d+iq-w_z$$
and $B_0=gk$. Both coordinates of $B_z$ are strictly positive for small $z>0$, since its imaginary part increases at rate $sa>0$ at zero. Put all the initial loss in the matched pair. Its initial time $t_z=R[1+\sin(\theta-z)]/\cos(\theta-z)$ stays greater than $1$. A single added line of strength
$$g_z=\frac{|B_z|^2}{Re\,B_z}$$
at time $Im\,B_z/Re\,B_z$ gives the required readings, with background $x-1/t_z$.

We estimate the excess cost. On that new line $K=B_z/g_z=k+O(z)$ by smoothness, since $Re\,B_0>0$. The projection identity for $m(g_z-g)$ has matched term $s(1-\cos z)$. The new term is $O(z^2)$ for $h\geq0$. For $h<0$ it is $O(z^2+|h|z)$, since $k=1$ in this case. Consequently
$$0\leq g_z-g\leq C(z^2+\delta z)$$
with uniform constants near the transition. Take $z$ equal to a sufficiently small fixed multiple of $L$, and compare the constructions at $z$ and $z/2$. Both costs are at most $g+e/2$.

At the first field the loss at the second frequency in this construction is
$$\frac{Y(lt_z)}{Y(t_z)}=l\frac{1+t_z^2}{1+l^2t_z^2}$$
whose derivative in $z$ at zero is different from zero. Indeed $t_z$ has strictly negative derivative, and the derivative of the last function of $t_z$ vanishes at no positive finite time for $l\ne1$. The loss difference is therefore bounded below by a positive multiple of $L$, uniformly near $q=c$.

To impose equal strengths, fix either of these positive perturbations and reduce the matched initial loss from $1$ to $1-\eta$. With initial residual loss $\eta$ realize $B_z+\eta w_z$ by the extra pair construction in the proof of the minimum formula. Its mass tends to $g_z$ as $\eta\to0$ and its initial loss at the second frequency is $O(\eta)$. We can choose $\eta$ small enough to preserve the cost bound and at least half the separation. Rescaling by $p$ proves the assertion.
\end{proof}

For $q<cp$ fixed, this gives a linear error. For $q\geq cp$, including the point of contact with the real axis, the error is of square root order. The transition takes place in a window of width comparable to $\sqrt{p\varepsilon}$ in $q$. These are errors due to a tolerance on the optimal mass. Errors in the observations are a separate issue.

\medskip
\noindent{\bf A second frequency.} The attenuation of liquid oxygen is often presented by plotting $\alpha/f^2$ against the field for several frequencies. Near coincidence of these curves can impose a severe restriction on a change of relaxation times. For this purpose it suffices to add a measurement at the initial field.

Let $l>1$, put $p_l=Im\,z_0(l\omega)$ and write
$$E_l=p-\frac{p_l}{l}=\int Y(t)\frac{(l^2-1)t^2}{1+l^2t^2}\,d\mu_0(t)$$
where $\mu_0$ is in scaled time. For slowness, $E_l/p$ is precisely the relative decrease of the initial $A=\alpha/f^2$ from $f$ to $lf$. It is strictly positive when $p>0$. Exact constancy over even 2 frequencies is impossible in this model.

\begin{thm}
For any matching within $R>1$ and common background, with losses $p,q$ and real increase $d$,
$$(d-G)_+^2\leq C(R,l)\,q E_l,\qquad
C(R,l)=\frac{R(1-R^{-2})^2}{l^2-1}\max_{v\geq0}\frac{1+l^2v}{(1+v)(1+v/R^2)}$$
and the constant is best possible over all data. In particular full matching requires $R\geq(1-l^{-2})d^2/(qE_l)$ when $d>0$.
\end{thm}

\begin{proof}
Only pairs with $t>u$ can increase the real part. On such a pair put $r=t/u$ and $v=t^2$. Direct division gives
$$\frac{[X(u)-X(t)]^2}{Y(u)Y(t)}\frac{1+l^2t^2}{(l^2-1)t^2}
=\frac{r(1-r^{-2})^2}{l^2-1}\frac{1+l^2v}{(1+v)(1+v/r^2)}$$
which increases with $r\geq1$ at fixed $v$. The new unmatched part contributes at most $G$ to the real increase. Integrating the square root inequality on the positive pairs and applying Cauchy-Schwarz proves the estimate, since their final loss is at most $q$ and their contribution to $E_l$ is at most $E_l$.

A single pair $u=t/R$ gives equality at a positive maximizer. For a maximizer at zero use $t\to0$. Finally $1+l^2v\leq l^2(1+v)$ gives $C(R,l)\leq R/(1-l^{-2})$, proving the last claim.
\end{proof}

For explicit evaluation the sign of the derivative in $v$ is the sign of
$$R^2(l^2-1)-1-2v-l^2v^2$$
so the maximum is at zero or at the unique positive root. The constant is optimized without fixing the $2$ absolute losses and the real change in advance. If these are all fixed, the estimate and the one frequency bound can be applied together.

We also need to know how much damage a mismatch of measurement frequencies can do. This can be estimated without differentiating a measured curve.

\begin{prop}
For a positive Debye response and $l>0$ we have
$$|Re\,z(l\omega)-Re\,z(\omega)|\leq\frac{|l-l^{-1}|}{2}Im\,z(\omega)$$
and the real part decreases with frequency. The constant is sharp.
\end{prop}

\begin{proof}
The quotient $|X(lt)-X(t)|/Y(t)$ is $|l^2-1|t/(1+l^2t^2)$. It attains the stated bound at $t=1/l$. Integration and the monotonicity of $X$ finish the proof.
\end{proof}

For example, suppose a difference $d_l$ of real parts was obtained at $l\omega$, while the losses $p,q$ refer to $\omega$. Monotonicity saves one of the errors. We obtain
$$d\geq d_l-\begin{cases}(l-l^{-1})p/2&(l\geq1)\\
(l^{-1}-l)q/2&(l<1)
\end{cases}$$
by moving the first reading when $l\geq1$ and the second when $l<1$. This only controls the dispersion predicted by the model. Instrumental errors and changes in the state of the sample must be treated separately.

There is another frequency issue in the oxygen experiment. The change in attenuation is measured at one frequency, but the absolute zero field loss is taken from work at another frequency. A constant offset in the published traces cancels from the difference. It still matters for a comparison of the 2 absolute losses.

Suppose we know $z_1(\omega)-z_0(\omega)=d+ij$ and $P=Im\,z_0(l\omega)/l$, with $l>1$. For slowness this means that the difference in $A$ is known at $f$ and the reference $A$ at $lf$, both converted to slowness by multiplying by $f/(2\pi)$. Write
$$H(t)=\frac{1+l^2t^2}{1+t^2},\qquad Y(t)/H(t)=Y(lt)/l.$$
Thus $p=Im\,z_0(\omega)$ lies between $P$ and $l^2P$. The least factor can be found without specifying $p$.

\begin{thm}
Let $d,P>0$, $j\geq0$, $l>1$ and $m=j/d$. Let $t_*$ be the unique root
$$H(t_*)\frac{t_*-1/t_*-2m}{1+m^2}=\frac{d}{P},\qquad t_*>m+\sqrt{1+m^2}$$
and put $u_*=(1+mt_*)/(t_*-m)$, $R=t_*/u_*$. If $R\geq3$, the least factor for a full matching giving the difference $d+ij$ at $\omega$ and the initial loss $lP$ at $l\omega$ is $R$. Only the pair $(t_*,u_*)$ attains it. One may also prescribe $Re\,z_0(\omega)=x$ provided $x\geq PH(t_*)/t_*$.
\end{thm}

\begin{proof}
For a pair $t>u$ put $U+iV=W(t,u)-i$. Then
$$\frac VU=\frac{tu-1}{t+u},\qquad U=\frac{t-1/t-2m}{1+m^2}\quad\hbox{if }V/U=m.$$
The equation for $t_*$ follows by taking the mass $PH(t_*)/Y(t_*)$. Its left side increases strictly from zero to infinity. The background for the prescribed $x$ is $x-PH(t_*)/t_*$. It remains to show that this pair maximizes a linear functional among all pairs within $R$.

Normalize each pair by its loss $Y(lt)/l$. Its change is represented by the point $H(t)(U,V)$. We look for a real number $\beta$ for which $H(t)(U+\beta V)$ has its unique maximum at $t_*,u_*$. For $t>u$ and a fixed slope $v=V/U$, the original point $(U,V)$ runs on a ray. As $r=t/u$ increases, its length increases, by
$$U^2+V^2=2(c_r-1)(1+V).$$
Indeed the quadratic on that ray has just one positive root, increasing with $c_r$. Also $t^2-v(r+1)t-r=0$, so $t$ increases with $r$, since $1+vt>0$. Thus for a positive projection it suffices to take $r=R$.

On this boundary put $k=(c-1)/s=(R-1)/(R+1)$. The coordinates and original time are
$$(U,V)=s\left(\sqrt{1-y^2},y+k\right),\qquad t^2=R^2\frac{1+y}{1-y},\qquad -1<y<1.$$
Write $h(y)=H(t)$. It is increasing and concave, since
$$h(y)=l^2-\frac{(l^2-1)(1-y)}{1-y+R^2(1+y)}.$$
The desired point corresponds to $y_*\geq-k$. For $f(y)=\sqrt{1-y^2}$ choose
$$\beta=-\frac{f'(y_*)+h'(y_*)f(y_*)/h(y_*)}{1+(y_*+k)h'(y_*)/h(y_*)}.$$
Then $h(y)[f(y)+\beta(y+k)]$ is stationary at $y_*$. The bracket there is positive, since $f(y_*)-(y_*+k)f'(y_*)=(1+ky_*)/f(y_*)>0$. Where positive, the product has strictly concave logarithm, so this maximum is unique.

Finally let $t\leq u$. We have $U\leq0$ and $1/R-1\leq V\leq R-1$. If $\beta\geq0$, the projection is at most $l^2\beta(R-1)$, the limiting value at $y=1$, strictly below the interior maximum. For $\beta<0$ it is at most $l^2|\beta|(1-1/R)$. Since $y_*\geq-k$, the derivative of the product at $-k$ is positive or zero. Hence
$$|\beta|\leq\frac{k+(1-k^2)h'(-k)/h(-k)}{\sqrt{1-k^2}}
\leq\frac{R+1}{2\sqrt R}$$
using $(1-k^2)h'(-k)/h(-k)=2R(l^2-1)/[(1+R)(1+l^2R)]$. The projection at $-k$ is
$$\frac{R-1}{\sqrt R}\frac{1+l^2R}{1+R}>l^2\frac{R+1}{2\sqrt R}(1-1/R)$$
because $2R^2>(R+1)^2$ for $R\geq3$. This completes the maximization. Integrating with the probability weights $Y(lt)d\pi/(lP)$ shows that the prescribed average can only come from the maximizing pair. In particular no smaller factor works.
\end{proof}

With data at several frequencies there is also a test for full matching. There is a direct finite dimensional test if the physically allowed times are restricted to a compact interval. This avoids the prior choice of a list of times.

\begin{prop}
Fix a common background, a common strength $M>0$, a factor $R\geq1$ and scaled times in $[a,b]$ with $0<a<b$. Subtract the background from the readings and divide by $M$. For positive frequency ratios $l_j$ at the first field and $m_k$ at the second, the resulting vector belongs to the convex hull of
$$\left((K(l_jt))_j,(K(m_ku))_k\right),\qquad a\leq t,u\leq b,\qquad t/R\leq u\leq Rt$$
if and only if full matching is possible. Each real linear functional on this hull can be maximized by solving finitely many polynomial equations in one variable.
\end{prop}

\begin{proof}
The normalized matching is a probability measure on the indicated compact polygon. Its barycenter belongs to the compact convex hull, and any finite convex combination gives a matching. For a real linear functional the objective is $F(t)+J(u)$ with $F,J$ rational functions without poles on the interval. On each edge one checks endpoints and roots of the numerator of the derivative, using one endpoint if the function is constant. In the interior one checks all admissible pairs of critical points of $F,J$. If either function is constant, a maximum can be moved to an edge without changing its value.
\end{proof}

In particular a separating functional is a checkable certificate of incompatibility. If the vector of observations ranges over a compact convex error set, one compares the minimum over this set with the maximum over the hull. The proposition gives an evaluation of a proposed certificate. Finding a good one depends on the experimental geometry.

\section{Acoustic bounds for liquid oxygen}

We use $f=38\times10^6$ Hz and the nominal $77$ K values from the experiment of Nomura et al.\ \cite{N}. In this calculation we treat the velocity and attenuation readings as paired. We emphasize the distinction between a test on rounded inputs and an inference with experimental error bars.

We first follow the pulse as the field increases. The first 3 columns below are rounded inputs from Figures 3 and 4 of Nomura et al.\ \cite{N}. In Figure 3 we follow the longer $77$ K trace relative to its own starting velocity. We start with $v_0=1000$ m/s and $v_B=(1-h)v_0$. We take representative values of $A_B$ on the $38$ MHz trace in units of $10^{-15}$ s$^2$/m. At $55$ T several branches are visible. We use $55$ as a working value and vary it from $45$ to $60$. We keep extra digits for reproducibility. The graph does not resolve a change of one unit in $A_B$.

The next 2 columns are the extra transit time and the amplitude relative to zero field for a path of $5$ mm. In terms of $d_B=1/v_B-1/v_0$ they are given by
$$\Delta t_B=0.005d_B,\qquad \frac{a_B}{a_0}=\exp[-0.005 f^2(A_B-A_0)]$$
with $f$ in Hz and $A$ in SI units. The last column gives the apparent time for zero fast increment, namely $(A_B-A_0)/(4\pi^2 d_B)$. We subtract the same plotted reference $11$ in each row.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|c|r|c|c|r|}
\hline
$B$ in T & $100h$ & $A_B$ & $\Delta t_B$ in $\mu$s & $a_B/a_0$ & $\tau_*$ in ps\\[2pt]
\hline
$55$ & $4.0$ & $55$  & $0.208$ & $0.728$ & $26.7$\\[2pt]
$60$ & $4.5$ & $65$  & $0.236$ & $0.677$ & $29.0$\\[2pt]
$65$ & $5.2$ & $78$  & $0.274$ & $0.616$ & $30.9$\\[2pt]
$70$ & $5.8$ & $97$  & $0.308$ & $0.537$ & $35.4$\\[2pt]
$75$ & $6.5$ & $118$ & $0.348$ & $0.462$ & $39.0$\\[2pt]
$80$ & $7.2$ & $143$ & $0.386$ & $0.386$ & $43.1$\\[2pt]
$85$ & $7.9$ & $174$ & $0.429$ & $0.308$ & $48.1$\\[2pt]
$90$ & $8.5$ & $205$ & $0.464$ & $0.246$ & $52.9$\\[2pt]
\hline
\end{tabular}
\end{center}
From $55$ to $90$ T the delay a little more than doubles, whereas the logarithmic amplitude loss increases by a factor $194/44\simeq4.41$. This is a test of the shape of the added spectrum. If the field only multiplied one fixed positive spectrum by a scalar, $A_B-A_0$ would increase in the same proportion as $d_B$. Using $45$ to $60$ at $55$ T would then predict an excess of $76$ to $109$ units at $90$ T, compared with about $194$.

A different hypothesis is that each increase of the field adds its own positive spectrum, with the older lines left in place. Now we can subtract the $55$ T reading directly from the $90$ T reading. For these 2 steps the mean times are
$$\tau(0,55)\simeq26.7\ {\rm ps},\qquad \tau(55,90)=\frac{(205-55)10^{-15}}{4\pi^2(1/915-1/960)}\simeq74.2\ {\rm ps}.$$
Varying the $55$ T input as above gives $20.7$ to $29.8$ ps and $71.7$ to $79.1$ ps, respectively. A positive increment from zero to every field does not imply positivity between successive fields. The second mean needs this extra assumption. A change of elastic background can alter both means.

How do these times compare with the duration of a molecular encounter? Oda and Pasquarello \cite{OP} followed $32$ oxygen molecules at $90$ K in a simulation lasting $19$ ps, with averages over the last $14$ ps. The centers of 2 molecules remained within $3.1$ \AA\ for $0.16$ ps on average. For H-type pairs the average was $0.20$ ps. They found $4$ O$_4$ units surviving longer than $0.6$ ps, the longest for $0.8$ ps.

There is a quantitative comparison which does not require us to fit a distribution of lifetimes. In the positive increment model the fraction of the excess $A$ carried by times at most $T$ satisfies
$$\frac{\Delta A_{\leq T}}{\Delta A}
=\frac{\int_{\tau\leq T}\tau(1+\omega^2\tau^2)^{-1}d\nu(\tau)}
{\int\tau(1+\omega^2\tau^2)^{-1}d\nu(\tau)}\leq\frac{T}{\tau_*}$$
by replacing $\tau$ by $T$ in the numerator and extending the integral. The $90$ T example gives the following bounds, rounded to the nearest displayed unit. The last column uses only the full slowness at $90$ T, via $Y(t)=tX(t)$, without assuming a positive increment.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|c|c|c|c|}
\hline
$T$ in ps & Share of excess & Units out of $194$ & Share of total\\[2pt]
\hline
$0.16$ & $0.30\%$ & $0.59$ & $3.37\%$\\[2pt]
$0.20$ & $0.38\%$ & $0.73$ & $4.21\%$\\[2pt]
$0.50$ & $0.95\%$ & $1.83$ & $10.52\%$\\[2pt]
$0.80$ & $1.51\%$ & $2.93$ & $16.84\%$\\[2pt]
$1.00$ & $1.89\%$ & $3.67$ & $21.05\%$\\[2pt]
\hline
\end{tabular}
\end{center}
For comparison the mechanical rate $\rho v^2/(4\eta_s/3+\eta_v)$ used by Nomura et al.\ \cite{N} is $2.00\times10^{12}$ s$^{-1}$ for our interpolated constants and $v=1011$ m/s. Its reciprocal gives the $0.50$ ps scale. They use this rate and the lack of visible dispersion to exclude relaxation. The table excludes dominance by such short times in a positive increment. It leaves open a slower process. The other short times illustrate what an acoustic process on the scale of a collision could supply. The simulation neither measures an acoustic relaxation time nor puts an upper bound on lifetimes at $77$ K in a strong field.

A rapid adjustment of each pair is consistent with a slow adjustment of the number of pairs of a given kind. Sound probes the time for the liquid to respond to compression. The identity of the molecules in a pair can change many times during this adjustment.

\medskip
\noindent{\bf Which time is measured?} Let the excess slowness be the sum of a real term $F_B$ and a positive added spectrum. We assume that the zero field response is retained. An instantaneous term is an idealization of a response fast enough that its loss can be neglected here.

Write $\tau_0=l/v_0$ for the reference travel time. Equation (1) of Nomura et al.\ \cite{N} uses $\Delta\Phi/(2\pi f\tau_0)$ for the relative change in velocity. For a fixed $\tau_0$ the magnitude on the right is exactly the relative travel time change. This supports the phase interpretation. The plots and their discussion use the language of speed. A finite drop $h$ in speed, taken literally, changes the travel time by the fraction $h/(1-h)$.

For example with $l=5$ mm and $v_0=1000$ m/s we have $\tau_0=5$ microseconds. A reported drop of $.085$ gives an extra $.425$ or $.4645$ microseconds, respectively. At $38$ MHz the difference amounts to $1.50$ cycles. The unwrapped phases and path calibration could distinguish these conventions.

Use $d=v_0 Re(\Delta z)$, writing $d=h/(1-h)$ for a literal velocity drop and $d=h$ if $h$ is the magnitude of the relative phase change obtained with a fixed path and reference phase. Call these the velocity and phase conventions respectively. For $v_0=1000$ m/s, times in ps and $A$ in table units the acoustic quotient and the mean of the relaxing part are
$$t_*=\frac{A_B-11}{4\pi^2d},\qquad
t=\frac{A_B-11}{4\pi^2(d-v_0F_B)}=\frac{t_*}{1-f_B},\qquad f_B=\frac{v_0F_B}{d}.$$
Indeed the real term contributes nothing to the numerator. For $0\leq f_B<1$ the first quotient is a lower bound. Conversely any $t\geq t_*$ can occur at one frequency, using $f_B=1-t_*/t$ and one line. Thus even a very accurate delay does not give an upper bound on the time without a restriction on the fast part.

For the full density estimate $v_0F_B=E_B$ we obtain the following numbers. All columns involving the speed use the velocity convention except the last.
\begin{center}
\begin{tabular}{|r|c|r|r|r|r|}
\hline
$B$ in T & $E_B$ & $100 f_B$ & $t_*$ in ps & $t$ in ps & $t$ in ps, phase\\[2pt]
\hline
$55$ & $.02663$ & $63.91$ & $26.75$ & $74.11$ & $83.35$\\
$60$ & $.03180$ & $67.49$ & $29.03$ & $89.29$ & $103.64$\\
$65$ & $.03747$ & $68.30$ & $30.94$ & $97.62$ & $116.77$\\
$70$ & $.04363$ & $70.87$ & $35.38$ & $121.44$ & $151.63$\\
$75$ & $.05031$ & $72.38$ & $38.99$ & $141.13$ & $184.56$\\
$80$ & $.05752$ & $74.14$ & $43.10$ & $166.66$ & $230.96$\\
$85$ & $.06527$ & $76.10$ & $48.13$ & $201.38$ & $300.78$\\
$90$ & $.07358$ & $79.21$ & $52.90$ & $254.40$ & $430.30$\\[2pt]
\hline
\end{tabular}
\end{center}
The last digits come from the specified inputs. The inferred ratio of times changes from $1.98$ to $3.43$ under the velocity convention and from $2.07$ to $5.16$ under the phase convention. A small change of convention has a large effect when most of the delay has already been accounted for.

There is also a simple check on the direction of this effect. For fixed readings and $v_0F_B=eE_B$ the ratio $t_2/t_1$ is the uncorrected ratio multiplied by
$$\frac{1-eE_1/d_1}{1-eE_2/d_2}.$$
It increases precisely when $E_2/d_2>E_1/d_1$. For the nominal velocity drops the $90$ T time would diverge at $e\simeq1.26$. A negative residual delay is incompatible with a positive added spectrum.

The assumption on $F_B$ also affects displacement of the times. Holding both absolute losses fixed, the one frequency minimum factor with the full density estimate at $90$ T is about $4542$, by substituting $d-E_B$ for the dimensionless delay. A large reduction of the required displacement is therefore possible even without changing the losses.

We turn to the competing explanation by displacement of the times. We first impose the common convention $A_0(38)=11$ and then allow the reference frequency to differ. For the complex slowness at the $2$ fields $0$ and $90$ T the inputs in seconds per meter are
$$x=\frac{1}{1000},\qquad d=\frac{1}{915}-\frac{1}{1000},\qquad
(p,q)=\frac{f\,10^{-15}}{2\pi}(11,205)$$
so that $d\simeq9.290\times10^{-5}$, $p\simeq6.653\times10^{-8}$ and $q\simeq1.240\times10^{-6}$. We have $d^2>q^2-p^2$, so the bound applies even to the geometric mean weighted by positive real increases. The small size of both losses compared to the real change is responsible for the large minimum factor. The expression $R_*+1/R_*=2H$ contains the term $d^2/(pq)$.

The following table gives the unmatched strength relative to $d$, for several allowed factors. With equal total strengths, it measures the least mass moving farther than $R$ in units of $d$.
\begin{center}
\begin{tabular}{|r|c|c|}
\hline
$R$ & $q$ compared with $cp$ & $G_R/d$\\[2pt]
\hline
$1$ & $>$ & $1.00016$\\[2pt]
$10$ & $>$ & $0.99655$\\[2pt]
$100$ & $<$ & $0.97212$\\[2pt]
$1000$ & $<$ & $0.90315$\\[2pt]
$10000$ & $<$ & $0.69113$\\[2pt]
$100000$ & $<$ & $0.02245$\\[2pt]
\hline
\end{tabular}
\end{center}
The change of formula is at $R=q/p+\sqrt{(q/p)^2-1}\simeq37.25$. Full matching becomes possible at $R_*\simeq104645$. Repeating the full matching calculation for the squared slowness, with the same acoustic inputs, gives about $104852$. Each number assumes conservation of strength for the indicated observable.

For full matching the extremal pair has $t/\omega\simeq5.85$ microseconds and $u/\omega\simeq55.9$ ps. All its initial loss comes from the high frequency tail of a slow line. At $210$ MHz it would give an initial normalized loss only about $(38/210)^2$ of that at $38$ MHz. This consequence is open to a direct check at zero field.

We give an illustration of robustness to several sources of error. The intervals in the next calculation are chosen for the test. They are not confidence intervals assigned by the experimenters.

\begin{prop}
Suppose the $38$ MHz values of $A$ in units of $10^{-15}$ s$^2$/m are positive and at most $13$ and $230$, respectively. Suppose the real slowness increase at a common frequency between $20$ and $210$ MHz is at least $0.08/1010$ s/m. For positive Debye slownesses with a common background, a full matching requires $R>56000$. At $R=100$ one must leave more than $7.52\times10^{-5}$ s/m unmatched at the second field.
\end{prop}

\begin{proof}
Let $P,Q$ denote the upper bounds on $p,q$, obtained by multiplying $13,230$ by $38\times10^{-9}/(2\pi)$. The frequency comparison gives the lower bound
$$d_0=\frac{0.08}{1010}-\frac12\max\left\{\left(\frac{210}{38}-\frac{38}{210}\right)P,\left(\frac{38}{20}-\frac{20}{38}\right)Q\right\}$$
on the real increase at $38$ MHz. It is greater than $7.8252\times10^{-5}$. On this rectangle $(d_0^2+p^2+q^2)/(2pq)$ decreases in both loss coordinates since $d_0>P,Q$. Its minimum gives a factor between $56008$ and $56009$.

For the second assertion use the projection for $R=100$ and the data $d_0,P,Q$. We have $Q<cP$, so the coefficient $h$ of $q$ is negative and $s+ch>0$. Decreasing either loss can only strengthen this particular lower bound. It gives
$$G\geq d_0-\sqrt{2cPQ-P^2-Q^2}>7.52\times10^{-5}$$
in seconds per meter. Both numerical comparisons follow for instance from $3.1415926<\pi<3.1415927$.
\end{proof}

The dependence on the background is more severe. In the nominal example, replacing $d$ by $0.085/1000$ to test the linear phase convention gives $R_*\simeq87615$. Allowing the background to supply half the nominal real increment reduces the necessary factor to about $26175$. Allowing it to supply nine tenths reduces the factor to about $1065$. If its contribution is unrestricted, the loss ratio alone gives about $18.6$.

We can do better by keeping track of the measurement used for the reference. The $11$ in Table I of Nomura et al.\ \cite{N} is attributed to Victor and Beyer \cite{VB}, who worked at $50$ MHz. Table IV of Victor \cite{V} gives $11.1$ at $77.3\pm0.2$ K, with an estimated accuracy of about $10$ percent. The units there are $10^{-17}$ s$^2$/cm, equal to $10^{-15}$ s$^2$/m. This is the same experimental source. We treat transfer of its calibration to the pulsed field sample as an assumption.

There are now 2 frequencies and 2 kinds of observations. Use $A_0(50)=a$ for the reference, with frequencies in MHz. Keep the directly inferred difference $A_{90}(38)-A_0(38)=194$ fixed. In particular we must move $A_{90}(38)$ whenever we move $A_0(38)$. The inequality for the kernel gives
$$a<A_0(38)<(50/38)^2a.$$
Already with $a=11$ this allows the initial value to approach $19.04$. The one frequency optimizer with $A_0(38)=11$ would instead predict $A_0(50)\simeq6.35$, from the ratio $(1+t^2)/(1+(50t/38)^2)$. It cannot reproduce the $50$ MHz reference.

For the sharp calculation use the mixed frequency bound of Section 4 with
$$l=\frac{50}{38},\qquad P=\frac{38\times10^{-9}}{2\pi}a,\qquad j=\frac{38\times10^{-9}}{2\pi}194,\qquad d=\frac1{915}-\frac1{1000}.$$
The table gives the initial $38$ MHz value selected by the extremal pair, its times and the smallest factor. In all cases the required initial real contribution $PH(t_*)/t_*$ is less than $2\times10^{-10}$ s/m, so the common background is positive.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|r|c|c|r|}
\hline
$A_0(50)$ & $A_0(38)$ & Initial time in $\mu$s & Final time in ps & Least factor\\[2pt]
\hline
$9.99$  & $17.30$ & $3.72$ & $57.6$ & $64572$\\[2pt]
$11.00$ & $19.04$ & $3.38$ & $58.1$ & $58162$\\[2pt]
$11.10$ & $19.22$ & $3.35$ & $58.1$ & $57591$\\[2pt]
$12.21$ & $21.14$ & $3.04$ & $58.7$ & $51888$\\[2pt]
\hline
\end{tabular}
\end{center}
For instance $a=11$ gives $806.70065<t_*<806.70070$ by substitution, and $R\simeq58161.72$. The large number of digits specifies the solution of the model with the printed inputs. It does not specify the accuracy of the experiment.

Even using the whole illustrative interval $9.99\leq a\leq12.21$, the one frequency formula with the largest allowed $p$ and fixed $j$ gives $R>51887$. With $R=100$ the unmatched strength exceeds $0.958d$. Indeed $q=p+j$ and $2cpq-p^2-q^2=2(c-1)p(p+j)-j^2$ increases with $p$. Here $q<cp$ throughout. These bounds retain the nominal $d$ and $j$. Reducing the excess to $174$ and taking an $8$ percent drop from $1010$ m/s gives a least factor about $49136$ at $a=12.21$.

\medskip
\noindent{\bf The equilibrium speed.} There is an independent way of testing the hypothesis that only the times change. It uses no estimate of the longest molecular lifetime. It does require the representation to hold down to zero frequency. Write
$$S_j=\lim_{\omega\to0}z_j(\omega)=b_j+M_j$$
where $M_j$ is the total strength at field $j$. For slowness, $1/S_j$ is the fully relaxed speed. With equal strengths and a common background, $S_0=S_1$ whatever the displacement of the times. This is a strong physical restriction.

For instance, a change in the fully relaxed speed, however small, rules out pure motion of the lines under these assumptions. A change at one ultrasonic frequency alone need not do so.

\newpage
\begin{prop}
For a reading $x+ip$ with $x>b\geq0$ and $p>0$, the possible relaxed values at fixed $b$ are exactly
$$S\geq x+\frac{p^2}{x-b}$$
with equality only for a single time. For $2$ readings $x_j+ip_j$ with $p_j>0$ and a prescribed common $0\leq b<\min(x_0,x_1)$, a full matching by some finite factor with prescribed common $S$ exists exactly when both inequalities hold.
\end{prop}

\begin{proof}
Normalize $X(t)d\mu(t)$ to a probability measure by dividing by $x-b$. In this measure
$$E(t)=\frac{p}{x-b},\qquad E(t^2)=\frac{S-x}{x-b}$$
by $Y=tX$ and $1-X=t^2X$. The inequality is the positivity of the variance. Equality fixes the time. For a mean $m>0$ and variance $V>0$, take the points $m/2$ and $m+2V/m$, with weights giving mean $m$. The variance is $V$. Undoing the normalization gives a finite spectrum with the prescribed data. For $2$ readings the resulting spectra have the same mass $S-b$. Coupling them by their normalized product requires only finitely many time ratios.
\end{proof}

In particular suppose $S_0$ is given and compatible with the initial reading. With common $b$ and arbitrary finite displacement the least new strength required is exactly
$$\left(x_1+\frac{p_1^2}{x_1-b}-S_0\right)_+$$
since $M_1-M_0=S_1-S_0$. To attain the bound take the least admissible $S_1$ and match the smaller mass to the same amount of the larger one. Both spectra can be taken finite. This argument also allows a change of background if we count it separately. For any matching,
$$G+(b_1-b_0)\geq S_1-S_0\geq x_1+\frac{p_1^2}{x_1}-S_0$$
because the old unmatched mass is at least zero and $b_1\geq0$.

This gives a way to combine information at the 2 ends of the frequency range. If $S_0\leq S$ and $b_1-b_0\leq e$, then
$$G\geq\left(x_1+\frac{p_1^2}{x_1}-S-e\right)_+.$$
The estimate is independent of the matching factor. The initial bound can come from an equilibrium equation of state. A bound on the change of background requires information on the fast response. A speed measured at a high but finite frequency still includes all sufficiently fast lines.

For a prescribed factor one can also use the initial loss to limit the possible gain. Set $x=x_0$, $p=p_0$ and $C=S_0-x$. Think of $C$ as the part of the relaxed slowness missing at the measurement frequency. Only this part can be recovered by shortening times.

\begin{thm}
Let $x>p>0$, $C>0$, $p^2\leq xC$ and $R>1$. With a common background, every matching within $R$ satisfies
$$d-G\leq (1-R^{-2})C\,\Phi(Rp/C),\qquad
\Phi(a)=\begin{cases}a/2&(0<a\leq1)\\ a^2/(1+a^2)&(a\geq1).\end{cases}$$
The right hand side is the supremum of $d$ for full matching at given $x,p,C,R$ when the final loss and the common background $b\geq0$ are free.
\end{thm}

\begin{proof}
On the initial spectrum take the probability measure $(1-X(t))d\mu_0(t)/C$ and put $U=R/t$. Its mean is $a=Rp/C$. Each matched line makes its largest real gain by going to $t/R$. Discarded lines make a negative contribution. Thus
$$d-G\leq\int[X(t/R)-X(t)]\,d\mu_0(t)
=(1-R^{-2})C E\left(\frac{U^2}{1+U^2}\right).$$
The function $\Phi$ is a concave majorant, obtained by drawing the tangent from the origin at $1$. Jensen's inequality proves the bound.

For $a\geq1$ use $U=a$ with probability one. For $a<1$ put the probability on $\eta$ and $1$ with mean $a$, where $0<\eta<a$, and let $\eta\to0$. The expectation then tends to $a/2$. Undoing the normalization costs $CE(U^2)/R^2$ of the initial real part. This is $p^2/C\leq x$ in the first case and at most $Ca/R^2=p/R<x$ in the second. Use the remainder as background, and shorten all times by $R$.
\end{proof}

For the oxygen comparison it is enough to use $S_1>x_1$. With a common relaxed value, the initial equilibrium speed must therefore be strictly below the final ultrasonic speed. The nominal $915$ m/s would require an equilibrium speed below $915$ m/s at zero field.

Stewart, Jacobsen and Wagner \cite{SJW} give $1011$ m/s for saturated liquid oxygen at $77$ K and $0.01971$ MPa in Table 10. They estimate an uncertainty of $1$ percent for sound speeds away from the critical region. This is an equation of state value. The zero field velocity of about $1000$ m/s in Nomura et al.\ \cite{N} is itself a literature calibration. Inserting both rounded numbers as exact values for the same liquid would already give $S_0<x_0$, which violates positivity at the initial field.

A comparison with some margin avoids this problem. Suppose the initial equilibrium speed is at least $980$ m/s, the initial ultrasonic speed at most $1030$ m/s and the drop at least $7$ percent. These are illustrative assumptions. The final speed is at most $957.9$ m/s. Thus even allowing the background to change,
$$G+b_1-b_0>\frac1{957.9}-\frac1{980}>2.35\times10^{-5}\ {\rm s/m}.$$
No change of times alone can work in this range. Applying the test to a particular cell requires the initial pressure and temperature and identification of the fully relaxed limit with the adiabatic sound speed of the liquid. A finite frequency fit by itself makes no such identification.

\medskip
\noindent{\bf Testing the frequency dependence.} The $2$ minimum factor solutions have very different initial times. A low frequency experiment can distinguish the corresponding predictions.

For an initial line of mass $M$ and time $\tau$, let $F_c=1/(2\pi\tau)$ and take $b$ from the initial velocity at $38$ MHz. At a frequency $F$ the predicted speed and amplitude attenuation are
$$v(F)=\left(b+\frac{M}{1+(F/F_c)^2}\right)^{-1},\qquad
\alpha(F)=\frac{M}{\tau}\frac{(F/F_c)^2}{1+(F/F_c)^2}.$$
Here are the results with the reference value $11$ imposed at the frequency indicated in the column heading. Speeds are in m/s and attenuations in inverse meters. The leftmost column is in kHz.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|rr|rr|}
\hline
& \multicolumn{2}{c|}{$38$ MHz reference} & \multicolumn{2}{c|}{$50$ MHz reference}\\[2pt]
$F$ in kHz & $v$ & $\alpha$ & $v$ & $\alpha$\\[2pt]
\hline
$10$ & $924.3$ & $1.89$ & $918.4$ & $1.19$\\[2pt]
$30$ & $959.8$ & $8.72$ & $938.0$ & $7.94$\\[2pt]
$50$ & $979.2$ & $12.26$ & $958.1$ & $14.57$\\[2pt]
$100$ & $993.6$ & $14.79$ & $983.4$ & $22.51$\\[2pt]
$300$ & $999.2$ & $15.75$ & $997.8$ & $26.84$\\[2pt]
$1000$ & $999.9$ & $15.87$ & $999.8$ & $27.44$\\[2pt]
\hline
\end{tabular}
\end{center}
Both extrapolations give a limiting speed just below $915$ m/s. At $1$ MHz the difference between the 2 predictions is about $0.14$ m/s, while at $30$ kHz it exceeds $21$ m/s. The latter frequency has a wavelength of about $3$ cm. A resonant cell at zero field could therefore be more useful for testing these particular spectra than the short path used in the pulsed field experiment.

Another test uses an absolute calibration of the zero field loss at $2$ frequencies under the same conditions. For instance, if $A(210\ {\rm MHz})$ at zero field were at least $0.9$ times $A(38\ {\rm MHz})$, then $E_l\leq0.1p$ for $l=210/38$. The simple bound from Section 4 would give, for the nominal initial and final readings at $38$ MHz,
$$R\geq[1-(38/210)^2]\frac{d^2}{0.1pq}>10^6$$
for full matching. This is a conditional prediction. A common value used to normalize different field traces cannot provide this independent calibration.

These tests answer different questions. A slow resonance near $30$ kHz would probe the single line which minimizes the displacement. Ruling out this line leaves more complicated spectra possible. The comparison with the equilibrium sound speed constrains every displacement under the stated assumptions on the relaxed limit.
\medskip
\noindent{\bf Calibration at zero field.} What do we know about the reference attenuation itself? At $44.4$ MHz Galt \cite{Galt} found an amplitude attenuation of about $0.17$ per cm in liquid oxygen at $70$ and $87$ K. In our units this gives $A=8.6$. Table IV of Victor \cite{V} compares these values with $11.6$ and $11.0$ at $50$ MHz and temperatures $70.2$ and $86.1$ K. Victor discusses a possible systematic error in the comparison.

In a positive relaxation spectrum $A$ decreases with frequency. For example, to transfer the first pair of measurements to a common state and to respect even this ordering, a common relative tolerance $e$ about the printed values must satisfy
$$8.6(1+e)\geq11.6(1-e),\qquad e\geq3/20.2\simeq.149.$$
The initial line with $\tau=3.38$ microseconds would give an almost constant $\alpha$ at both frequencies and would require about $.262$ instead, replacing $11.6$ by $11.6(50/44.4)^2$. Normalizing this line by $A(50)=11$ gives $A(44.4)\simeq13.95$. These discrepancies caution against identifying the minimizing line with the liquid. The experiments do not give a matched frequency scan at $77$ K.

There is a large separation of predictions at hypersonic frequencies. With weak damping and negligible local dispersion the full Brillouin width at half maximum in Hz is about $\alpha v/\pi$. Indeed a mode whose amplitude decays as $\exp(-\alpha v t)$ gives a Lorentzian of half width $\alpha v$ in angular frequency. At $3$ GHz and $v=1000$ m/s the same initial line predicts $\alpha\simeq27.5$ per meter and a width of $8.75$ kHz. Keeping $A=11$ would give $31.5$ MHz. A velocity comparison alone cannot decide between these widths. Clouter, Kiefte and Morgan \cite{CKM} studied both shift and width. In the measurements described by Morgan \cite{Morgan} the oxygen range starts at $90.19$ K. We use no inferred width at $77$ K.

A high frequency calibration can be used even if the absolute ultrasonic reference is at $50$ MHz. Write $a,b,c$ for the zero field values of $A$ at frequencies $u<v<w$, respectively. Positivity gives
$$a-b\leq \frac{(v/u)^2-1}{1-(v/w)^2}(b-c).$$
Indeed on each line the ratio of the differences is
$$\frac{v^2-u^2}{w^2-v^2}\frac{1+(2\pi w\tau)^2}{1+(2\pi u\tau)^2}$$
which increases to the stated coefficient. Integration proves the bound, sharp for very long times.

For instance take $u,v,w=38,50,3000$ MHz respectively, $b=11$ and $c\geq.9b$. Then $a<11.805$ and $a-c<1.905$. Put $k=38\cdot10^{-9}/(2\pi)$, $d=1/915-1/1000$. With the nominal loss difference $194$ and common background the frequency bound gives
$$R\geq\frac{[1-(38/3000)^2]d^2}{k^2(a+194)(a-c)}>6\cdot10^5.$$
If the background supplies a fraction $f$ of the real increase, $0\leq f<1$, the same argument gives the bound multiplied by $(1-f)^2$. The numerical hypothesis on $c$ needs an independent measurement.

\medskip
\noindent{\bf A test using magnetic susceptibility.} What additional measurement could put a bound on the elastic part itself? The expansion of a liquid in a field gives a cross response. A process producing much of this expansion must also respond to compression if the available magnetic susceptibility is small. We give a quantitative version for a positive spectrum in the density weighted compliance. This uses the square of the slowness. A single line in one observable need not be a single line in the other.

At an operating point of mass density $\rho$, take as inputs a small pressure divided by $\rho$ and a small change of field. The conjugate variables per unit mass are fractional compression and magnetic moment per unit mass. Indeed the pressure work to first order uses the specific volume $1/\rho$. Hold the entropy fixed and use $B$ as the field conjugate to the moment. The mechanical diagonal entry of the static response is $\rho$ times the adiabatic compressibility. The off diagonal entry is $-k$ where $k=\partial_B\log V$ at fixed pressure and entropy, with $V=1/\rho$. We assume a common thermodynamic path for these derivatives.

Consider the processes responsible for an added relaxation spectrum. Write $-k_s$ for their part of the cross response and $\chi$ for an upper bound on their magnetic susceptibility per unit mass. We assume their static response matrix is positive semidefinite. For example, eliminating real internal variables with energy $q^t Hq/2-q^t Lp$ for inputs $p$ gives $L^t H^{-1}L$ when $H>0$. Other independent positive contributions permit the total susceptibility to be used as an upper bound.

\begin{thm}
Let the added mechanical response at $\omega$ be
$$X+iY=F+\int\frac{d\nu(t)}{1-i\omega t},\qquad X>F\geq0,\quad Y>0,$$
with the static mechanical weight of the processes in question equal to $M=\int d\nu$. Put $R=X-F$. If $0<t\leq T$ on the spectrum and $\chi>0$, then
$$Y\leq\omega TR,\qquad
R+Y^2/R\leq M\leq R+\omega TY,\qquad k_s^2\leq\chi M.$$
The upper bound for $M$ is strict when $Y<\omega TR$. With this convention the inequalities are sufficient in the positive response model.
\end{thm}

\begin{proof}
Normalize $d\nu/(1+\omega^2t^2)$ by $R$. The variable $u=\omega t$ then has mean $Y/R$ and second moment $M/R-1$. Use the square of the mean and $u^2\leq\omega T u$. Equality in the latter requires $t=T$. For a mean $a<\omega T$ the distributions of mean $a$ on $b,\omega T$ with $0<b\leq a$ have variances $(a-b)(\omega T-a)$. They realize the full interval. Undo the normalization to recover $\nu$.

The last inequality is the determinant condition. Conversely multiply the scalar measure by the outer product of $(1,-k_s/M)^t$ with itself. This realizes the desired cross entry at a susceptibility cost $k_s^2/M$.
\end{proof}

A measurement giving $|k_s|\geq k_0$ would therefore imply
$$F\leq X+\omega TY-k_0^2/\chi.$$
A bound on the times matters here. Without it the second moment can be arbitrarily large at fixed mean.

\medskip
\noindent{\bf How much expansion can the relaxing part produce?} We illustrate the test at $38$ MHz. To keep the reference subtraction explicit use
$$X+iY=z_B^2-z_0^2,\qquad z_b=\frac1{v_b}+\frac{i f A_b\,10^{-15}}{2\pi}.$$
Here the reference contribution to $\rho$ times the compliance is carried over unchanged. It is the product which is kept fixed. A subtraction in the compliance alone would involve the density ratio as well.

Suppose that the fast increment in this observable is the difference of the squares of the real background slownesses $r_B^{-5/2}/v_0$ and $1/v_0$. Use also the derivative of the assumed volume law. Thus we take
$$F=\frac{r_B^{-5}-1}{v_0^2},\qquad k=\frac{.056 B}{90^2 r_B}.$$
The latter is an estimate of the total expansion derivative, with no division into processes implied. The following table uses the nominal speeds and losses. The bottom rows give the magnetic susceptibility required if the slow part alone accounted for this whole derivative. Susceptibilities are in J/(kg T$^2$).
\begin{center}
\begin{tabular}{|l|rr|}
\hline
Field in T & $55$ & $90$\\[2pt]
\hline
$10^4 k$ in inverse tesla & $3.843$ & $6.401$\\
$10^9 X$ in s$^2$/m$^2$ & $85.07$ & $194.42$\\
$10^9 Y$ in s$^2$/m$^2$ & $.560$ & $2.577$\\
$10^9 F$ in s$^2$/m$^2$ & $53.96$ & $152.57$\\
$Y/(\omega R)$ in ps & $75.40$ & $257.91$\\
$k^2/(R+Y^2/R)$ for a single time & $4.75$ & $9.76$\\
$k^2/(R+\omega TY)$ for $T=1$ ns & $4.73$ & $9.65$\\[2pt]
\hline
\end{tabular}
\end{center}
For comparison we can compute a scale for $\chi$ without using sound. Take independent pairs of spin $1$ molecules at $77$ K with exchange $J$ and $\gamma=g\mu_B/k_B=1.343428$ K/T. Write $m$ for the sum of the $2$ magnetic projections. The weights for total spin $s$ and projection $m$ are proportional to
$$\exp((s(s+1)J/k_B+\gamma Bm)/77).$$
Differentiating the thermal mean gives the isothermal mass susceptibility
$$\chi_T=\frac{8.31446\,\gamma^2}{2\cdot.0319988\cdot77}\,Var(m).$$
At $90$ T the values for $J/k_B=-15,-42,0$ K are about $1.84,1.82,1.52$. An isothermal susceptibility bounds the adiabatic one for the same stable system at fixed pressure, by the Schur complement in the thermal variable. The independent pairs give illustrative scales only.

For example, assume $\chi\leq2$ and $T=1$ ns. At $90$ T the printed inputs then give $|k_s|/k<.456$. Conversely if the slow processes account for at least half the derivative, then $F/X<.740$, compared with $.785$ in the density example. Keeping that example and requiring half the derivative would force a time above $15$ ns. These alternatives concern the assignment of the expansion to the relaxing part. The full expansion cannot simply be substituted for $k_s$ without such an assignment.

In particular the magnetic expansion and the acoustic loss can each be large even if the modes responsible for the two effects have very little overlap.

\section{Magnetic properties of oxygen pairs}

An optical experiment suggests a more specific question about the acoustic loss. In liquid oxygen, 2 molecules can absorb one photon together. The intensity of the bimolecular absorption bands decreases in a magnetic field. Uyeda, Yamagishi and Date \cite{UYD2} interpreted the effect in terms of the probability of finding a pair in a spin singlet. Nomura et al.\ \cite{N} followed the bands at $1.98$ and $2.15$ eV up to fields above $100$ T.

Suppose that one could explain the extra sound absorption simply by counting how many singlet pairs disappear. Pairs with different orientations can have very different exchange energies. We would like a test which works without knowing the distribution of these energies.

We use the convention of equations (8) and (9) in Nomura et al.\ \cite{N}. For a pair of spin $1$ molecules, let $J$ be the exchange energy and set
$$a=\exp\left(\frac{2J}{k_BT}\right),\qquad x=\frac{g\mu_B B}{k_BT},\qquad y=\cosh x-1.$$
The allowed total spins are $0,1,2$. Relative to the singlet, the statistical weights at zero field are $1,a,a^3$ per magnetic sublevel. Summing over the magnetic quantum numbers gives
$$\begin{aligned}
Z_a(y)&=1+a(1+2\cosh x)+a^3(1+2\cosh x+2\cosh 2x)\\
&=Z_0+Cy+Dy^2,\\
Z_0&=1+3a+5a^3,\qquad C=2a+10a^3,\qquad D=4a^3.
\end{aligned}$$
Thus the singlet probability is $1/Z_a(y)$ and its fractional decrease from zero field is
$$L_a(y)=1-\frac{Z_0}{Z_a(y)}.$$
The optical model gives this population law. We make an additional hypothesis for sound. Suppose that at a fixed frequency each kind of pair contributes an amount proportional to its depletion, with a positive coefficient independent of the field. The initial abundance and the coupling to compression can both enter this coefficient. We allow them to depend arbitrarily on the type of pair.

\begin{thm}
Let $g,T>0$ be fixed and let $E(B)=\int L_a(y(B))\,d\nu(a)$ for a finite nonzero positive measure on $a>0$. Then $E$ is strictly increasing and strictly concave as a function of $y$. In particular
$$1<\frac{E(B_2)}{E(B_1)}<\frac{\cosh(g\mu_B B_2/(k_BT))-1}{\cosh(g\mu_B B_1/(k_BT))-1}$$
for $0<B_1<B_2$. The upper bound is sharp even if only antiferromagnetic exchange energies are allowed.
\end{thm}

\begin{proof}
The first derivative of $L_a$ is $Z_0(C+2Dy)/Z_a(y)^2>0$. Its second derivative is
$$L_a''(y)=\frac{2Z_0}{Z_a(y)^3}\left(DZ_0-C^2-3CDy-3D^2y^2\right)<0$$
since $C^2-DZ_0=4a^2(1-a+7a^2+20a^4)>0$. Integrate the strict inequalities for monotonicity and concavity of the individual functions. The ratio bound follows from the chord through the origin. As $a\to0$, $L_a(y)/(2a)\to y$ at fixed $y$. Single exchange energies with $J\to-\infty$ approach the upper bound.
\end{proof}

For the numerical comparison take $g=2$, $\mu_B/k_B=0.671714$ K/T and $T=77$ K. In their optical calculation at $79$ K, Nomura et al.\ \cite{N} used $J/k_B=-15$ K. We use this exchange energy at $77$ K to illustrate a single type of pair. The last column gives the lower limit on $A_B$ for any mixture explaining the entire rise from $11$ to $205$, by applying the theorem to $E(B)=A_B-A_0$ and comparing with $90$ T.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|c|c|r|r|}
\hline
$B$ in T & $y$ & $L_a(y)$ & $A_B$ used & $11+194y/y(90)$\\[2pt]
\hline
$55$ & $0.497$ & $0.355$ & $55$ & $74.9$\\[2pt]
$70$ & $0.843$ & $0.503$ & $97$ & $119.5$\\[2pt]
$80$ & $1.143$ & $0.594$ & $143$ & $158.0$\\[2pt]
$90$ & $1.508$ & $0.676$ & $205$ & $205.0$\\[2pt]
\hline
\end{tabular}
\end{center}
The optical column is calculated. No simultaneous optical and acoustic measurement is assumed. Between $55$ and $90$ T the single exchange energy predicts a ratio $1.90$ of the depletions. The largest possible limiting ratio for an arbitrary mixture is $3.035$. The nominal acoustic inputs give $194/44\simeq4.41$. With $J/k_B=-15$ K, the excess loss per unit depletion would have to grow by a factor $4.41/1.90\simeq2.32$.

Even allowing $A_{55}$ to reach $60$, the mixture would require $A_{90}<11+49(3.035)<160$. If there are other contributions to the excess, each positive at both fields, the mixture can supply at most $49(3.035)$ of the $194$ units. At least $23$ percent of the nominal excess is then left over. A test independent of any common additive offset uses the slopes from $55$ to $70$ T and from $70$ to $90$ T. In units of $A$ per unit of $y$ they are about $121$ and $162$, in the opposite order to that required by concavity.

One may object that the population should determine the dissipative coefficient $\mathcal H$ before converting it to attenuation. To test this version we use $E(B)=\mathcal H_B/\mathcal H_0-1$, with the density extrapolation of Section 1. We also try $185$ for the last reading, near the lower end of the error bar drawn by Nomura et al.\ \cite{N}. The table gives ratios of excesses from $55$ to $90$ T.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|r|c|c|}
\hline
$A_{55}$ & $A_{90}$ & Ratio for $A$ & Ratio for $\mathcal H$\\[2pt]
\hline
$45$ & $205$ & $5.71$ & $4.99$\\[2pt]
$55$ & $205$ & $4.41$ & $3.81$\\[2pt]
$60$ & $205$ & $3.96$ & $3.41$\\[2pt]
$60$ & $185$ & $3.55$ & $3.05$\\[2pt]
\hline
\end{tabular}
\end{center}
The last entry is close to the ceiling $3.035$. Even the change of a common temperature from $77$ to $75$ K raises the ceiling to $3.055$. The comparison for $\mathcal H$ is sensitive to the assumed density, the absolute calibration and the temperature. To see the effect of calibration, let $A_0(38)=a_0$, $\Delta A_B=A_B-A_0$ and $F_B=rw^3$. Then
$$\frac{\mathcal H_B}{\mathcal H_0}-1=\frac{F_B\Delta A_B-(1-F_B)a_0}{a_0}.$$
Keeping the central differences $44$ and $194$ and using $a_0=19.04$ instead of $11$ changes the ratio from $3.81$ to $3.86$. The ratio of the differences of $A$ itself is independent of this choice.

The restriction here concerns a specific link between populations and sound. A compression may change the exchange energy, the lifetime of a configuration or its coupling to the sound wave. The number of available pairs may also depend on the field. Any of these effects can change the weights in the mixture. The optical population model by itself makes no prediction of an acoustic attenuation coefficient.

\medskip
\noindent{\bf Reading the error bar.} What is the status of the comparison $3.035$ versus $4.41$? Figure 4 of Nomura et al.\ \cite{N} shows one error bar, at $90$ T. We find no specification of its coverage, corresponding bar at $55$ T or covariance of the $2$ readings. The estimate from $5$ repetitions concerns the sound velocity in Figure 5, in a different experiment.

We went back to the black $38$ MHz curve. The following details allow a check of the readings. In a $1224$ by $1584$ rendering of page 4 of the preprint by Nomura et al.\ \cite{N}, with indices starting at zero at the upper left, the axis ticks give approximately
$$X=203+3.60B,\qquad Y=423.5-1.246 A.$$
We take the range of dark, nearly neutral pixels in the $3$ columns centered at $X$, restricting the search to the neighborhood of the trace. The code gives the windows and color cutoffs. The caps of the separate vertical bar are at rows $141$ and $191$, or about $227$ and $187$. These numbers refer to the plotted ordinate.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|c|c|c|c|}
\hline
$B$ in T & Column & Rows & Visible range of $A$ & Range used\\[2pt]
\hline
$10$ & $239$ & $403$-$405$ & $14.8$-$16.5$ & $10$-$20$\\[2pt]
$55$ & $401$ & $355$-$366$ & $46.1$-$55.0$ & $45$-$60$\\[2pt]
$60$ & $419$ & $333$-$349$ & $59.8$-$72.6$ & $55$-$75$\\[2pt]
$65$ & $437$ & $321$-$332$ & $73.4$-$82.3$ & $70$-$85$\\[2pt]
$70$ & $455$ & $298$-$309$ & $91.9$-$100.7$ & $90$-$105$\\[2pt]
$90$ & $527$ & $165$-$173$ & $201.0$-$207.5$ & $185$-$230$\\[2pt]
\hline
\end{tabular}
\end{center}
There are several branches near $55$ T, partly covered by a colored curve. At the top of the pulse the trace ends at column $526$. The spread of the ink depends on line thickness and rendering. We use the last column as a deterministic sensitivity test. These intervals have no assigned probability.

With $A_0=11$ the lowest possible ratio in this test is $174/49=3.551\ldots$. To accommodate $A_{90}=185$ by singlet depletion alone would require $A_{55}>68.33$. The same calculation at $65$ T requires $A_{65}>93.50$, compared with the upper input $85$. Thus the result does not depend on resolving the branches at $55$ T.

An error in the original reference pulse could shift all the increments by the same amount. Concavity also gives a test using only nonzero fields. Indeed
$$\frac{A_{90}-A_{10}}{A_{55}-A_{10}}<\frac{y(90)-y(10)}{y(55)-y(10)}\simeq3.0995$$
whereas the last column gives a lower bound $175/50=3.5$. This comparison survives any common positive scale and common additive offset. A field dependent change of the transmission factors would require separate control.

The most useful experimental quantity for the original comparison is the signed difference
$$X=\Delta A_{90}-c\Delta A_{55},\qquad c=\frac{y(90)}{y(55)}.$$
With $g=2$ and $T=77$ K the nominal value is $60.46$ units. The lower limit in our intervals is $25.29$ units after rounding. Estimating $X$ on each sweep, with the same reference pulse at both fields, would retain the correlation between the errors. A positive lower confidence limit for the true contrast, allowing for systematic errors, would exclude the fixed weight model under these conditions.

\medskip
\noindent{\bf A test on the pulses.} An amplitude measurement can also test the original model for the excess in $A$. Take the same path and frequency at $0$, $55$ and $90$ T and write $P_B=a_B/a_0$ for the transmitted amplitude ratio after correction for reflection and instrumental effects. At $77$ K and $g=2$, the singlet hypothesis for the excess in $A$ requires
$$P_{90}>P_{55}^{\,c},\qquad c=\frac{y(90)}{y(55)}\simeq3.035.$$
For the $5$ mm example at $38$ MHz, $P_{55}\simeq0.728$ would require $P_{90}$ above about $0.381$, compared with $0.246$ from the rounded inputs. This test needs no absolute zero field absorption. If each log amplitude ratio can move by at most $\delta$, the inequality requires
$$\delta>\frac{0.00722(194-44c)}{1+c}\simeq0.108.$$
Indeed the most favorable changes increase $\log P_{90}$ and decrease $\log P_{55}$. This gives a scale for the required corrections. The $2$ ratios share a reference pulse.

\medskip
\noindent{\bf Exchange energies and the best fit.} How far would we have to move the entire curve in order to explain it by a distribution of exchange energies? This question has a simple exact answer for the readings under consideration.

\begin{lem}
For $0<y<Y$, the ratio $L_a(Y)/L_a(y)$ is strictly decreasing in $a>0$. Its upper limit is $Y/y$ and its lower limit is $L_\infty(Y)/L_\infty(y)$, where
$$L_\infty(y)=\frac{10y+4y^2}{5+10y+4y^2}$$
is the limiting depletion as $a\to\infty$.
\end{lem}

\begin{proof}
Put $p=C/Z_0$, $q=D/Z_0$, $r=q/p$ with the notation of the partition function. Differentiating with respect to $a$ gives
$$\frac{\partial}{\partial a}\log L_a(y)=
\frac{p'+q'y}{p+(q+p^2)y+2pqy^2+q^2y^3}.$$
Here $p',q'>0$. The right hand side decreases strictly in $y$, since $p'(q+p^2)-q'p=p^2(p'-r')$ and
$$\frac{Z_0^2(1+5a^2)^2}{2}(p'-r')=(1-a)^2+12a^2+2a^3+155a^4+140a^5+375a^6+450a^7.$$
Indeed the derivative of the quotient has negative constant term in its numerator and the higher terms have the same sign. Subtraction of the logarithmic derivatives proves the claim. The limits follow from the formula for $L_a$.
\end{proof}

Let $0<B_1<\ldots<B_n$ and write $y_i=y(B_i)$. A lower bound $J/k_B\geq-M$ amounts to $a\geq a_*=e^{-2M/T}$. Set $l_i=L_{a_*}(y_i)$ in this case and $l_i=y_i$ if there is no cutoff. We write $S_i=\int L_a(y_i)\,d\nu(a)$, with the same admissible positive measure at every field.

\begin{thm}
Suppose $e_i,w_i>0$, $n\geq2$ and $e_i/l_i$ is increasing in the weak sense. Then
$$\inf_\nu\max_i\frac{|S_i-e_i|}{w_i}
=\max_{i<j}\frac{e_j l_i-e_i l_j}{w_j l_i+w_i l_j}$$
for the prescribed cutoff or for unrestricted exchange. With a cutoff a single exchange energy at the cutoff suffices. Without a cutoff the infimum is not attained.
\end{thm}

\begin{proof}
The lemma gives $S_j/l_j\leq S_i/l_i$ for $i<j$, strictly without a cutoff. Thus an error at most $\delta$ requires $(e_j-\delta w_j)/l_j\leq(e_i+\delta w_i)/l_i$. This gives the lower bound. Conversely the intervals $[(e_i-\delta w_i)/l_i,(e_i+\delta w_i)/l_i]$ intersect at the displayed maximum. Indeed the reversed inequalities follow from the ordering of the centers. Choose a positive common point $k$. The vector $kl_i$ works, exactly at the cutoff or in the limit by taking mass $k/(2a)$ at $a\to0$. Equality for a maximizing pair rules out attainment in the unrestricted case.
\end{proof}

For the $8$ fields in Section 5 the values of $e_i=A_{B_i}-11$ divided by $y_i$ are
$$88.56,\quad90.03,\quad93.71,\quad101.99,\quad108.58,\quad115.50,\quad123.81,\quad128.66.$$
The order persists for every cutoff by concavity. Here are the least uniform errors, with $w_i=1$. The last column gives the multiplier of the extremal shape $l_i$. We give the limiting values in the last row.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|c|r|r|}
\hline
$M$ in K & Fields giving the bound & Error in $A$ & Multiplier\\[2pt]
\hline
$0$ & $60,90$ & $43.86$ & $199.84$\\[2pt]
$15$ & $60,90$ & $38.97$ & $229.44$\\[2pt]
$30$ & $60,90$ & $33.34$ & $284.21$\\[2pt]
$60$ & $65,90$ & $25.90$ & $496.05$\\[2pt]
$90$ & $65,90$ & $22.48$ & $880.81$\\[2pt]
$150$ & $65,90$ & $18.59$ & $3202.31$\\[2pt]
$\infty$ & $65,90$ & $16.95$ & $117.41$\\[2pt]
\hline
\end{tabular}
\end{center}
For example, the last entry in the error column is
$$\frac{194y(65)-67y(90)}{y(65)+y(90)}\simeq16.9504.$$
Using $w_i=e_i$ instead gives a relative error of $18.46$ percent, with the extremal pair now $55,90$. A common multiplicative calibration of all the excesses cancels in this second test.

Suppose we allow an error of $20$ units at every field, the approximate half width of the one published bar. This deliberately gives the lower fields considerable freedom. The fixed weight hypothesis now passes, but at a price. At $65$ and $90$ T we need $S_{90}/S_{65}\geq174/87=2$, using the fields as indices. The limiting exchange is given by
$$L_a(y(90))=2L_a(y(65)),\qquad a=e^{-2M/77}.$$
The ratio lemma gives uniqueness. Substitution gives $121.73079<M<121.73081$ K. Taking this exchange alone and multiplying by $87/L_a(y(65))$ gives the following signed errors, in order of increasing field,
$$17.38,\quad19.57,\quad20,\quad15.71,\quad10.72,\quad3.09,\quad-9.16,\quad-20.$$
Thus $121.73$ K is the sharp threshold to the indicated precision. The equality case requires the measure to be concentrated at this exchange by strict monotonicity.

How much of this conclusion depends on giving the $65$ T reading the full allowance of $20$ units? Even with no cutoff, keeping the lower value $174$ at $90$ T requires
$$S_{65}>174\,\frac{y(65)}{y(90)}\simeq82.50.$$
The nominal excess at $65$ T is $67$. Thus an upper error of $15$ units there would already rule out the model, whatever errors we allow at the other $6$ fields.

Even without a cutoff, let $p$ be the share of $S_{65}$ coming from $J/k_B<-30$ K. With $r=1.61213\ldots$ the ratio for $-30$ K and $c=y(90)/y(65)=2.10898\ldots$, we have $2\leq S_{90}/S_{65}\leq r(1-p)+cp$. This requires over $78$ percent of $S_{65}$ from this range. Its share at $90$ T is at least $1-r(1-p)/2$, hence over $82$ percent. These are shares of the excess acoustic loss. The exchange energies used by Nomura et al.\ \cite{N} in Figure 10 are examples and give no support bound for the acoustic measure.

For the printed inputs the code checks the active pair, the error interval $16.95043$-$16.95044$ and the exchange threshold by rational arithmetic. For $0\leq x\leq5$ it sums the exponential series through degree $50$ and bounds the rest by $x^{51}/(51!(1-x/52))$. The extra digits locate the mathematical boundary of the error set. For the experiment the important distinction is between improving the reference subtraction, which affects every excess, and improving just one reading near the middle of the pulse.

\newpage
\section{The missing attenuation}

How much loss must be supplied by another mechanism? Use the narrower intervals read from the graph, writing $S_i$ for the predicted loss from depletion and $l_i$ for its extremal shape. They imply a lower bound on an additional process without requiring any relation between its values at the different fields.

\begin{prop}
At $2$ fields write $e_i=S_i+P_i$ with $P_i\geq0$. Suppose $0<e_1\leq U$, $e_2\geq V$ and $V>cU$, where $c=l_2/l_1$. Then
$$P_2\geq V-cU,\qquad \frac{P_2}{e_2}\geq1-\frac{cU}{V}.$$
If instead $e_i=k_i S_i$ with $k_i>0$, then $k_2/k_1\geq V/(cU)$. All $3$ bounds are sharp, in the sense of infima, under these assumptions.
\end{prop}

\begin{proof}
We have $S_2\leq cS_1$. In the first case $S_1\leq U$ and in the second case $e_2/e_1\leq ck_2/k_1$. For sharpness take $e_1=U$, $e_2=V$ and normalize the extremal shape to $S_1=U$, using a limiting sequence when needed.
\end{proof}

For the excess in $A$ between $55$ and $90$ T this gives the following results. The percentages and factors are rounded.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|c|c|c|r|r|}
\hline
$M$ in K & $(U,V)$ & $c$ & Least missing share & Least $k_2/k_1$\\[2pt]
\hline
$\infty$ & $(44,194)$ & $3.035$ & $31.2\%$ & $1.453$\\[2pt]
$\infty$ & $(49,174)$ & $3.035$ & $14.5\%$ & $1.170$\\[2pt]
$30$ & $(49,174)$ & $2.133$ & $39.9\%$ & $1.665$\\[2pt]
$15$ & $(49,174)$ & $1.903$ & $46.4\%$ & $1.866$\\[2pt]
\hline
\end{tabular}
\end{center}
In the second row, at least $25.28$ units of the excess remain. Over $5$ mm at $38$ MHz these units alone multiply the amplitude by at most about $0.833$. An error in the transmission factors large enough to have this effect could also contribute to the discrepancy.

This argument uses $P_1\geq0$. A signed correction could instead subtract loss at the lower field. For errors $\eta_i$ in the excesses one must compare $e_2-ce_1$ with $c\eta_1-\eta_2$, where the true readings are $e_i+\eta_i$. With a covariance matrix $\Sigma$ for the $2$ errors the variance of this contrast would be
$$c^2\Sigma_{11}+\Sigma_{22}-2c\Sigma_{12}.$$
Neither covariance nor a sampling law is available from the graph. The bounds above answer questions about specified error sets. They do not give a significance level.

\medskip
\noindent{\bf Temperature and magnetic field.} The upper ratio $c=y(90)/y(55)$ increases with $g/T$. Indeed $y(B)=2\sinh^2(g\mu_BB/(2k_BT))$, and $x\coth x$ increases for $x>0$. Khudyakov and Minaev \cite{KM} discuss molecular spin factors close to $2.0023$ and $2.0052$. We use $2\leq g\leq2.01$ for illustration, with no determination of $g$ for liquid pairs.

At a common temperature $T\geq75$ K the upper ratio is then below $3.059$. Even replacing $55,90$ by $54,91$ T raises it only to $3.269$ after rounding. This leaves a gap for the direct loss test with the same input intervals. The test after the density and velocity correction is more delicate. For $A_{55}=60$, $A_{90}=185$, $A_0=11$ and the nominal densities, a velocity drop at $90$ T of $8.66$ instead of $8.50$ percent already brings the corrected ratio below the $77$ K ceiling at $g=2$.

What about heating during the pulse? Nomura et al.\ \cite{N} measured the temperature before the pulse and argued from reversibility that heating was small. The magnetocaloric measurements of Nomura et al.\ \cite{NM} include the liquid and give a leading quadratic law. We test a rise of up to $1$ K at $50$ T extrapolated quadratically. We compare the singlet probability to its actual initial value, including thermal changes of the zero field population.

\begin{prop}
Let $T_B=T_0+\kappa B^2$ in K with $75\leq T_0\leq80$, $0\leq\kappa\leq1/2500$ and $B$ in T. Take $2\leq g\leq2.01$ and $-30\leq J/k_B\leq0$ in K. With $a_B=\exp(2J/(k_BT_B))$ the fractional loss of singlets
$$1-\frac{Z_{a_0}(0)}{Z_{a_B}(y(B,T_B))}$$
has $90$ to $55$ T ratio at most $y(90,T_0)/y(55,T_0)$. The same bound holds for positive mixtures at fixed $g$ with field independent coefficients.
\end{prop}

\begin{proof}
Put $B_1=55$, $B_2=90$, $s_i=1/T_{B_i}$, $a_i=a_{B_i}$ and $\delta=s_1-s_2$. Write the loss as $D+L-DL$ with $D=1-Z_{a_0}(0)/Z_{a_B}(0)$ and $L=L_{a_B}(y(B,T_B))$. At a fixed $y$ the numerator of $L$ grows by at most $(a_2/a_1)^3\leq e^{180\delta}$, and its denominator increases or stays fixed. At $90$ T the logarithmic derivative of $y$ with respect to inverse temperature $s$ is $b\coth(bs/2)>181$ for $b=90g\mu_B/k_B$, $s\leq1/75$. Thus $y(90,T_{B_2})/y(90,T_{B_1})\leq e^{-181\delta}$. Combining the bound $e^{180\delta}$ with concavity at fixed $a_1$ gives $L_2/L_1\leq y(90,T_{B_1})/y(55,T_{B_1})$.

For $D$, the change in the zero field partition function is a positive sum of terms proportional to $e^{p(s_0-s_i)}-1$ with $0\leq p\leq180$ and $s_0=1/T_0$. Writing these differences as integrals of the exponential gives
$$D_2\leq D_1\frac{90^2}{55^2}\exp(180\delta)\leq 2.858D_1$$
since $(s_0-s_2)/(s_0-s_1)\leq(90/55)^2$ for $\kappa>0$ and $\delta\leq2.03/75^2$. The case $\kappa=0$ gives $D_i=0$.

The common temperature ratio is at least $3.007$ on the stated interval, so it bounds both contributions. Finally if each of $D,L$ grows by at most a factor $c\geq1$, so does $D+L-DL$. This follows by monotonicity on the unit square if $cD_1,cL_1\leq1$, and otherwise by the bound $D_2+L_2-D_2L_2\leq1$.
\end{proof}

There is a genuine limitation here. For $\kappa>0$ and $J\to-\infty$ the fractional loss at either positive field is asymptotic to $(3+2y(B,T_B))a_B$. The ratio of the $2$ losses tends to infinity because $a_2/a_1\to\infty$. A small amount of heating and an unrestricted distribution of exchange energies cannot in general be treated by the isothermal theorem.

\medskip
\noindent{\bf Compression of a pair.} There is a second way to ask what is missing. It avoids the reading at $55$ T altogether. How much dissipation can the spin degrees of freedom of a pair give if a sound wave changes its exchange energy?

Modulation of the exchange interaction by sound has been studied for magnetic solids, for instance by Tani and Mori \cite{TM}. We consider a simple model for independent pairs in the liquid. Let a compression $\varepsilon$ shift the energy of each state of total spin $s$ by $-\varepsilon q_s$, where $s=0,1,2$. Differentiating the equilibrium mean of $q$ gives $V_B(q)/(k_BT)$, where $V_B$ denotes variance for the probabilities
$$\frac{(1,3ja,5ha^3)}{1+3ja+5ha^3},\qquad
j=\frac{1+2\cosh x}{3},\qquad h=\frac{1+2\cosh x+2\cosh(2x)}5.$$
If the mean returns to equilibrium exponentially with time $\tau$, its linear response to $e^{-i\omega t}$ is multiplied by $(1-i\omega\tau)^{-1}$. The imaginary part of the susceptibility divided by $\omega$ is then
$$\frac{V_B(q)}{k_BT}\frac{\tau}{1+\omega^2\tau^2}.$$
We take a positive sum or integral of these terms, including the number of pairs per unit volume in the weights, and add a fixed background $\geq0$. The result models the dissipative coefficient $\mathcal H_B$ of Section 1. The total coefficient includes all these terms at zero field as well.

There are $2$ natural cases. The compression can distinguish all $3$ multiplets independently. Alternatively, only the Heisenberg exchange changes. In the latter case the changes of the multiplet energies are proportional to $s(s+1)$ up to an additive constant, so a rescaling and translation give $q=(0,1,3)$.

\begin{thm}
At fixed temperature and exchange, for every real $q=(q_0,q_1,q_2)$ one has
$$V_B(q)\leq h\,V_0(q).$$
For $q=(0,1,3)$ one has the stronger high field estimate
$$V_B(q)\leq\max(2,j)\,V_0(q).$$
The first constant is sharp, and the second is sharp when $j\geq2$, allowing arbitrary antiferromagnetic exchange energies.
\end{thm}

\begin{proof}
The ratio of each probability to its zero field value is at most $h$ since $1\leq j\leq h$ and the partition function increases. Apply this to $(q-c)^2$ with $c$ the zero field mean, then minimize at field $B$. Taking $q=(0,0,1)$ and $a\to0$ gives sharpness.

For the exchange calculation put $t=j-1$, so that $h=1+3t+9t^2/5$. Using the pairwise differences of the $3$ values of $q$ gives the variance ratio $D/A$ with
$$\begin{aligned}
D&=(j+15ha^2+20jha^3)(1+3a+5a^3)^2,\\
A&=(1+15a^2+20a^3)(1+3ja+5ha^3)^2.
\end{aligned}$$
Its limit at $a=0$ is $j$. We include details of a polynomial check of the upper bound. For $u\geq0$ form the $2$ polynomials
$$P=\left.\frac{jA-D}{at}\right|_{t=1+u},\qquad
Q=(1+u)^4\left.(2A-D)\right|_{t=1/(1+u)}.$$
The numerator defining $P$ vanishes for $a=0$ and for $t=0$. Both polynomials have degrees at most $4,9$ in $u,a$ respectively. For either polynomial $F=\sum f_i(u)a^i$ use $a=1/4+v$ or $a=1/(4+4v)$ and in the second case multiply by $(1+v)^9$. The coefficients of $v^k$ are respectively
$$\sum_{i=k}^9\binom{i}{k}4^{k-i}f_i(u),\qquad
\sum_{i=0}^{9-k}\binom{9-i}{k}4^{-i}f_i(u).$$
Expanding gives the following counts among the $50$ coefficients, including zeros. In each case the constant is positive.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|c|c|c|c|c|}
\hline
 & Substitution & Positive & Zero & Smallest positive\\[2pt]
\hline
$P$ & First & $45$ & $5$ & $729/4096$\\[2pt]
$P$ & Second & $41$ & $9$ & $81/1024$\\[2pt]
$Q$ & First & $50$ & $0$ & $148959/65536$\\[2pt]
$Q$ & Second & $49$ & $1$ & $1$\\[2pt]
\hline
\end{tabular}
\end{center}
This proves the claim on both ranges of $a$ with $v\geq0$. At $t=0$ the ratio is one. The companion program checks the expansion independently by rational interpolation.
\end{proof}

With fixed relaxation times, couplings and pair densities the variance inequalities survive integration. The fixed background satisfies the same bounds since both constants are at least one. For the optical example $J/k_B=-15$ K at $77$ K and $90$ T the pure exchange variance ratio is only $0.857$. Even optimizing over all exchanges gives a supremum of $2.0053$ after rounding. For arbitrary multiplet couplings the supremum is $5.8348$.

We compare with the acoustic data using
$$H_*=\frac{\mathcal H_{90}}{\mathcal H_0}=rw^3\left(1+\frac{\Delta A_{90}}{a_0}\right),\qquad a_0=A_0(38).$$
For an upper factor $K$ on the independent pair model, a positive additional term must supply at least $1-K/H_*$ of the total final coefficient. This follows by assigning at most the entire initial coefficient to the model. In particular this fraction concerns the total dissipation after the velocity and density correction. The earlier fraction concerned the excess in $A$.

Here are several tests. The first $3$ rows use $g=2$, $T=77$ K, $r=0.972$ and $w=0.915$. The last row uses $g=2.01$, $T=75$ K, $r=0.965$ and $w=0.91$. The last $2$ columns give lower bounds rounded to one decimal place.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|r|r|c|c|}
\hline
$a_0$ & $\Delta A_{90}$ & $H_*$ & Arbitrary $q$ & Pure exchange\\[2pt]
\hline
$11$ & $194$ & $13.877$ & $58.0\%$ & $85.5\%$\\[2pt]
$19.04$ & $194$ & $8.332$ & $30.0\%$ & $75.9\%$\\[2pt]
$21.14$ & $174$ & $6.873$ & $15.1\%$ & $70.8\%$\\[2pt]
$21.14$ & $174$ & $6.713$ & $5.2\%$ & $69.0\%$\\[2pt]
\hline
\end{tabular}
\end{center}
Indeed, if $a_0\leq21.14$, $\Delta A_{90}\geq174$, $r\geq0.965$ and $w\geq0.91$, we have $H_*\geq6.7126$. At common $T\geq75$ K and $0<g\leq2.01$ the $2$ factors are at most $6.3668$ and $2.0840$. The density interval and the bound on $a_0$ are assumptions. The latter uses transfer of the $50$ MHz reference and a positive Debye representation at zero field. Increasing the initial loss at fixed increment weakens this test.

One can also keep the same pairs and change their dynamics. Suppose their densities grow by at most $N$, the couplings change to $u q_s+v$ with $|u|\leq U$, and the times move within a factor $R$, with $N,U,R\geq1$. Then
$$H_*\leq 1+\chi(KNU^2R-1)$$
if the pairs account for at most a fraction $\chi$ of the initial coefficient and the rest stays fixed. Indeed the variance gains at most $KU^2$ and $\tau/(1+\omega^2\tau^2)$ gains at most $R$, as is seen by taking the quotient. With $\chi=1$ the first row requires $NU^2R\geq2.378$ for general couplings and $NU^2R\geq6.920$ for pure exchange. In the last row pure exchange still requires $NU^2R>3.22$. These bounds restrict a product. They cannot select one of its factors.

For example, if only the coupling changed in the last row, pure exchange would require an increase in its magnitude by a factor at least $1.79$ for some pairs, in the sense of an essential supremum. If only the relaxation times changed, some would have to move by a factor of at least $3.22$. Restricting the zero field contribution to the bulk fraction $\chi=0.375$ from the interpolation in Section 1 would raise the latter bound to $7.78$. The assignment of this bulk fraction at $38$ MHz is an extra assumption.

\medskip
\noindent{\bf Joint measurements.}

A joint test using speed and attenuation could distinguish several of these explanations. We return to positive increments of the slowness. Can we retain the same response for each type of pair and just multiply all abundances by a common field dependent factor? Consider
$$\Delta z_i=k_i\int\frac{L_a(y_i)}{1-i\omega\tau}\,d\mu(a,\tau),\qquad k_i>0,\quad i=1,2$$
at $2$ fields with $0<y_1<y_2$, a common temperature and a finite nonzero positive measure on $a,\tau>0$. Allow arbitrary dependence between $a$ and $\tau$. The weighted mean time $t_i=Im(\Delta z_i)/(\omega Re(\Delta z_i))$ is independent of $k_i$.

For example, if $\mu$ is a product measure, the integral factors and $t_2=t_1$. More generally normalize $L_a(y_1)d\mu/(1+\omega^2\tau^2)$ to a probability measure. With $H=L_a(y_2)/L_a(y_1)$ the difference is $t_2-t_1=Cov(H,\tau)/E(H)$. Thus the longer times must gain weight on average for the mean time to increase. How large can this effect be?

\newpage
\begin{thm}
Suppose $m\leq L_a(y_2)/L_a(y_1)\leq M$ on the support, with $m>0$, and put $K=M/m$. If $t_2>t_1$, then $t_2/t_1<K$. If in addition $l\leq\tau\leq u$ with $0\leq l<u<\infty$, then
$$\frac{(t_2-l)(u-t_1)}{(t_1-l)(u-t_2)}\leq K.$$
The latter inequality is sharp over all joint measures on the allowed exchange and time ranges when $m,M$ are the extreme ratios, allowing limits.
\end{thm}

\begin{proof}
Use the probability measure at the lower field. In this measure $m\leq H\leq M$ and the means at the $2$ fields are $t_1=E(\tau)$ and $t_2=E(H\tau)/E(H)$. The inequality $t_2/t_1\leq K$ follows at once and equality would require $H=m$ and $H=M$ almost surely. For the second assertion use
$$\frac{t_2-l}{u-t_2}=\frac{E(H(\tau-l))}{E(H(u-\tau))}\leq\frac{M(t_1-l)}{m(u-t_1)}.$$
The means are interior since unequal. Assign the largest ratio to $u$ and the smallest to $l$ with probabilities giving the first mean, undoing the normalization to recover $\mu$. Approximation gives the limiting cases.
\end{proof}

Put $r=t_2/t_1$. With $l=0$ the inequality requires $u\geq t_1t_2(K-1)/(Kt_1-t_2)$. With $l>0$ it also gives
$$\frac{u}{l}\geq\left(\frac{\sqrt{Kr}-1}{\sqrt K-\sqrt r}\right)^2.$$
Indeed for fixed $s=u/l>r$ the left hand side in the theorem is minimized at $l=\sqrt{t_1t_2/s}$. After writing $u=sl$ it is $1+(s-1)(t_2-t_1)/(st_1+t_2-sl-t_1t_2/l)$. Substitution and taking square roots give the estimate.

There is also a sign condition. The identity
$$t_2-t_1=\frac{E(H\tau)-E(H)E(\tau)}{E(H)}$$
requires a positive covariance. Since $H$ decreases strictly with $a$, independence of exchange and time would give equal means. Even a conditional mean time increasing with $a$ would give $t_2\leq t_1$. Indeed the covariance is half the mean of the product of the differences of $H$ and of the conditional mean on $2$ independent copies. The required preference for longer times at smaller $J$ is in this weighted sense.

For $55$ and $90$ T the largest limiting ratio is $3.035$ after rounding. For antiferromagnetic exchange the smallest is $1.7243$ at $J=0$, so $K\simeq1.7601$. For unrestricted exchange the limiting lower ratio is $1.5243$, giving $K\simeq1.9911$. We use the velocities $960,915$ m/s and vary only the attenuations.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|c|r|c|r|r|}
\hline
$(A_{55},A_{90})$ & $t_2/t_1$ & Exchange & Lower $u$ in ps & Lower $u/l$\\[2pt]
\hline
$(55,205)$ & $1.978$ & $J\leq0$ & \multicolumn{2}{c|}{Impossible}\\[2pt]
$(55,205)$ & $1.978$ & All & $3877$ & $42061$\\[2pt]
$(60,185)$ & $1.593$ & $J\leq0$ & $215$ & $108$\\[2pt]
$(60,185)$ & $1.593$ & All & $118$ & $27$\\[2pt]
\hline
\end{tabular}
\end{center}
These bounds are rounded down. The very large numbers in the second row come from near equality in the first inequality of the theorem. They are highly sensitive to the assumed pairing of speed and loss. A common factor by itself cannot alter the mean time. It is the relative reweighting of pairs with different times that permits a change here.

There is a frequency test of this explanation. Write $b=(\omega/\Omega)^2$ for a higher angular frequency $\Omega$, and put $U_*=t_1t_2(K-1)/(Kt_1-t_2)$. For the same spectra define $D_i(\Omega)=Im(\Delta z_i(\Omega))/\Omega$. The ratio of the $D_i$ at $2$ frequencies is also the ratio of the excesses in $A$ at field $i$.

\begin{prop}
If $\Omega t_2\leq1/2$ and $t_1<t_2$, then
$$\frac{D_i(\Omega)}{D_i(\omega)}
\leq b+\frac{1-b}{2\Omega U_*}$$
for both fields, provided the common factors $k_i$ are independent of frequency.
\end{prop}

\begin{proof}
Use the same probability as above and divide $H$ by $m$, so $1\leq H\leq K$. Set $c=E(H)\leq Kt_1/t_2$ and $J(\tau)=\tau/(1+\Omega^2\tau^2)$. After subtracting $b$ and dividing by $1-b$ the ratios become $E(J)/t_1$ and $E(HJ)/(ct_2)$. Split $1$ as $[(K-H)+(H-1)]/(K-1)$ and $H$ as $[(K-H)+K(H-1)]/(K-1)$. Use $J\leq\tau$ on the first part and $J\leq1/(2\Omega)$ on the second. The resulting bounds are
$$\frac{Kt_1-ct_2+(c-1)/(2\Omega)}{(K-1)t_1},\qquad
\frac{Kt_1-ct_2+K(c-1)/(2\Omega)}{(K-1)ct_2}.$$
Both increase weakly with $c$ by the hypothesis on $\Omega$. Substituting its upper bound gives $1/(2\Omega U_*)$ in both cases.
\end{proof}

For the second row of the table this gives an upper ratio below $0.226$ at $132$ MHz relative to $38$ MHz, even at $55$ T. Thus one would expect an excess of at most about $10$ units instead of $44$. At column $401$ of the rendering of Figure 4 of Nomura et al.\ \cite{N} the blue $132$ MHz trace occupies rows $357$-$360$, giving ordinates near $51$-$53$. Subtracting the plotted reference $11$ gives an excess near $40$-$42$.

There is a large discrepancy for the nominal second row. In the last row the bound exceeds one at this frequency and carries no information. Also, the pulse profiles for the lower field magnet and the $90$ T magnet are different. To test this prediction one needs comparable field histories and a separate zero field pulse at each frequency. It would be useful to have the phase, amplitude and time on both branches of a single pulse.

\medskip
\noindent{\bf Allowing a time to change.} There is a simple alternative in which spin populations determine the strength of the added line, while its time changes with the field. Consider the model
$$\Delta z(B)=\frac{\lambda L_a(y(B))}{1-i\omega\tau(B)},\qquad \tau(B)=p+q y(B).$$
The affine dependence is a first interpolation in the same variable as the partition function. It is a choice, independent of the optical model.

For each endpoint the observed real increase $d_i$ and the time $t_i$ determine the required mass $m_i=d_i(1+\omega^2t_i^2)$. If $m_2/m_1$ lies strictly between the limiting ratios in the lemma, the equation
$$\frac{L_a(y_2)}{L_a(y_1)}=\frac{m_2}{m_1}$$
has exactly one solution. Then $\lambda=m_1/L_a(y_1)$ and the line through $(y_i,t_i)$ determines $p,q$. For positive endpoint times this gives a positive time throughout the interval.

With the central inputs at $55,90$ T we get $m_2/m_1\simeq2.22977$, $J/k_B\simeq-36.52$ K and $\lambda\simeq1.815\times10^{-4}$ s/m. The resulting time in ps is $13.90+25.86y$. Here is the comparison at the $6$ fields left out of the fit.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|c|c|r|r|r|}
\hline
$B$ in T & $100h$ used & $100h$ fitted & $A$ used & $A$ fitted & $\tau$ in ps\\[2pt]
\hline
$60$ & $4.5$ & $4.63$ & $65$ & $67.42$ & $29.4$\\[2pt]
$65$ & $5.2$ & $5.28$ & $78$ & $82.32$ & $32.4$\\[2pt]
$70$ & $5.8$ & $5.94$ & $97$ & $99.99$ & $35.7$\\[2pt]
$75$ & $6.5$ & $6.59$ & $118$ & $120.77$ & $39.4$\\[2pt]
$80$ & $7.2$ & $7.24$ & $143$ & $144.98$ & $43.5$\\[2pt]
$85$ & $7.9$ & $7.88$ & $174$ & $172.95$ & $47.9$\\[2pt]
\hline
\end{tabular}
\end{center}
Here $h$ again denotes the fractional velocity drop. The largest differences, after rounding, are $0.14$ percentage points and $4.32$ loss units. Changing the endpoint inputs to $60,185$ changes the fitted time to $21.11+17.46y$ ps and the largest loss difference to $14.04$ units. The $4$ endpoint constraints fix all $4$ parameters. The intermediate readings are from the same figures, and the interpolation was chosen with the shape of the curves in mind. This is a consistency check. It does not identify a molecular lifetime or determine an optical exchange energy.

The distinction can be tested at another frequency. The moving line gives an excess ratio $(1+\omega^2\tau^2)/(1+\Omega^2\tau^2)$ at either field. At $55$ T the central fit keeps over $99.9$ percent of the $38$ MHz excess at $132$ MHz. By contrast the fixed times and common gain of the second row in the preceding table keep less than a quarter. Each calculation keeps its strength law fixed across frequencies. Pairing phase and amplitude on each pulse would remove a major uncertainty in this comparison.

\section{Dynamics of oxygen pairs}

First suppose the entire extra delay belongs to the relaxing part. What could make its time nearly double between $55$ and $90$ T? We start with an observation about the optical model. At $77$ K, using the value $J/k_B=-15$ K of Nomura et al.\ \cite{N}, the singlet probability drops from $0.14066$ to $0.07072$. Thus the number of statistically independent encounters needed on average to see a singlet goes from $7.11$ to $14.14$. This suggests looking at a relaxation process which can proceed only during such an encounter.

There are 2 different motions here. A pair comes together and separates. A local configuration of the liquid can retain some memory through many such events. In the simulation of Oda and Pasquarello \cite{OP} at $90$ K the mean duration of a close contact was $0.16$ ps. Fernandez-Alonso et al.\ \cite{FA} estimate a spin diffusion time of $0.55\pm0.03$ ps from frequency moments for liquid oxygen at $65$ K. The rotational time in the neutron study is $1.4\pm0.1$ ps. These quantities concern different observables, temperatures and length scales.

Stochastic gating occurs for instance in the reaction models of Szabo et al.\ \cite{SS}. Relaxation with a fluctuating rate, including a 2 state process, has been studied by Uneyama, Miyaguchi and Akimoto \cite{UMA}. There is a close precedent for a singlet test on $2$ spins of size $1$ in the theory of triplet annihilation of Johnson and Merrifield \cite{JM}. For independent unpolarized spins the singlet has weight $1/9$. Uchida and Kishi \cite{UK} study exchange during collisions in radical fluids. Here we use a thermally polarized liquid and ask whether a successful encounter resets a variable coupled to compression. This is additional to the optical selection rule.

\begin{thm}
Let attempts to equilibrate a slow variable form a Poisson process of rate $1/\theta$. At each attempt independently sample a thermal pair of spin $1$ molecules, and redraw the variable from its instantaneous equilibrium law only for a singlet. With $Z=Z_a(y)$ and $p=1/Z$, the normalized linear response and its time are
$$F(\omega)=\frac{1}{1-i\omega\tau},\qquad \tau=\theta Z.$$
In particular $\tau(B)I(B)=\tau(0)I(0)$ if the optical intensity $I$ is proportional to $p$ with a field independent factor.
\end{thm}

\begin{proof}
In time $dt$ a redraw has probability $p\,dt/\theta+o(dt)$. Thus a mean $u$ with instantaneous equilibrium value $u_e$ satisfies $\theta\dot u=p(u_e-u)$. Use a drive proportional to $e^{-i\omega t}$. A first order change in the rate multiplies the zero equilibrium imbalance and makes no contribution.
\end{proof}

Assume a single added line in slowness. Take the time $26.749$ ps inferred at $55$ T. This fixes $\theta=3.763$ ps. With $x=g\mu_BB/(k_BT)$ and $y=\cosh x-1$ the result, before rounding the input, is
$$\tau/{\rm ps}=17.2534+16.7881y+4.6765y^2.$$
Its chord from $55$ to $90$ T is $13.750+26.163y$, close to the fitted $13.90+25.86y$. The greatest distance below its own chord is $\theta D(y_2-y_1)^2/4$, about $1.20$ ps. At zero field the extrapolations differ by over $3$ ps. A line of zero strength there has no acoustically observable time.

The absolute scale deserves a separate comment. In the activated complex description of Eyring \cite{E}, assign a field independent activated state to an attempted redraw. Factor the initial partition function into a structural factor and $Z$, with the singlet as the energy origin. With unit transmission and all remaining weights included in a free energy $\Delta G^\ddagger$, the rate is
$$\frac{1}{\tau}=\frac{k_BT}{h_{\rm P}}\exp\left(-\frac{\Delta G^\ddagger}{k_BT}\right)\frac{1}{Z}.$$
Here $h_{\rm P}$ is Planck's constant. Since $h_{\rm P}/k_B\simeq47.99$ ps K, the calibration requires $\Delta G^\ddagger/k_B\simeq138$ K, about $1.80$ times the temperature. This is a way of specifying the required rate. We have no independent barrier calculation, and the prefactor and transmission probability cannot be separated from a single temperature.

\medskip
\noindent{\bf Which spin can relax?} Put $j=1+2\cosh x=3+2y$ and $h=1+2\cosh x+2\cosh 2x=5+10y+4y^2$. Suppose a redraw is possible in each spin multiplet at a rate $k_s\geq0$ independent of field and of the magnetic sublevel. In the limit of immediate equilibration of the pair, averaging the rates gives
$$\tau=\frac{Z}{Q},\qquad Z=1+aj+a^3h,\qquad Q=k_0+k_1aj+k_2a^3h.$$
At least one rate is positive. Write indices $1,2$ on the functions for $0\leq y_1<y_2$.

\begin{prop}
For $\tau=Z/Q$ the largest time ratio $\tau_2/\tau_1$ at fixed exchange is $Z_2/Z_1$, attained only for the singlet alone. This upper bound increases strictly with $a$ from $1$ to $h_2/h_1$. Also if $\tau$ agrees on any open interval with $b(1+\lambda y)$, with $b,\lambda>0$, then $\lambda\leq1+1/\sqrt5$.
\end{prop}

\begin{proof}
Let $f_1,f_2$ be the fractions of $Q_1$ from the triplet and quintet. We have
$$\frac{Z_2/Z_1}{\tau_2/\tau_1}-1
=f_1\left(\frac{j_2}{j_1}-1\right)+f_2\left(\frac{h_2}{h_1}-1\right).$$
The 2 factors in parentheses are positive and in increasing order since $h/j$ increases. Also $Z_2/Z_1$ is the mean of $1,j_2/j_1,h_2/h_1$ with weights $1,aj_1,a^3h_1$. Its derivative in $\log a$ is the strictly positive covariance of these ratios with $0,1,3$. This proves the first assertions including the limits.

The polynomial identity $Z=b(1+\lambda y)Q$ requires $Z(-1/\lambda)=0$. But on $y>-(5-\sqrt5)/4$ both $j$ and $h$ are positive, by their explicit formulas. This excludes every $\lambda>1+1/\sqrt5$.
\end{proof}

In particular $25.86/13.90\simeq1.86$ is too large for an exact affine law. The optical example gives $Z_2/Z_1=1.98893$ at $55,90$ T, compared with $t_2/t_1=1.97761$. If these inputs were exact and the response a single line, the identity would require $f_1+f_2\leq0.01131$. With only the singlet active, inversion of the ratio gives $J/k_B=-15.55$ K to within $0.01$ K numerically.

This inversion is sensitive to the graphs. Keeping both velocities fixed but using $A_1=60$, $A_2=185$ gives about $-35.6$ K. Taking $45,230$ gives a time ratio of about $2.89$, above even the limiting $h_2/h_1\simeq2.66$. Thus the small bound on the other channels is a property of the central inputs. We cannot infer a branching fraction with this precision from the experiment.

\medskip
\noindent{\bf Keeping the old strength.} Can the singlet time explain the excess if the strength is still proportional to $L_a$ with the same exchange? The answer for the central readings is negative even with an arbitrary positive mixture of such lines and arbitrary attempt times.

Indeed each contribution to $\Delta A$ is proportional to
$$\frac{\theta L_a Z}{1+\omega^2\theta^2 Z^2}
=\frac{\theta(Cy+Dy^2)}{1+\omega^2\theta^2 Z^2}.$$
The denominator increases, and $D/C=2a^2/(1+5a^2)<2/5$. Taking ratios and summing the inequalities gives
$$\frac{\Delta A_2}{\Delta A_1}<
\frac{y_2(1+2y_2/5)}{y_1(1+2y_1/5)}\simeq4.059.$$
For $J\leq0$ use $D/C\leq1/3$ to obtain $3.913$. These ceilings are sharp as suprema, taking $a$ to infinity or to $1$, respectively, then $\theta$ to zero. The central $4.41$ exceeds both. The more favorable $3.55$ does not. This comparison motivates a separate calculation of the strength.

\medskip
\noindent{\bf Transitions between local arrangements.} The exchange depends on geometry. For example, the parallel arrangement of 2 molecules side by side favors antiferromagnetic coupling, as discussed by Nomura, Matsuda and Kobayashi \cite{NR}. A rearrangement can change the exchange. There is a version of the argument which allows an arbitrary finite number of arrangements and different energies at each one.

Write $w_i=b_i Z_{a_i}(y)$ for the statistical weight of arrangement $i$, with $b_i>0$ its singlet weight. Conditional on $i$ suppose the spins equilibrate rapidly. Allow a transition from $i$ to $j$ only in a singlet, at conditional rate $c_{ij}/b_i$, with $c_{ij}=c_{ji}\geq0$ independent of field. The resulting rates $c_{ij}/w_i$ satisfy detailed balance. In the language of transition state theory, as in Eyring \cite{E}, this amounts to assigning the transition a field independent statistical weight and prefactor.

\begin{thm}
For a connected graph of such arrangements, order the nonconstant relaxation times at each field in decreasing order, with multiplicity. For every index $n$ and $0\leq B_1<B_2$ at fixed temperature,
$$\min_i\frac{Z_{a_i}(y_2)}{Z_{a_i}(y_1)}
\leq\frac{\tau_n(B_2)}{\tau_n(B_1)}
\leq\max_i\frac{Z_{a_i}(y_2)}{Z_{a_i}(y_1)}.$$
If the exchanges coincide, the whole generator changes by a scalar factor and all times are proportional to the same partition function.
\end{thm}

\begin{proof}
The ordered inverse times are the nonzero eigenvalues in increasing order for the quotient
$$\frac{\sum_{i<j}c_{ij}|v_i-v_j|^2}{\sum_i w_i |v_i|^2}.$$
The numerator is fixed and the denominator changes between the indicated factors for every vector. Apply the min-max principle including the constant eigenfunction, then take reciprocals. For equal exchanges each rate has the same factor $1/Z$.
\end{proof}

At $77$ K with $J_i\leq0$ the largest factor from $55$ to $90$ T is about $2.26903$, obtained at $a=1$. If all $J_i/k_B\leq-15$ K it is at most $1.9890$. These bounds apply to ordered modes. A weighted mean inferred from sound can move differently if the weights change.

In fact for a common exchange the equilibrium probabilities are $b_i/\sum_j b_j$ at every field. If compression couples to a fixed scalar on these arrangements, the modal strengths are then constant. Increasing all times reduces the real part of each positive Debye term. This has the wrong sign for the observed increase in slowness. A mechanism for the time still leaves us with a problem about the strength.

For 2 arrangements there is a further restriction even at unequal exchanges. Suppose the line in slowness has strength proportional to the equilibrium variance of a field independent scalar taking different values on the 2 arrangements. Write $W=w_1+w_2$ and $c=c_{12}$. Then
$$\tau=\frac{w_1w_2}{cW},\qquad M\ \propto\ \frac{w_1w_2}{W^2}=\frac{c\tau}{W}.$$
Indeed the inverse time is the sum of the 2 rates. The loss of this line is proportional to $\tau^2/[W(1+\omega^2\tau^2)]$. From zero to $90$ T, $W$ increases and for antiferromagnetic exchange the time increases by at most $[(3+2y)/3]^2$. Thus the absolute loss ratio is at most $16.17$, also for positive sums and a common loss $\geq0$. The nominal $205/11$ exceeds this. Unlike an excess ratio this test requires the absolute zero field calibration at the measuring frequency.

\medskip
\noindent{\bf Coupling to compression.} Consider a finite Gibbs system with weights proportional to $w\exp(xn+\beta P S)$, where $\beta=1/(k_BT)$, $n$ is a magnetic projection, $P$ a small pressure perturbation and $S$ its conjugate variable. Let $G$ label the slow states. The other variables equilibrate immediately at fixed $G$. Write $E_x$ for expectation at $P=0$ and $s_G=E_x(S\mid G)$.

\begin{prop}
The part of the static susceptibility of $S$ due to adjustment of the probabilities of $G$ is $\beta\,{\rm Var}_x(s_G)$. If it vanishes at $x=0$, its expansion starts with
$$\beta x^2\,{\rm Var}_0\big({\rm Cov}_0(S,n\mid G)\big)+O(x^3).$$
If spin reversal preserves $w,S$ and each label $G$ and reverses $n$, this part is $O(x^4)$.
\end{prop}

\begin{proof}
The pressure derivative of the probability of $G$ is its probability times $\beta(s_G-E_x S)$. Multiply by $s_G$ and sum. Zero variance at zero field makes $s_G(0)$ constant. Subtract this constant and use $s_G'(0)={\rm Cov}_0(S,n\mid G)$ and analyticity. Under the symmetry each conditional covariance vanishes, so the centered variable is $O(x^2)$.
\end{proof}

A quadratic onset is therefore of interest. For a realization, take a slow magnetic sign $q=\pm1$ with equal probabilities and no direct Zeeman splitting. Take $N$ independent fast pairs with projections $n_j$ and set
$$S=\frac{c q}{2N}\sum_{j=1}^N n_j,\qquad
m=E_x(n_1)/2=\frac12\frac{d}{dx}\log Z
=\frac{(a+a^3)\sinh x+2a^3\sinh 2x}{Z}.$$
This is the polarization per molecule in equation (10) of Nomura et al.\ \cite{N}. Reversal changes $q$ and each $n_j$ to their negatives, preserving $S$. The sign represents an additional magnetic degree of freedom with no net moment of its own. It is distinct from the total spin of the pair allowing a transition.

At zero pressure $s_q=cqm$. The slow susceptibility is exactly $\beta c^2m^2$. By conditional variance the remaining fast part is $\beta c^2{\rm Var}_x(n_1)/(4N)$, which vanishes for large $N$. Have an independent pair with the same exchange control redraws of $q$ from its marginal Gibbs law. Each redraw obeys detailed balance at fixed pressure. Applying the mean equation to $q$ now gives the slow response
$$\chi_{\rm slow}(\omega,B)=\frac{\beta c^2 m(B)^2}{1-i\omega\theta Z(B)}.$$
Thus a single reversible model gives both dependences on field. The existence of such a slow magnetic variable in the liquid is an additional physical hypothesis. In particular a pair that has just been selected to be a singlet cannot itself supply a nonzero projection.

There is a useful symmetry distinction. If the slow state describes only the positions and unoriented axes of molecules, spin reversal fixes the label. An initially invisible line of this kind has at most a quartic onset in field in the finite Gibbs model. For the magnetic sign,
$$m=\frac{C}{2 Z_0}x+O(x^3),\qquad
\chi_{\rm slow}(\omega,B)=\frac{\beta c^2 C^2 x^2}{4 Z_0^2(1-i\omega\theta Z_0)}+O(x^4).$$
The distinction concerns a new line. An existing structural contribution of nonzero strength at zero field can change by order $x^2$. A quadratic change in total attenuation alone does not distinguish these possibilities.

\medskip
\noindent{\bf Speed and attenuation from the same pair law.} As a first acoustic model take the increment in slowness proportional to the slow response. We neglect the fast correction of order $1/N$ and keep the other contributions fixed. This gives
$$\Delta z=\frac{\Lambda m^2}{1-i\omega\theta Z},\qquad
t=\frac{Im(\Delta z)}{\omega Re(\Delta z)}=\theta Z,\qquad
\frac{|\Delta z|^2}{Re(\Delta z)}=\frac{\Lambda}{4}\left(\frac{d\log t}{dx}\right)^2.$$
The last identity links phase and amplitude without the attempt time. It holds at nonzero fields. The identification with slowness is a constitutive assumption.

Use $J/k_B=-15$ K and $T=77$ K throughout. Fix just $\theta$ and $\Lambda$ from the rounded speed and loss at $55$ T, taking $v_0=1000$ m/s, $A_0=11$ and $f=38$ MHz as before. With $d=1/v_B-1/v_0$ the calibration is $\theta=t/Z$ and $\Lambda=d(1+\omega^2t^2)/m^2=2.09228\times10^{-4}$ s/m. Here $h$ again denotes the fractional velocity drop. Times are in ps and $A$ in $10^{-15}$ s$^2$/m.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|rr|rr|rr|}
\hline
&\multicolumn{2}{c|}{$100h$}&\multicolumn{2}{c|}{$A$}&\multicolumn{2}{c|}{Time}\\[2pt]
$B$ in T & input & model & input & model & inferred & model\\[2pt]
\hline
$55$ & $4.0$ & $4.00$ & $55$ & $55.0$ & $26.75$ & $26.75$\\[2pt]
$60$ & $4.5$ & $4.64$ & $65$ & $66.7$ & $29.03$ & $29.01$\\[2pt]
$65$ & $5.2$ & $5.29$ & $78$ & $80.8$ & $30.94$ & $31.65$\\[2pt]
$70$ & $5.8$ & $5.95$ & $97$ & $97.8$ & $35.38$ & $34.73$\\[2pt]
$75$ & $6.5$ & $6.61$ & $118$ & $118.2$ & $38.99$ & $38.34$\\[2pt]
$80$ & $7.2$ & $7.27$ & $143$ & $142.6$ & $43.10$ & $42.55$\\[2pt]
$85$ & $7.9$ & $7.91$ & $174$ & $171.9$ & $48.13$ & $47.46$\\[2pt]
$90$ & $8.5$ & $8.53$ & $205$ & $206.9$ & $52.90$ & $53.20$\\[2pt]
\hline
\end{tabular}
\end{center}
For the other $7$ fields the maximum differences are $0.152$ percentage points, $2.80$ loss units and $0.71$ ps, rounded up. The inferred time is computed from the other 2 inputs. The rounded inputs give a mass ratio of $2.230$ and a time ratio of $1.978$. The model gives $2.239$ and $1.989$. Their product, with the small frequency correction, accounts for the rapid increase of the excess loss. We chose the model after seeing the curves. The inputs pair readings from different traces. Changing only $A_{55}$ to $45$ or $60$ gives $A_{90}=162.4$ or $229.1$.

A pressure susceptibility enters more naturally in the compliance. To see the effect of this choice, put $r_B=\rho_B/\rho_0=1-0.028(B/90)^2$ as an illustration. Apply the same formula to $z_B^2/r_B-z_0^2$, with $z_B=1/v_B+i f A_B\,10^{-15}/(2\pi)$ in SI units. The $55$ T calibration gives $\theta=3.462$ ps and $\Lambda=4.8475\times10^{-7}$ s$^2$/m$^2$. Taking the square root with positive real part gives a drop of $8.02$ percent and $A=196.5$ at $90$ T. The numerical agreement depends on the acoustic assumption and on the density.

A more severe check uses $45$ T. For the slowness model $A_{45}=37.4$. In Figure 4 of Nomura et al.\ \cite{N}, the dark trace at columns $364$-$366$ in the window $20<A<60$ occupies rows $384$-$390$, giving about $26.9$-$31.7$. In fact, for the chosen exchange, regardless of $\theta$ and $\Lambda$,
$$\frac{\Delta A_{90}}{\Delta A_{45}}\leq\frac{m(90)^2 Z(90)}{m(45)^2 Z(45)}\simeq7.428$$
since the frequency denominator increases. Even $A_{90}=185$ requires $A_{45}\geq34.4$ for the reference $11$. Conversely $A_{45}\leq32$ requires $A_{90}<167$. The visible extent of the trace is not an error bar. At $132$ MHz a reading near $33.6$ is much closer to the bound $34.4$. The latter uses a common frequency. A comparison of the original pulses would be useful.

\newpage
\noindent{\bf Can a pair change its spin?} For a fixed pair the Gibbs probabilities say how often the singlet is occupied at equilibrium. They say nothing about how the pair gets there. In fact there is an obstruction to doing this by changing the distance between the 2 molecules.

The calculations of van Hemert, Wormer and van der Avoird \cite{HWA} give a Heisenberg description of the exchange with a strong dependence on distance and orientation. Use dimensionless spin $1$ operators $\mathbf S_i$, so $\mathbf S_i^2=2$. Write $\mathbf S=\mathbf S_1+\mathbf S_2$ and let $P_s$ denote the spectral projection of $\mathbf S^2$ for the eigenvalue $s(s+1)$, acting trivially on any other spins.

\begin{thm}
An isolated pair with Hamiltonian
$$H_{12}(t)=-2J(t)\mathbf S_1\cdot\mathbf S_2-g\mu_B\mathbf B(t)\cdot\mathbf S$$
preserves the probability of each total spin for arbitrary continuous $J(t),\mathbf B(t)$. Add a third spin $1$ and the interaction
$$V=K_1\mathbf S_1\cdot\mathbf S_3+K_2\mathbf S_2\cdot\mathbf S_3.$$
For a constant Hamiltonian $H=H_{12}+H_3+V$ with $H_3$ acting on the third spin, and any unit vector $\psi$ with $P_0\psi=\psi$, one has
$$\left\|P_1 e^{-itH/\hbar}\psi\right\|^2
=\frac{4(K_1-K_2)^2}{3\hbar^2}t^2+O(t^3),\qquad
\left\|P_2 e^{-itH/\hbar}\psi\right\|^2=O(t^4).$$
For $K_1=K_2$ the pair spin probabilities are again conserved exactly.
\end{thm}

\begin{proof}
Use $2\mathbf S_1\cdot\mathbf S_2=\mathbf S^2-4$. Each $P_s$ commutes with every component of $\mathbf S$, hence with $H_{12}(t)$, and also with $\mathbf S\cdot\mathbf S_3$. This proves both conservation assertions.

Write $\psi=\xi\otimes v$ with $\xi$ the normalized singlet. Since $\mathbf S\xi=0$ we have $V\psi=(K_1-K_2)\mathbf S_1\cdot\mathbf S_3\psi$. The 3 vectors $S_1^\alpha\xi$ transform under simultaneous rotations as the components of a vector. They belong to the spin $1$ subspace. By rotation invariance their Gram matrix is scalar, with trace $\langle\mathbf S_1^2\xi,\xi\rangle=2$. Consequently
$$\|\mathbf S_1\cdot\mathbf S_3\psi\|^2=\frac23\sum_{\alpha=1}^3\|S_3^\alpha v\|^2=\frac43.$$
Project the first order expansion of the propagator onto the 2 subspaces and square the norms.
\end{proof}

Thus a neighbor can change the spin of a pair even with isotropic exchange. Replacing a partner is another possibility. In the product basis of the 3 spins the calculation involves only $27$ states. The companion program checks the triplet projection and its norm by integer arithmetic, using the unnormalized singlet with coordinates $1,-1,1$ on the 3 states of zero pair projection. A rate calculation requires additional information about the encounters and the loss of coherence.

To see why the distinction matters, keep a fixed isolated pair throughout and take the initial thermal mixture of multiplets. Allow redraws at rate $1/\theta$ while the pair is a singlet. For a unit step of the equilibrium mean from zero, the mean at time $t$ is then
$$p(1-e^{-t/\theta}).$$
Only the initial fraction $p$ responds, with the original time $\theta$. To obtain the longer time $\theta/p$ with full adjustment, the local environment must repeatedly sample the spin population.

\medskip
\noindent{\bf Finite spin relaxation.} The pair need not sample a new spin independently at each attempted transition. Keep the slow variable and let its gate move autonomously by a finite irreducible reversible Markov chain, with equilibrium law $\pi$ and generator $-L$. There is one open state of probability $p$, with indicator $e$. While open, redraw the slow variable at rate $k=1/\theta$. The gate is independent of the drive. Normalize the response to have static value one.

\newpage
\begin{thm}
Let $\sigma$ be the spectral measure of $L$ at $e/\sqrt p$ restricted to the positive eigenvalues, and let $\gamma$ be the spectral gap. With $s=-i\omega$ the response is a positive mixture of Debye lines and satisfies
$$\frac{1}{F(s)}=1+\frac{s}{p}\left(\theta+\int\frac{d\sigma(\lambda)}{s+\lambda}\right),\qquad \int d\sigma=1-p.$$
The time $t_\omega=Im(F)/(\omega Re(F))$ decreases strictly with positive frequency if $0<p<1$. Its low frequency limit satisfies
$$\frac{\theta}{p}\leq t_0\leq \frac{\theta}{p}+\frac{1-p}{p\gamma}.$$
The upper bound is attained for equilibrium refreshes at rate $\gamma$.
\end{thm}

\begin{proof}
Use the scalar product in $L^2(\pi)$, let $D$ be multiplication by $e$ and set $H=L+kD$. Conditional means $u$ for a unit equilibrium drive satisfy $(s+H)u=ke$ by reversibility. Since $H$ is strictly positive and $H1=ke$, the average $F=\langle u,1\rangle$ is a mixture of $r/(s+r)$ with the spectral weights of $H$ at $1$.

For $s\ne0$, writing $u_o$ for the open component, we have
$$u=k(1-u_o)(s+L)^{-1}e,\qquad s F=kp(1-u_o).$$
The open component of the resolvent vector is $p/s+\int d\sigma(\lambda)/(s+\lambda)$, by projection onto constants. Eliminating $u_o$ gives the formula. Its real and imaginary parts give
$$t_\omega=\frac{\theta+\int\lambda(\lambda^2+\omega^2)^{-1}d\sigma(\lambda)}
{p+\int\omega^2(\lambda^2+\omega^2)^{-1}d\sigma(\lambda)}.$$
The numerator decreases and the denominator increases, both strictly when $\sigma\ne0$. At zero frequency use $\lambda\geq\gamma$. For refreshes, $L$ acts by $\gamma$ on the orthogonal complement of the constants.
\end{proof}

In particular the high frequency limit of $t_\omega$ is $\theta$, independently of the field if the open rate is fixed. These limits concern a normalized slow response after subtracting the background. They need not be the limits for the whole liquid.

The correction at low frequency has a direct interpretation. For a stationary gate write $e(t)$ for the indicator at time $t$. Then
$$t_0=\frac{\theta}{p}+\frac{1}{p^2}\int_0^\infty {\rm Cov}(e(t),e(0))\,dt.$$
Indeed $\langle e^{-tL}e,e\rangle-p^2=p\int e^{-t\lambda}d\sigma(\lambda)$. Integrate this equality and use the theorem. Thus a simulation could test the correction using the singlet occupancy and its return correlations. One would have to follow the local environment through successive encounters. Stopping the correlation measurement at separation of the original 2 molecules answers a different question.

\medskip
\noindent{\bf From spin transitions to acoustic time.} The short time calculation suggests a model in which the first step out of a singlet is to a triplet. Assume that after averaging many encounters the total spin is a reversible Markov chain on $0,1,2$ with transitions only between neighbors. This replaces coherent dynamics by rates and assumes equilibration within each multiplet. Its probabilities and forward rates are written
$$\pi_0=p=\frac{1}{Z},\qquad \pi_1=\frac{aj}{Z},\qquad \pi_2=\frac{a^3h}{Z},\qquad
u=k_{01},\qquad v=k_{12},$$
where $j=3+2y$ and $h=5+10y+4y^2$. The reverse rates are $pu/\pi_1$ and $\pi_1v/\pi_2$ by detailed balance. The gate here is the total spin of the local pair, and the slow variable is still distinct from that spin. There is a direct formula with no eigenvalues to compute.

\begin{prop}
Suppose redraws take place at rate $1/\theta$ in state $0$ only. For positive rates $u$ from $0$ to $1$ and $v$ from $1$ to $2$ the low frequency time is
$$t_0=\frac{\theta}{p}+\frac{(1-p)^2}{pu}+\frac{\pi_2^2}{\pi_1v}.$$
For any finite irreducible reversible gate with a single open state of probability $p$ and total exit rate $u>0$, the first 2 terms give a lower bound.
\end{prop}

\begin{proof}
Solve $Lg=e-p$ on the space of mean zero functions. By the spectral formula the correction to $\theta/p$ is $\langle Lg,g\rangle/p^2$. At state $0$, $u(g_0-g_1)=1-p$. At state $2$, detailed balance gives $\pi_1v(g_1-g_2)=p\pi_2$. Substituting these 2 differences in
$$\langle Lg,g\rangle=pu(g_0-g_1)^2+\pi_1v(g_1-g_2)^2$$
proves the formula. For a general gate retain just the terms from edges incident to the open state. With exit rates $u_i$ their sum is $p\sum_i u_i(g_0-g_i)^2$. Use $\sum_i u_i(g_0-g_i)=1-p$ and Cauchy-Schwarz.
\end{proof}

For the optical example at $77$ K this gives the following coefficients, with $1/u,1/v$ and $\theta$ in the same time units.
$$\begin{aligned}
t_0(55)&\simeq 7.1093\,\theta+5.2500/u+0.6026/v,\\
t_0(90)&\simeq14.1399\,\theta+12.2106/u+1.4264/v.
\end{aligned}$$
If the 3 parameters are held fixed the ratio lies between the smallest and largest ratios of corresponding coefficients, about $1.989$ and $2.367$. Allowing the forward rates to vary invalidates that comparison. For example, an increase of $u$ shortens the residence in the singlet but also increases the rate of return from the triplet at fixed spin probabilities. The integrated time decreases because successive samples are less correlated.

Even then the mean duration $1/u$ of an open visit is at most $pt_0/(1-p)^2$. Identifying the nominal times with their low frequency limits would put this duration below $5.10$ and $4.34$ ps, respectively. A reading at just one positive frequency gives a lower bound on $t_0$ and cannot by itself justify this last identification.

\medskip
\noindent{\bf How to test the time law.} With equilibrium refreshes write $\ell=1/\gamma$. The entire measure away from zero is $(1-p)\delta_\gamma$. The formulas become
$$F(s)=\frac{kp(s+\gamma)}{s^2+(k+\gamma)s+k\gamma p},\qquad
t_\omega=\frac{(1+\omega^2\ell^2)\theta+(1-p)\ell}{p+\omega^2\ell^2}.$$
For $0<p<1$ there are 2 distinct modes, since the quadratic is negative at $s=-\gamma$ and positive at zero. With $p=1/Z$ we obtain $t_0=(\theta+\ell)Z-\ell$. Thus a finite spin time can increase the slope of the time against $Z$.

Take $\ell=0.55$ ps merely to illustrate a subpicosecond time. The spin diffusion estimate of Fernandez-Alonso et al.\ \cite{FA} does not give the correlation time of the singlet indicator. Calibrating again on the time at $55$ T at $38$ MHz gives $\theta=3.290$ ps and $t_\omega=53.75$ ps at $90$ T. Even the sign of a very small inferred correction matters. Solving the zero frequency equations on the central times as if they were exact would give
$$\ell=\frac{t_2 Z_1-t_1 Z_2}{Z_2-Z_1}<0.$$
The formal answer is $-0.31$ ps. The central inputs cannot resolve the small positive correction.

A test is available without specifying the detailed spin process. Suppose the gate has probability $p$ known from an independent measurement, and the normalized complex response is measured at several frequencies. The real part of its inverse has the form
$$Re(1/F)-1=\frac{1}{p}\int\frac{\omega^2}{\lambda^2+\omega^2}\,d\sigma(\lambda).$$
It increases strictly from $0$ to $(1-p)/p$ for a nontrivial gate. A single added line would give zero throughout. The finite chain can even be recovered in part from exact frequency data.

\begin{prop}
For a finite gate the normalized response on any open frequency interval determines $p,\theta$ and the measure $\sigma$. It need not determine the transition graph.
\end{prop}

\begin{proof}
The rational function $1/F$ is uniquely determined on its domain. The high frequency limit of its real part gives $1/p$, and $t_\omega$ gives $\theta$ in the limit. The poles and residues of $p(1/F-1)/s-\theta$ give $\sigma$. Splitting a closed state of an equilibrium refresh process into several states with the same total probability leaves the displayed response unchanged.
\end{proof}

In applying this test one needs the static amplitude as well as a common background. Continuation from imprecise data on a short interval can be very unstable. In particular at $38$ MHz a time of $0.55$ ps gives $\omega\ell\simeq0.00013$.

There is a simpler test of the fast limit at just one frequency. Fix $T,g$ and fit the inferred times to $t=u+vy+wy^2$. An exact fit is of the form $\theta Z_a$ for some $\theta,a>0$ if and only if
$$b_0=u-3v/2+5w/2,\qquad b_1=v/2-5w/4,\qquad b_2=w/4$$
are positive and $b_1^3=b_0^2 b_2$. Indeed these numbers must be $\theta,\theta a,\theta a^3$, and conversely take $\theta=b_0$, $a=b_1/b_0$. With this $a$ the measured masses $|\Delta z|^2/Re(\Delta z)$ divided by $m^2$ must all be the same positive constant. The 2 tests together are sufficient since the mass and time determine the complex increment.

\medskip
\noindent{\bf A maximum of the loss.} Return to the model $\Delta z=\Lambda m^2/(1-i\omega\theta Z)$. As the field increases there are 2 competing effects. The polarization grows and the time grows. Eventually the slow variable can no longer follow the pressure. This gives a test at frequencies where the maximum occurs in the field range of the measurements.

\begin{thm}
Suppose $a,\theta,\Lambda$ are field independent with $1/4\leq a\leq1$ and $\theta,\Lambda>0$, and $\Delta z=\Lambda m^2/(1-i\omega\theta Z)$. At any positive frequency the excess in $A$ has exactly one maximum for $B>0$. Its field decreases strictly with frequency. At the maximum $\omega\theta Z>1$.
\end{thm}

\begin{proof}
Primes denote $x$ derivatives. Up to a positive constant the excess is $(Z')^2/[Z(1+r)]$ with $r=(\omega\theta Z)^2$. Divide its logarithmic derivative by $Z'/Z$. The result is
$$2R-1-\frac{2r}{1+r},\qquad R=\frac{ZZ''}{(Z')^2}.$$
Write $u=\cosh x$ and $Z=A_1+C_1u+Du^2$ with $A_1=1+a-a^3$, $C_1=2(a+a^3)$ and $D=4a^3$. All 3 coefficients are positive and
$$R=\frac{u^2}{u^2-1}\frac{Z}{u Z_u}+\frac{2DZ}{Z_u^2}.$$
The first term decreases strictly. Indeed $uZ_u/Z$ is the mean degree with weights $A_1,C_1u,Du^2$, increasing with derivative in $\log u$ equal to the variance. The derivative of $Z/Z_u^2$ has the sign of
$$C_1^2-4A_1D=4a^2(a-1)(5a^3+5a^2+3a-1)\leq0.$$
Thus $R$ decreases strictly from infinity to $1$. The divided derivative decreases to $-1$ and decreases at fixed field as the frequency grows. At its zero, $2r/(1+r)=2R-1>1$.
\end{proof}

For the calibration at $55$ T the following are mathematical predictions for the maximum. The values far outside the range of calibration illustrate the limits of extrapolation.
\begin{center}
\begin{tabular}{|l|rrrrrr|}
\hline
Frequency in GHz & $0.038$ & $0.210$ & $1$ & $3$ & $5$ & $10$\\[2pt]
Field in T & $233.8$ & $184.0$ & $138.4$ & $107.9$ & $95.9$ & $84.4$\\[2pt]
\hline
\end{tabular}
\end{center}
There is already a warning at $138$ T. Since $Re(\Delta z)\leq\Lambda m^2$, varying the time alone gives a speed drop of at most $13.19$ percent there. Nomura et al.\ \cite{N} describe a drop of about $20$ percent in their single turn coil experiment. The pulse and cell conditions differ. If the drops were directly comparable, the strength or the background would have to change as well.

A test within the original field range is possible by changing temperature. For a common exchange $J/k_B=-15$ K in the fast singlet model, the time ratio is independent of the attempt time at each temperature, even if this time changes rapidly with temperature.
\begin{center}
\begin{tabular}{|l|rrrrrr|}
\hline
Temperature in K & $60$ & $65$ & $70$ & $77$ & $80$ & $85$\\[2pt]
$\tau(90)/\tau(55)$ & $2.744$ & $2.446$ & $2.222$ & $1.989$ & $1.910$ & $1.799$\\[2pt]
\hline
\end{tabular}
\end{center}
For the same liquid at the same temperature, the product of the time ratio and $I(90)/I(55)$ should be one. This test needs no value of the exchange energy.

\medskip
\noindent{\bf Changing the temperature at fixed field.} There is already a test of the strength. At $55$ T Nomura et al.\ \cite{N} report no resolved dependence of the relative velocity change on temperature or frequency. Figure 3(b) puts the drop near $4$ percent from about $55$ to $90$ K at $20$, $60$ and $120$ MHz. We use $v_T$ for the zero field speed, read approximately from Figure 3(a). For a literal drop $h_T$ put $d_T=h_T/(1-h_T)$. Consider
$$d_T(\omega)=v_T\left(F_T+\frac{\Lambda P_T}{1+\omega^2t_T^2}\right),\qquad F_T\geq0,$$
with $\Lambda>0$ constant and $P_T$ a prescribed strength factor. Take $P_T=m^2$ or $m^2/Z$, the latter allowing only a fraction $1/Z$ of active configurations. With $F_T=0$ in the limit $\omega t_T\to0$, calibrate each law at $77$ K to $h=.04$. The entries for $100h$ follow by scaling $d$ with $v_T P_T$. We give $J/k_B$ in K.
\begin{center}
\begin{tabular}{|l|rrrrrrr|}
\hline
$T$ in K & $55$ & $62$ & $66$ & $71$ & $77$ & $84$ & $89$\\[2pt]
\hline
$v_T$ in m/s & $1182$ & $1130$ & $1102$ & $1060$ & $1000$ & $957$ & $915$\\
$m^2$ at $-15$ & $6.75$ & $5.73$ & $5.24$ & $4.65$ & $4.00$ & $3.45$ & $3.07$\\
$m^2/Z$ at $-48$ & $5.13$ & $4.84$ & $4.65$ & $4.38$ & $4.00$ & $3.66$ & $3.38$\\[2pt]
\hline
\end{tabular}
\end{center}
Can we compensate by varying $t_T$? Take $2$ readings at a lower temperature $c$, at $\omega,k\omega$ with $k>1$, and one at a higher temperature $p$ at any frequency. Allow $0<L\leq d_T\leq U$ throughout. Put $R=U/L$ and $C=v_p P_p/(v_c P_c)$.

\begin{prop}
Suppose $1<R<k$ and $0<e_*<(k-R)/(k-1)$, where
$$e_*=1-C\frac{(k^2-1)R}{k^2-R}.$$
Then $e_*$ is the infimum of the largest of the $3$ fast fractions $v_T F_T/d_T$, allowing independent positive times at the $2$ temperatures and a common adjustable $\Lambda$.
\end{prop}

\begin{proof}
Write $x=d_c(\omega)$, $y=d_c(k\omega)$, $b=v_cF_c$, $X=x-b$, $Y=y-b$. Elimination gives
$$v_c\Lambda P_c=\frac{(k^2-1)XY}{k^2Y-X}.$$
If $b/y>e_*$ we are done. Otherwise $X/Y\leq(R-e_*)/(1-e_*)<k$. The quotient increases with $X$ and decreases with $Y$. Its derivative in $b$ at fixed $x,y$ has the sign of $X^2-k^2Y^2$, hence is negative from $0$ to $b$. Setting $b=0$, $x=U$, $y=L$ gives the upper bound $L(1-e_*)/C$. The slow part at $p$ is therefore at most $L(1-e_*)$. For sharpness use these cold readings with $\omega^2 t_c^2=(R-1)/(k^2-R)$. Take $t_p\to0$ and choose $F_p$ to give $d_p=L$.
\end{proof}

Group the $20$ and $120$ MHz points near $55$ K as one temperature, take $89$ K at $20$ MHz and allow $.034\leq h\leq.045$. Then $k=6$, $R=.045\cdot.966/(.034\cdot.955)$ and $C$ is $.43686$ or $.64657$. The $2$ infima are $.4094$ and $.1259$. Using $60$ and $120$ MHz instead at the lower temperature gives $.3407$ and $.0242$. Under the linear phase convention use $R=.045/.034$, giving $.4164$ and $.1363$ for $k=6$.

With zero fast part, the same upper bound on the strength at $c$ would require $\Lambda_p/\Lambda_c\geq1/(1-e_*)$ for a variable coupling, about $1.69$ and $1.14$ for the first comparison. An extra factor $1/T$ steepens the discrepancy. These tests are conditional on grouping nearby temperatures and using a single relaxation time at each. They give no bound at $77$ K without a law connecting the temperatures.

\section{Optical and acoustic measurements}

If the time is inversely proportional to the singlet probability, its product with the normalized optical area must be constant at a common temperature. What do the measurements say? One must distinguish 2 objects in Figure 9(d) of Nomura et al.\ \cite{N}. The dotted curve is a calculation with $J/k_B=-15$ K. The symbols give areas of absorption peaks divided by their zero field areas. Using the dotted curve to check a time calculated with the same partition function would give a constant by construction.

There are earlier measurements of the transparency of liquid oxygen by Uyeda, Yamagishi and Date \cite{UYD2}. Nomura et al.\ \cite{NO} also compared liquid and solid oxygen above $100$ T. For a numerical test we use the 2 bands in Figure 9(d) of Nomura et al.\ \cite{N}. This gives an optical shot at $79$ K up to $143$ T. We compare it with sound at $77$ K in a different magnet. Let $I$ denote the normalized area and $t$ the time inferred from the excess slowness. As a first test we set the fast increment to zero and identify the quotient $t_*=Im(\Delta z)/(\omega Re(\Delta z))$ with the time $t$ of a single added line, assuming an unchanged background. With several added lines the quotient is a weighted mean. We use $t$ in ps and $I$ dimensionless.

We first make the comparison without a temperature correction. The arrows refer to the optical sweep only. The same acoustic inputs are used in each column. The last 2 columns are for the better separated $(0,1)$ band.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|r|rr|rr|rr|}
\hline
& &\multicolumn{2}{c|}{$I$ for $(0,1)$}&\multicolumn{2}{c|}{$I$ for $(0,0)$}&\multicolumn{2}{c|}{$It$ for $(0,1)$}\\[2pt]
$B$ in T & $t$ in ps & $\uparrow$ & $\downarrow$ & $\uparrow$ & $\downarrow$ & $\uparrow$ & $\downarrow$\\[2pt]
\hline
$55$ & $26.75$ & $.813$ & $.713$ & & & $21.76$ & $19.06$\\[2pt]
$60$ & $29.03$ & $.806$ & $.701$ & $.858$ & $.649$ & $23.40$ & $20.36$\\[2pt]
$65$ & $30.94$ & $.787$ & $.668$ & $.825$ & $.563$ & $24.36$ & $20.67$\\[2pt]
$70$ & $35.38$ & $.761$ & $.627$ & $.705$ & $.530$ & $26.93$ & $22.18$\\[2pt]
$75$ & $38.99$ & $.728$ & $.608$ & $.687$ & $.515$ & $28.37$ & $23.71$\\[2pt]
$80$ & $43.10$ & $.698$ & $.571$ & $.660$ & $.493$ & $30.07$ & $24.60$\\[2pt]
$85$ & $48.13$ & $.653$ & $.522$ & $.597$ & $.455$ & $31.43$ & $25.15$\\[2pt]
$90$ & $52.90$ & $.608$ & $.493$ & $.567$ & $.407$ & $32.17$ & $26.05$\\[2pt]
\hline
\end{tabular}
\end{center}
On page 8 of the preprint rendered at $1224$ by $1584$, the axes give $X=906+1.14B$, $Y=276.5-134 I$. We use the nearest column and its 2 neighbors, and take midpoints of the vertical ranges of colored pixels for the filled and open symbols separately. For instance the blue ranges at $55$ T are $165$-$170$ and $179$-$183$, and at $90$ T they are $192$-$198$ and $207$-$214$. The program gives the cutoffs and all the ranges. The magenta symbols at $55$ T are hard to separate and have been omitted. The last digits describe the procedure, well beyond the experimental precision.

The nominal time ratio $1.978$ requires $I(90)/I(55)=0.506$. We obtain $0.748$ and $0.691$, giving product ratios $1.479$ and $1.367$. From $60$ to $90$ T the product ratios are $1.375,1.279$ for $(0,1)$ and $1.204,1.142$ for $(0,0)$. The sign of the endpoint change agrees in all 4 comparisons.

There is a simple way to read the discrepancy. Calibrating the constant on the increasing branch at $55$ T requires the $(0,1)$ area at $90$ T to be about $0.411$ in place of $0.608$. Calibrating on the decreasing branch gives $0.360$ in place of $0.493$. These extrapolations assume the optical ratios can be transferred unchanged across $2$ K.

The zero field point supplies no independent check. The optical normalization fixes $I(0)=1$, while the added slowness at zero field vanishes by definition. Thus extracting a zero field time from the acoustic increment requires an extrapolation. Figure 9(e) of Nomura et al.\ \cite{N} also cannot give an independent check, since the magnetization shown there is inferred from the optical absorption.

\medskip
\noindent{\bf How much error is needed?} Nomura et al.\ \cite{N} estimate the optical error by repeating the measurement at different temperatures and maximum fields. The bar at the right of Figure 9(d) extends from row $236$ to row $263$, giving a half length of about $0.10$ in normalized area. The authors discuss motion of the liquid and pressure inhomogeneity as possible sources of hysteresis. They give no covariance across fields or between the bands. The changes from one branch to another should not be counted as independent repetitions.

For acoustics, the bar near $90$ T gives about $20$ units in $A$. There is no corresponding bar at $55$ T. In particular we cannot attach a confidence level to the following test. We ask for the smallest absolute optical tolerance permitting a constant product throughout a branch. This is a question about intervals, even when the errors inside the intervals may be systematic.

\begin{prop}
At each field $i$ suppose the time can be chosen in $[l_i,u_i]$ and the area in $[a_i,b_i]$, with all endpoints positive and the choices free. Enlarge every optical interval by $\delta$ on both sides, retaining positive areas. The least $\delta\geq0$ permitting a common product is
$$\delta_*=\max_{i,j}\left(\frac{l_i a_i-u_j b_j}{l_i+u_j}\right)_+.$$
At any feasible tolerance the allowed positive constants are those between $\max_i l_i(a_i-\delta)$ and $\min_i u_i(b_i+\delta)$.
\end{prop}

\begin{proof}
Every positive value between the extreme products at a field can be attained by continuity. The intervals intersect at a positive value precisely when every lower endpoint is at most every upper endpoint, since all upper endpoints are positive. Solve these inequalities for $\delta$.
\end{proof}

For the rounded values at $55$ and $90$ T alone, the increasing branch of $(0,1)$ needs $0.131$ and the decreasing branch needs $0.088$. For example, taking $\delta=0.10$ at each field on the increasing branch would require the common constant to be at least $26.88$ ps at $90$ T and at most $24.43$ ps at $55$ T. The intervals for the decreasing branch allow $20.76$ to $21.74$ ps.

Allowing $A_{90}$ to move from $205$ to $185$ reduces the tolerance needed on the increasing branch for these 2 fields to $0.096$. The conclusion changes again on including the intermediate fields. The pair $55,85$ T, which is unaffected by this last adjustment, already requires $0.129$.

An unknown common multiplier of the optical readings cancels in product ratios. So does a common multiplier of all acoustic loss differences. A shift applied to the entire plotted $A$ curve including its reference also cancels. Allowing separate changes of opposite signs at the 2 ends of a pulse gives more freedom than any of these calibration changes.

If all bands and branches are required to give the same normalized area, their own scatter must be checked first. At each field take $a_i$ to be the largest of the lower bounds, $b_i$ the smallest of the upper bounds. In addition to the pairwise inequalities in the proposition one needs
$$\delta\geq\frac12\max_i(a_i-b_i)_+.$$
Indeed this is precisely the condition that the enlarged optical intervals intersect at each field. Once imposed, the same proof works with a single acoustic time per field shared by all the optical measurements.

At $65$ T the magenta midpoints alone are $0.825$ and $0.563$, already requiring about $0.131$ regardless of the sound data. Even the choice of opposite edges of the pixel ranges leaves a gap of $31/134$ between rows $167$ and $198$. These readings are sensitive to overlap of the symbols. Pooling the sweeps and interpreting $0.10$ as a hard bound would put the optical observations themselves in conflict.

\medskip
\noindent{\bf Sensitivity to the acoustic readings.} Here are the least optical tolerances using all available fields of each branch. The first 2 columns use $8$ fields, the last 2 use $7$. The optical inputs are midpoints, except in the second row where each vertical range of pixels is allowed in full.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|l|rr|rr|}
\hline
&\multicolumn{2}{c|}{$(0,1)$}&\multicolumn{2}{c|}{$(0,0)$}\\[2pt]
Inputs & $\uparrow$ & $\downarrow$ & $\uparrow$ & $\downarrow$\\[2pt]
\hline
Rounded acoustics & $.131$ & $.088$ & $.062$ & $.057$\\[2pt]
Optical pixel ranges & $.110$ & $.065$ & $.043$ & $.037$\\[2pt]
$A_{90}$ alone varied by $20$ & $.129$ & $.081$ & $.050$ & $.057$\\[2pt]
Acoustic trace and $90$ T range & $.117$ & $.071$ & $.021$ & $.033$\\[2pt]
Also vary $h$ by $.002$ & $.089$ & $.048$ & $.000$ & $.016$\\[2pt]
Wider endpoints, fixed $h$ & $.080$ & $.040$ & $.021$ & $.033$\\[2pt]
\hline
\end{tabular}
\end{center}
In row 4 take $185\leq A_{90}\leq230$. At the other fields take the dark pixel ranges of the $38$ MHz curve, converted by $A=(423.5-Y)/1.246$. In order from $55$ to $85$ T the row intervals are
$$[355,366],\ [333,349],\ [321,332],\ [298,309],\ [271,282],\ [241,250],\ [201,214].$$
Row 5 enlarges the velocity drop by $0.2$ percentage points in each direction as a sensitivity check. Row 6 returns to row 4 and replaces the first range by $45\leq A_{55}\leq60$. None of these rectangles is a published joint error region. In the units of the table, with $v_0=1000$ m/s, one uses
$$t/{\rm ps}=\frac{(A-11)(1-h)}{4\pi^2 h}.$$
This increases with $A$ and decreases with $h$, so opposite corners give the exact time interval for these inputs. The calculation pairs the different traces of Figures 3 and 4 as before.

How much does the temperature matter? As one illustration, put $F_T(B)=Z_T(0)/Z_T(B)$ for $J/k_B=-15$ K and multiply the actual optical points by $F_{77}(B)/F_{79}(B)$. This assumes the relative temperature correction given by the dimer model. At $55$ and $90$ T these factors are $0.982$ and $0.956$. The 2 product ratios become $1.439$ and $1.330$, and the tolerances in the first row for $(0,1)$ become $0.122,0.080$ in the original optical units. The correction alone is small for this exchange.

In particular the close agreement of the time ratios $1.989$ and $1.978$ tests the shape calculated from an exchange energy. The areas actually plotted at $79$ K differ substantially from the calculated $0.657$ and $0.339$ at $55$ and $90$ T.

\medskip
\noindent{\bf A separate acoustic shot.} Nomura et al.\ \cite{NSTC} give a further comparison in Figure 6. The $77$ K liquid was probed at $38.8$ MHz with a single turn coil. Read the solid rising traces of panels (e) and (f). Approximate amplitudes at $0,55,90$ T are $0.194,0.164,0.097$ V. With apparent drops $0.027,0.076$, the phase convention linear in the drop gives a time ratio
$$\frac{\log(0.194/0.097)}{\log(0.194/0.164)}\frac{0.027}{0.076}\simeq1.47.$$
Treating the drops as literal speed changes gives about $1.39$. The amplitude oscillates strongly near $90$ T. Substituting $0.076$ or $0.106$ V, values near $87$ and $92$ T, in the first calculation gives $1.98$ or $1.28$. These substitutions illustrate sensitivity only. The authors report interference between incident and reflected waves and instabilities on the falling pulse. In the subsequent study Nomura et al.\ \cite{N} explicitly restrict the acoustic results from this technique to speed. We exclude these amplitudes from the interval tests.

\medskip
\noindent{\bf A test with one optical measurement.} There is a way of using different temperatures without choosing an exchange energy. The idea is to test how fast the singlet probability could decrease at $77$ K given one value of the optical area at $79$ K. It matters here that the area is normalized at zero field.

Write $Z_T(B,J)$ for the pair partition function, and put $p_T=1/Z_T$, $F_T(B,J)=p_T(B,J)/p_T(0,J)$. Consider the following 2 ways to average, with $\mu$ a probability measure on the real exchange energies, the same at both temperatures.
$$\begin{aligned}
{\rm (i)}\qquad S_T(B)&=\int F_T(B,J)\,d\mu(J),\\
{\rm (ii)}\qquad S_T(B)&=\frac{\int p_T(B,J)\,d\mu(J)}{\int p_T(0,J)\,d\mu(J)}.
\end{aligned}$$
In (i) we keep the relative zero field optical contributions fixed. In (ii) we keep the probabilities of drawing the different pairs fixed. The 2 conventions coincide for a single exchange. In either case the hypothesis to be tested is
$$I_{79}(B)=S_{79}(B),\qquad t_{77}(B)=K/S_{77}(B),\qquad K>0.$$
This applies when the same weighted singlet population controls both signals and the successful draws reset a common slow variable. A sum of separate acoustic lines, each having its own attempt time and coupling, need not have this property.

\begin{thm}
For either averaging convention, with $g\mu_B/k_B=1.343428$ K/T, each row gives an implication
$$I_{79}(H)\geq x\quad\Longrightarrow\quad
\frac{t_{77}(B_2)}{t_{77}(B_1)}<r$$
for arbitrary distributions of exchange energies. Fields are in T. The last $3$ columns are parameters for checking the inequalities.
\begin{center}
\begin{tabular}{|rrr|rr|rrr|}
\hline
$B_1$ & $B_2$ & $H$ & $x$ & $r$ & $c$ & $10^5 d_{\rm i}$ & $10^5 d_{\rm ii}$\\[2pt]
\hline
$55$ & $90$ & $90$ & $.500$ & $1.577$ & $1$ & $98750$ & $98810$\\[2pt]
$55$ & $90$ & $90$ & $.493$ & $1.591$ & $1$ & $98794$ & $98850$\\[2pt]
$55$ & $90$ & $90$ & $.485$ & $1.608$ & $1$ & $98845$ & $98897$\\[2pt]
$55$ & $90$ & $90$ & $.390$ & $1.837$ & $1.055$ & $99244$ & $99278$\\[2pt]
$55$ & $90$ & $90$ & $.345$ & $1.972$ & $1.075$ & $99450$ & $99476$\\[2pt]
$55$ & $90$ & $90$ & $.343$ & $1.9775$ & $1.074$ & $99464$ & $99490$\\[2pt]
$65$ & $85$ & $80$ & $.590$ & $1.300$ & $.56$ & $98750$ & $98787$\\[2pt]
$65$ & $85$ & $80$ & $.575$ & $1.316$ & $.56$ & $98808$ & $98843$\\[2pt]
\hline
\end{tabular}
\end{center}
No restriction on the sign of the individual exchange energies is required.
\end{thm}

\begin{proof}
For one exchange abbreviate the $77$ K partition functions at $0,B_1,B_2$ by $M,A,B$ and the $79$ K partition functions at $0,H$ by $N,D$. A sufficient polynomial inequality is
$$P=L(rA-B)D+c(xD-N)AB>0,$$
with $L=M$ in case (i) and $L=N$ in case (ii).

Indeed in case (i) divide by $ABD$ to obtain
$$F_{77}(B_1,J)-rF_{77}(B_2,J)+c(F_{79}(H,J)-x)<0.$$
After integration the last term is positive or zero by hypothesis. In case (ii) divide instead by $NABD$. The inequality becomes
$$p_{77}(B_1,J)-rp_{77}(B_2,J)+c\big(p_{79}(H,J)-xp_{79}(0,J)\big)<0.$$
Integration gives the required result again. We give the arithmetic details for verifying the strict signs over the entire range of exchanges.

Measure $J/k_B$ in K and put $u=\exp(2(J/k_B)/(77\cdot79))$. The statistical weights $a$ at $77,79$ K are respectively $u^{79},u^{77}$. Thus at a field $b$ the factor for temperature $T$ is the polynomial
$$1+(3+2y)u^n+(5+10y+4y^2)u^{3n},\qquad
y=\cosh(1.343428 b/T)-1,\qquad n=77\cdot79/T.$$
In particular $P$ has degree at most $705$. We obtain a polynomial $Q$ below $P$ for $u>0$ by using lower bounds on $y$ in the 2 positive products $rLAD,cxDAB$ and upper bounds in the subtracted products $LBD,cNAB$. For $s=1.343428 b/T$ use
$$y_-=\sum_{j=1}^{12}\frac{s^{2j}}{(2j)!},\qquad
y_+=y_-+\frac{s^{26}}{26!}\frac{1}{1-s^2/(27\cdot28)}.$$
These bounds follow from the ratio of successive terms of the tail.

Write $Q(u)=\sum q_m u^m$ and use the tabulated $d$ for each convention. For $k=0,\ldots,705$ the 2 sums
$$\sum_m q_m d^m \binom{m}{k},\qquad
\sum_m q_m d^m \binom{705-m}{k}$$
are strictly positive for every row, with the usual zero convention. These are finite rational checks. To reproduce them start with $q_m d^m$ for each $m$. For the first sum multiply successively by $(m-k)/(k+1)$ to advance from $k$ to $k+1$, stopping after index $m$. For the second use $705-m$ in place of $m$. The companion program verifies all $8\cdot2\cdot2\cdot706$ signs with integers after clearing denominators.

The sums are the coefficients of $Q(d(1+v))$ and $(1+v)^{705}Q(d/(1+v))$. Taking $v\geq0$ covers $u\geq d$ and $0<u\leq d$ respectively. This proves positivity and the theorem.
\end{proof}

For a check on the scale, the nominal ratio $1.97761$ requires $I_{79}(90)<0.343$. A single exchange giving this ratio has $J/k_B\simeq-15.555$ K and gives $I_{79}(90)\simeq0.34286$. This near equality is a check on the mathematical boundary. The last digits are of no experimental significance.

The polynomial calculation has a simple interpretation. At a fixed optical threshold $x$, a proposed time ratio $r$ imposes a linear inequality between 2 averages of singlet probabilities. The number $c$ tells us how much of the optical inequality to add to that inequality before testing it on individual pairs. The same $c$ must work simultaneously for all exchange energies. This is why the check permits arbitrary distributions, including molecules with quite different preferred geometries.

The powers $77$ and $79$ come from taking the nominal temperatures as exact inputs. A temperature drift along a pulse changes both the exchange weight and the Zeeman factor. Varying $J$ at a fixed temperature accounts for the first change alone. The comparison also requires the same mixture of geometries at both temperatures, an assumption worth checking when the pressures differ.

\newpage
\noindent{\bf What the different sweeps allow.} On the increasing branch of $(0,1)$ the midpoint at $90$ T is $0.608$. Even subtracting $0.10$ leaves more than $0.50$. The theorem then gives a time ratio below $1.577$. With fixed nominal velocities even $A_{55}=60$ and $A_{90}=185$ give $1.593$. On the decreasing branch, $0.493$ less $0.10$ gives a floor above $0.390$. The upper bound $1.837$ still misses the central ratio, but allows $1.593$.

One can avoid both endpoints. Allow the full optical pixel range at $80$ T on the increasing branch and an additional $0.10$. The lower limit is $(276.5-186)/134-0.10>0.575$. Thus $t(85)/t(65)<1.316$. On the acoustic side the dark pixel ranges and an absolute change of at most $0.002$ in each $h$ give
$$\frac{t(85)}{t(65)}\geq\frac{(423.5-214)/1.246-11}{(423.5-321)/1.246-11}
\frac{(1-.081)\cdot .050}{.081(1-.050)}>1.3167.$$
The separation is very small. Even a change of one pixel can matter here. This is a conditional incompatibility with specified inputs.

It is useful to construct actual fits. Use the wider endpoint intervals, with the acoustic trace intervals elsewhere. Take $J/k_B=-24$ K and $\theta=5.90$ ps on the decreasing branch, and $J/k_B=-40$ K and $\theta=10.90$ ps on the increasing branch. These are separate examples for $(0,1)$. The predictions $t=\theta Z_{77}$ and $I=F_{79}$ can be realized as follows.
\begin{center}
\setlength{\extrarowheight}{1pt}
\begin{tabular}{|r|rr|rrr|}
\hline
&\multicolumn{2}{c|}{Decreasing, fixed $h$}&\multicolumn{3}{c|}{Increasing, adjusted $h$}\\[2pt]
$B$ in T & $A$ & $I$ & $100h$ & $A$ & $I$\\[2pt]
\hline
$55$ & $57.87$ & $.709$ & $3.780$ & $60.00$ & $.793$\\
$60$ & $67.72$ & $.664$ & $4.500$ & $72.58$ & $.757$\\
$65$ & $82.07$ & $.619$ & $4.926$ & $82.26$ & $.721$\\
$70$ & $97.35$ & $.573$ & $5.800$ & $100.53$ & $.683$\\
$75$ & $117.11$ & $.528$ & $6.500$ & $118.36$ & $.644$\\
$80$ & $140.59$ & $.484$ & $7.221$ & $139.25$ & $.605$\\
$85$ & $168.59$ & $.442$ & $8.169$ & $168.14$ & $.566$\\
$90$ & $199.70$ & $.401$ & $8.500$ & $187.72$ & $.526$\\[2pt]
\hline
\end{tabular}
\end{center}
Compute $A=11+4\pi^2t h/(1-h)$ with $t$ in ps. If outside the interval, use the nearer endpoint and solve back for $h$. The changes in $h$ stay below $0.003$ and the optical corrections below $0.10$. These examples test the time law only. They neither fit a common equilibrium curve to both branches nor impose the additional strength law in $m^2$.

Both fits use the measured speed to infer the required loss. In particular these are existence examples within rectangles. They are not independent predictions for the acoustic loss. The first example needs the wider range at $55$ T. In the second, the velocity drops at $65$ and $85$ T have to move in opposite directions by about $0.27$ percentage points. The change from $0.2$ to $0.3$ percentage points suffices here to turn an exclusion into a fit.

The signs of the changes matter. The ratio $t(85)/t(65)$ contains $d_{65}/d_{85}$. A common factor in the delays cancels exactly, whereas decreasing the first delay and increasing the second both lower the ratio. For example, an error in a common reference travel time used to normalize the $2$ phase delays rescales them together. It cannot produce the opposite shifts used in the fit.

It would be useful to repeat the comparison on the same thermodynamic path. The most informative published points for separating the possibilities need not be at the highest fields. The time ratio at $65$ and $85$ T, together with the optical area at $80$ T, already tests the singlet model without using the end of the acoustic pulse. A record of the temperature and pressure histories would help distinguish changing pair populations from a change of the open rate.

\newpage
\section{Exchange of partners}

\medskip
\noindent{\bf What can the field do to a singlet?} Consider a pair of oxygen molecules which has already been found in a singlet. Can a magnetic field still affect its chance of rearranging? There is a distinction between the frequency of attempts, the probability of success per attempt and the probability of having at least one success before the pair separates.

For example, with rearrangement rate $k$ and independent exit rate $u$ from the singlet, the chance of success before exit is $k/(k+u)$. A change of $u$ alone changes this probability. We are interested in $k$ itself, the rate per unit time conditional on the singlet. In the limit of rapid sampling, $1/t=pk$. At the same temperature with $I=p/p(0)$,
$$I(B)t(B)=\frac{1}{p(0)k(B)}.$$
Transferring the optical ratios unchanged for an estimate, the $2$ sweeps of the $(0,1)$ band require $k(90)/k(55)=0.676,0.732$. With an unchanged prefactor this amounts to an increase in the activation free energy, in K, of
$$77\log\frac{k(55)}{k(90)}\simeq30.1,\ 24.1.$$
For a magnetic origin the change in free energy is the integrated difference of the moments of the initial and activated states. Dividing by $35$ T gives average moment differences of $1.28,1.02$ Bohr magnetons. These are substantial on the scale of a molecule whose saturation moment is $2$ Bohr magnetons.

To see where such a moment can occur, consider a tagged singlet pair and $n$ more spin $1$ molecules. Let $P$ project onto the singlet of the tagged pair, let $M$ be the total spin projection and put $x=g\mu_BB/(k_BT)$. The initial and activated weights are taken to be positive sums or integrals of expressions of the form
$$Q(x)=Tr(Pe^{-H_0/(k_BT)}P e^{xM}),$$
where $H_0$ is invariant under simultaneous spin rotations. All coefficients and geometries in the integrals are independent of field. Singlet energies, including their dependence on geometry, are included in $H_0$.

\begin{thm}
For $k=k_*Q^\ddagger/Q$ with fixed $k_*>0$ and nonzero weights as above, the conditional rate is constant in field for $n=0,1$. For $n=2$ each weight has the form
$$c_0+c_1(1+2\cosh x)+c_2(1+2\cosh x+2\cosh 2x),$$
with $c_s\geq0$. The rate can then depend on the field.
\end{thm}

\begin{proof}
On the range of $P$ the rotation representation is that of the $n$ remaining spins. The compressed operator commutes with the rotations even if $P$ does not commute with $H_0$. On a spin $s$ summand with multiplicity it is the identity on the spin space times a positive matrix on the multiplicity space. Its contribution is the trace of this matrix times $\sum_{m=-s}^s e^{mx}$. For $n=0,1$ there is just one spin, respectively $0,1$, whose factor cancels. Two spins give $0,1,2$. Changing the exchange of these $2$ spins changes the relative coefficients, giving a nonconstant ratio.
\end{proof}

Thus one neighbor can change the total spin of the tagged pair and still give no field dependence to this conditional rate. The obstruction uses a common $g$ and an equilibrium ratio with field independent transmission.

\medskip
\noindent{\bf Magnetic anisotropy and memory.} A molecule has an axis. The spins of the $2$ molecules can couple to different axes. Could this produce the whole effect even in isolation? Soda et al.\ \cite{Soda} discuss a single ion anisotropy of about $0.4$ meV for confined oxygen and quote about $0.5$ meV for the gas. We use $6$ K as a scale for a test. It is not a measured bound for the liquid.

\begin{prop}
In units of K let the spin energy relative to the isotropic singlet be
$$H=-j\mathbf S^2-\gamma BM+V,\qquad
V=\sum_{i=1}^2 D_i\left((\mathbf S_i\cdot u_i)^2-\frac23\right),$$
where $j=J/k_B\leq0$, $|D_i|\leq D$, the $u_i$ are unit vectors and $\gamma=g\mu_B/k_B$. For the unit singlet $\xi$ and $B\geq0$ we have
$$1\leq\langle e^{-H/T}\xi,\xi\rangle\leq 1+\delta_B,\qquad
\delta_B=\frac{8D^2}{9T^2}\frac{e^L-1-L}{L^2},$$
where $L=(2\gamma B+4D/3)/T$ and the quotient has value $1/2$ at zero.
\end{prop}

\begin{proof}
Either single spin in $\xi$ is maximally mixed. Its squared projection has mean $2/3$ and variance $2/9$. Hence $\langle H\xi,\xi\rangle=0$ and $\|H\xi\|^2=\|V\xi\|^2\leq8D^2/9$ by the triangle inequality. Also $H/T\geq-L$. For $z\geq-L$,
$$1-z\leq e^{-z}=1-z+z^2\int_0^1(1-v)e^{-vz}\,dv
\leq1-z+z^2(e^L-1-L)/L^2.$$
Integrate against the spectral measure at $\xi$.
\end{proof}

For $D=6$ K, $T=77$ K and $\gamma=1.343428$ K/T, the bounds on the excess are $0.00599$ and $0.01098$, rounded up. With these assumptions at both the initial and activated geometries,
$$\frac{k(55)}{k(90)}\leq(1+\delta_{55})(1+\delta_{90})<1.018.$$
Indeed the bounds survive integration with positive field independent weights. No gap between the singlet and a magnetic level was used. This calculation concerns an equilibrium spin factor. It does not bound changes in a transmission coefficient near a level crossing.

There is also a dynamical alternative. Keep the open rate fixed in the reversible gate model and write $\ell=(1-p)^{-1}\int \lambda^{-1}d\sigma(\lambda)$. Then $pt_0=\theta+(1-p)\ell$. If the inferred times are identified with $t_0$ and the optical ratios transferred unchanged, we need
$$\ell_{90}\geq\frac{p(0)(I_{90}t_{90}-I_{55}t_{55})}{1-p(0)I_{90}}.$$
For antiferromagnetic pairs $p(0)\geq1/9$, giving at least $1.24,0.82$ ps on the $2$ central traces. For $p(0)=1/2$ this becomes $7.48,4.63$ ps, rounded down. These are times for the return of a local singlet, which can involve successive partners.

For a check on the use of low frequency, the same lower bound with $t_\omega$ replacing $t_0$ holds if the spectral gap at $55$ T exceeds $\omega^2t_\omega(55)$. Indeed
$$pt_\omega-\theta=\int\frac{\lambda-\omega^2t_\omega}{\lambda^2+\omega^2}\,d\sigma(\lambda)\leq(1-p)\ell.$$
At $55$ T the left hand side is then positive or zero. Subtract the $2$ expressions as before. The required gap at $38$ MHz is only about $1.53\cdot10^{-6}$ per ps on the nominal time. Thus the frequency correction need not invalidate this particular bound.

\medskip
\noindent{\bf An exchange of partners.} Label $4$ oxygen molecules $1,2,3,4$. A close contact $(12)$ can give way to a contact $(13)$. What becomes of $2$? Consider the simplest exchange in which every molecule has one partner before and after the event,
$$(12)(34)\longrightarrow(13)(24).$$
Here and below the numbers label molecules, so this is a change of nearest neighbors in the liquid. No O-O bond within a molecule is broken. The preference for parallel alignment and the short range antiferromagnetic correlations in the liquid found by Oda and Pasquarello \cite{OP} motivate looking at new contacts of low spin. The calculation of Bartolomei et al.\ \cite{Bart} treats the singlet states of $4$ molecules in connection with dense solid oxygen. Here we only need an encounter of $2$ pairs. A bound tetramer in the liquid is not assumed.

Let $\xi_{ij}$ be the unit singlet of spins $i,j$ and put $a=\xi_{12}\xi_{34}$, $b=\xi_{13}\xi_{24}$. At an attempt draw the $2$ incoming pairs independently at equilibrium with singlet probabilities $p_1,p_2$. Require the first pair to be in its singlet. Count a success precisely when the initial test passes and both outgoing contacts are in singlets. This last condition is a hypothesis on the motion. Optical absorption tests just one pair.

\begin{thm}
Let the spin evolution during an encounter be generated by arbitrary time dependent isotropic exchanges and a common uniform Zeeman field. Suppose the exchange histories and encounter durations are sampled independently of the field and the incoming spins. Given that $(12)$ is a singlet, the probability of success is
$$q(B)=C p_2(B),\qquad C=E\big(|\langle Ua,b\rangle|^2\big),$$
where $U$ is the propagator with the Zeeman term omitted. In the sudden limit $C=1/9$. For a Poisson process of independent attempts with fixed mean spacing $\eta$, immediate redraw on success and $C>0$, the relaxation time is $\eta/(Cp_1p_2)$.
\end{thm}

\begin{proof}
Each exchange commutes with the total spin components. The final vector $b$ has total spin zero, so only total spin zero can contribute. In the subspace where $(12)$ is a singlet this leaves exactly the line spanned by $a$. Its conditional weight is $p_2$. Throughout the total spin zero space the common Zeeman term vanishes. This proves the formula for $q$.

In the basis of spin projections $1,0,-1$ the coefficients of a singlet are $(-1)^{1-m}/\sqrt3$ on $(m,-m)$. Contracting the $4$ indices gives $\langle a,b\rangle=3/9$. With $U=1$ the probability factor is therefore $1/9$. Finally the success probability per attempt is $p_1q$. Thinning the Poisson process gives the stated time.
\end{proof}

The second outgoing test makes a difference in the sudden limit. For a sudden switch with only $(13)$ required to be a singlet the reduced state on these $2$ spins is $(1_3/3)\otimes\rho_3$. Its singlet probability is $Tr(\rho_3)/9=1/9$ at every field, however strongly polarized molecule $3$ may be. With both conditions, the partner that was left behind carries information about the field.

Independence of the incoming pairs can be tested separately. For any incoming density matrix $\rho$, the initial selection replaces it by the unnormalized $P_{12}\rho P_{12}$, where $P_{12}$ projects $(12)$ onto its singlet. For each history the compression of the final test to this subspace is
$$P_{12}U^*P_b U P_{12}=|\langle Ua,b\rangle|^2P_a,$$
with $P_v$ the projection onto $v$. Thus the joint probability of success is $C\,Tr(\rho P_a)$ for independent histories. To compute the conditional probability divide by $Tr(\rho P_{12})$. Correlations between the incoming pairs replace $p_2$ by the probability of a second singlet given the first. This gives a precise quantity to measure in molecular simulations.

\medskip
\noindent{\bf A square of the optical area.} The coefficient $C$ depends on the dynamics. For example, take $U=\exp(-i\varphi\mathbf S_2\cdot\mathbf S_3)$ for an exchange pulse of dimensionless area $\varphi$. Interchanging $2,3$ sends $a$ to $b$, and the reduced density of $2,3$ in $a$ is $1_9/9$. The interchange has signs $+,-,+$ on spins $0,1,2$. Hence
$$\langle Ua,b\rangle=\frac{e^{2i\varphi}-3e^{i\varphi}+5e^{-i\varphi}}9.$$
Writing $v=\cos\varphi$ and squaring the modulus gives
$C=\frac{65-36v-60v^2+40v^3}{81}.$
On $[-1,1]$ its minimum is $1/81$ at $-1$ and its maximum is about $0.860$ at $(5-\sqrt{55})/10$, by differentiation. The same field dependence of $q$ can therefore accompany very different absolute probabilities.

One can also rule out a dependence on the polarization of a lone third molecule without assuming any particular exchange pulse. With $(12)$ in a singlet, compress a rotation invariant success operator on $3$ spins to the incoming space $\xi_{12}\otimes\mathbb C^3$. It acts there as a scalar by irreducibility. Even an arbitrarily polarized third spin gives the same success probability. With $2$ more molecules this space splits into $3$ spin sectors. The final double singlet accepts just the first sector.

For identical incoming pairs and normalized area $I=p/p(0)$ the result is
$$t=\theta Z^2,\qquad \theta=\eta/C,\qquad t(B)I(B)^2=t(0).$$
Here $t(0)$ denotes the extrapolated time. The same product law holds for independent draws from a common distribution of pair types if $C$ is common and the optics measures the same mean singlet probability. In that case the time involves the inverse square of the mean probability.

A more general result identifies when a power law can be exact. Take $n$ independent identical dimers with rotationally invariant zero field energy, each having partition function $Z$ with the singlet energy set to zero. Represent success at an attempt by an operator $0\leq D\leq1$ on all spins. Its mean in the incoming Gibbs state is the success probability.

\begin{thm}
Suppose $D\ne0$ is invariant under simultaneous rotations and independent of field. For independent Poisson attempts with fixed mean spacing and $I=Z(0)/Z(B)$, the product $tI^n$ is nonincreasing for positive field. Equality at $2$ distinct fields $0\leq B_1<B_2$ holds exactly when $D$ is supported on total spin zero. In that case $tI^n$ is constant.
\end{thm}

\begin{proof}
With $W$ the unnormalized zero field weight on all dimers, the rate times the attempt spacing is $Q(x)/Z^n$, where
$$Q(x)=Tr(W^{1/2}DW^{1/2}e^{xM})=\sum_{s=0}^{2n}c_s\sum_{m=-s}^s e^{mx},\qquad c_s\geq0.$$
Every inner sum with $s>0$ increases strictly. As $tI^n$ is proportional to $1/Q$, equality requires all those coefficients to vanish. Positivity and invertibility of $W$ on each spin space then give the support condition. The converse follows from the same formula.
\end{proof}

For instance with $2$ dimers in the sudden limit one can drop the initial singlet test and project directly onto $b$. With $u=\exp(2J/(k_BT))$, success now has probability
$$\frac{1+3u^2+5u^6}{9Z^2}.$$
Indeed the spin of $(12)$ in $b$ has probabilities $1/9,3/9,5/9$ and $(34)$ has the same spin in each component since the total is zero. This changes the absolute calibration. Thus even a perfect square law would not prove the initial selection rule.

\medskip
\noindent{\bf Predicting the optical areas from sound.} We can leave the optical observations out of the calibration. For each integer $n\geq1$ use the $2$ acoustic times at $55,90$ T to solve
$$\left(\frac{Z_{77}(90,J)}{Z_{77}(55,J)}\right)^n=\frac{52.89860}{26.74879},\qquad
\theta=\frac{26.74879}{Z_{77}(55,J)^n}\ {\rm ps}.$$
We keep the unrounded times in the calculations. The partition function ratio increases strictly with $J$, from $1$ to the ratio of the quintet characters, about $2.66$. Thus the solution exists and is unique. Using the same exchange at $79$ K gives the following normalized areas.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|rr|rrr|}
\hline
$n$ & $J/k_B$ in K & $\theta$ in ps & $I(55)$ & $I(90)$ & $I(140)$\\[2pt]
\hline
$1$ & $-15.55$ & $3.862$ & $.660$ & $.343$ & $.094$\\
$2$ & $-49.31$ & $4.866$ & $.831$ & $.596$ & $.265$\\
$3$ & $-67.38$ & $4.979$ & $.885$ & $.708$ & $.400$\\
$4$ & $-80.94$ & $5.174$ & $.913$ & $.772$ & $.497$\\[2pt]
\hline
\end{tabular}
\end{center}
Keeping the $-15$ K used in the one pair example would give a time ratio of $3.956$ for $n=2$. The increase in the magnitude of the fitted exchange is essential.

Here is the calculation for $n=2$. In the last column $q$ is conditional on the first pair being a singlet and uses sudden exchange. The measured areas are the $(0,1)$ readings from Figure 9(d) of Nomura et al.\ \cite{N}.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|rr|rrr|r|}
\hline
&\multicolumn{2}{c|}{$t_{77}$ in ps}&\multicolumn{3}{c|}{$I_{79}$}&\\
$B$ in T & inferred & model & $\uparrow$ & $\downarrow$ & model & $100q_{77}$\\[2pt]
\hline
$55$ & $26.75$ & $26.75$ & $.813$ & $.713$ & $.831$ & $4.74$\\
$60$ & $29.03$ & $28.82$ & $.806$ & $.701$ & $.802$ & $4.57$\\
$65$ & $30.94$ & $31.28$ & $.787$ & $.668$ & $.770$ & $4.38$\\
$70$ & $35.38$ & $34.20$ & $.761$ & $.627$ & $.737$ & $4.19$\\
$75$ & $38.99$ & $37.69$ & $.728$ & $.608$ & $.703$ & $3.99$\\
$80$ & $43.10$ & $41.86$ & $.698$ & $.571$ & $.668$ & $3.79$\\
$85$ & $48.13$ & $46.87$ & $.653$ & $.522$ & $.633$ & $3.58$\\
$90$ & $52.90$ & $52.90$ & $.608$ & $.493$ & $.596$ & $3.37$\\[2pt]
\hline
\end{tabular}
\end{center}
The conditional probability falls by about $29$ percent. The largest time difference is $1.30$ ps. The largest optical differences are $0.030$ on the increasing branch and $0.119$ on the decreasing branch, rounded up. For $(0,0)$ the corresponding numbers are $0.057$ and $0.208$. Thus the encouraging result on the increasing branch does not extend to all the readings.

Without any temperature transfer, the endpoint products $tI^2$ have ratios $1.106,0.945$ on $(0,1)$. The interval calculation for $tI^n$ uses $[l^{1/n},u^{1/n}]$ in place of each time interval $[l,u]$, by taking the positive $n$th root of the product. For fixed central times the least optical tolerances for $n=2$ are $0.032,0.016$ on $(0,1)$ and $0.039,0.043$ on $(0,0)$. These allow a separate constant for each trace. Even $n=3$ needs only $0.031,0.045$ on $(0,1)$. The normalization and the common exchange impose further constraints.

\medskip
\noindent{\bf Checks on the scales.} The optical trace extends considerably beyond the acoustic data. Using the nearest column and its $2$ neighbors at each field, now searching rows $195$-$273$, gives the following comparison for $(0,1)$. The predictions still use only the acoustic endpoints and $n=2$.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|l|l|r|}
\hline
$B$ in T & Blue rows & Areas & Model\\[2pt]
\hline
$100$ & $201$-$207$, $215$-$219$ & $.541,\ .444$ & $.524$\\
$110$ & $206$-$217$, $224$-$225$ & $.485,\ .388$ & $.453$\\
$120$ & $220$-$231$ & $.381$ & $.385$\\
$130$ & $225$-$237$ & $.340$ & $.322$\\
$140$ & $240$-$244$ & $.257$ & $.265$\\[2pt]
\hline
\end{tabular}
\end{center}
In the last $3$ rows we use one midpoint for the combined range. At $140$ T the magenta pixels occupy rows $254$-$258$, giving $0.153$. This difference between bands is much larger than the discrepancy $0.008$ for the blue pixels. The pulse reached $143$ T. We do not assign a further reading there. The proposed mechanism was chosen after seeing the shape of the data.

Is an exchange as large as $-49$ K in units of $k_B$ realistic? Hellmann \cite{Hell} gives the following minima for the interaction of $2$ oxygen molecules. The first $2$ are for the parallel rectangular geometry H, the last for the crossed geometry X.
\begin{center}
\begin{tabular}{|l|rrr|}
\hline
& Singlet & Triplet & Quintet\\[2pt]
\hline
Energy in K & $-363$ & $-263$ & $-204$\\
Separation in \AA & $2.96$ & $3.15$ & $3.27$\\[2pt]
\hline
\end{tabular}
\end{center}
There is a useful elementary observation about the first $2$ numbers. At $2.96$ \AA\ the vertical triplet minus singlet gap in the H geometry is at least $100$ K, while at $3.15$ \AA\ it is at most $100$ K, using the printed minima. Thus the continuous fitted curves attain this gap at a common separation. In the Heisenberg description $V_T-V_S=-2J$ this corresponds to $J/k_B=-50$ K. The minima themselves are at different distances. This argument gives an available scale, with the accuracy of the potentials. It does not determine the exchange averaged over a liquid encounter.

For sudden exchange the fitted spacing of attempts is $4.866/9=0.541$ ps. Within the single exchange pulse example, varying the pulse area gives possible spacings from $0.060$ to $4.18$ ps for the same $\theta$, since $\eta=C\theta$. Without the initial selection the sudden approximation gives $0.667$ ps. For comparison, inserting the spin diffusion estimate $0.55$ ps of Fernandez-Alonso et al.\ \cite{FA} and $J/k_B=-50$ K into the first model gives
$$t_{77}(55)=26.47\ {\rm ps},\qquad t_{77}(90)=51.79\ {\rm ps}.$$
The neutron estimate is at $65$ K and concerns a different correlation function. The agreement in absolute time rests on an unverified identification.

Finally, using the fitted $-49.31$ K for the whole liquid gives only $0.53$-$0.54$ of saturation at $120$ T and $55$-$57$ K. Nomura et al.\ \cite{N} report about $0.75$ in their magnetization measurements. A model using this strong exchange must explain why the optical and kinetic observations select particular contacts.

\medskip
\noindent{\bf Which power is possible?} One can test all integer powers at once, accounting for the difference of temperatures. We make the following choices to specify an error set. Use the $(0,1)$ band at $55,60,\ldots,90$ T and require one equilibrium curve for the $2$ sweeps. For each symbol allow the whole pixel range enlarged by $0.10$ in area in either direction. For the acoustic losses use $45\leq A_{55}\leq60$, $185\leq A_{90}\leq230$ and the dark pixel ranges at the $6$ intermediate fields. Allow $h$ to vary by $0.002$ on either side of each nominal value. These choices give a deterministic test.

\begin{thm}
For a line absent at zero field, with zero fast increment and a literal velocity drop, within these intervals the only possible integer $n\geq1$ in the model
$$I_{79}(B)=\frac{Z_{79}(0,J)}{Z_{79}(B,J)},\qquad t_{77}(B)=\theta Z_{77}(B,J)^n,\qquad
t_{77}=\frac{(A-11)(1-h)}{4\pi^2h}$$
is $n=2$. Here $t_{77}$ is in ps, $\theta>0$ and $J$ is the same at both temperatures.
\end{thm}

\begin{proof}
Write $j=J/k_B$ in K and abbreviate $R_{b,c}(j)=Z_{77}(b,J)/Z_{77}(c,J)$. For $b>c\geq0$ this is strictly increasing with $j$, by averaging the $3$ ordered character ratios. At $79$ K the same argument shows that $I_{79}(b)$ decreases with $j$.

The lower row number $179$ of the decreasing trace at $55$ T gives an upper area of $(276.5-179)/134+0.10<0.828$. At $j=-49$ the model gives more than $0.830$. At $80$ T the increasing trace requires more than $0.575$ and $j=-35.9$ gives less than $0.575$. Thus $-49<j<-35.9$.

From the losses and speeds, with $D(Y)=(423.5-Y)/1.246-11$, we have
$$\begin{aligned}
\frac{t_{85}}{t_{65}}&\geq\frac{D(214)}{D(321)}
\frac{.919\cdot .050}{.081\cdot .950}>1.3167,\\
\frac{t_{85}}{t_{60}}&\leq\frac{D(201)}{D(349)}
\frac{.923\cdot .047}{.077\cdot .953}<2.031.
\end{aligned}$$
Here subscripts on the times indicate field. But $R_{85,65}(-35.9)<1.316$ excludes $n=1$, and $R_{85,60}(-49)^3>2.084$ excludes every $n\geq3$. Replacing pixel row $321$ by $320$ reduces the lower ratio to about $1.302$ and removes this particular exclusion of $n=1$.

For existence take $j=-43$, $\theta=3.52$ ps and $n=2$. Keep all nominal velocities. In order of increasing field the required losses and predicted areas are
$$\begin{aligned}
A&=(52.94,62.73,77.23,93.47,115.19,142.26,176.28,216.71),\\
I&=(.806,.773,.738,.701,.664,.626,.588,.550).
\end{aligned}$$
The losses are inside even the original trace ranges with $185\leq A_{90}\leq230$, and the areas are within $0.10$ of both sets of midpoints. The program checks the inequalities by rational bounds, summing $e^x$ through degree $50$ for $0\leq x<10$ and bounding the tail by $x^{51}/(51!(1-x/52))$. For negative arguments we take reciprocals.
\end{proof}

One can see how much the integer assumption matters. Let $[l_b,u_b]$ be the time intervals. At any optically admissible $j$, the possible real powers $\nu>0$ satisfy exactly
$$\max_{b>c}\frac{\log(l_b/u_c)}{\log R_{b,c}(j)}
\leq \nu \leq
\min_{b>c}\frac{\log(u_b/l_c)}{\log R_{b,c}(j)}.$$
Indeed these are the pairwise intersection conditions for $[l_b,u_b]/Z_{77}(b,J)^\nu$. The bounds decrease with $j$ since the upper numerators are positive and some lower numerator is positive. Intersecting the optical inequalities gives approximately $[-48.3531,-35.9908]$ K. The power intervals at its ends are approximately $[1.331,2.849]$ and $[1.006,2.147]$. They overlap, so the full range runs from about $1.006$ to $2.849$. Using the optical midpoints enlarged by the same $0.10$ gives about $[1.076,2.612]$. The numerical endpoints come from scalar bisection. The strict integer exclusions use the separate rational checks above.

\medskip
\noindent{\bf Powers in the presence of a fast response.} Suppose for a moment that we knew the elastic contribution at $90$ T but had no information on its field dependence. Would that suffice for identifying the number of singlet factors? We give an inverse calculation which keeps the uncertainties in the delay and in the loss separate.

At the $8$ fields let $d_b^-,d_b^+$ be obtained from the endpoints of the intervals for $h$ by $h/(1-h)$ or $h$, according to the velocity or phase convention. Write $L_b,U_b$ for the lower and upper losses after subtracting $11$. In particular $L_{55}=34$, $U_{55}=49$, $L_{90}=174$, $U_{90}=219$. Use the full blue symbol ranges enlarged by $.10$ as in the integer test. Put
$$Z_b=Z_{77}(b,J),\quad j=J/k_B,\quad u_b=v_0 F_b,\quad x=\frac1{4\pi^2\theta},$$
where $t_b=\theta Z_b^n$ in ps. The law for the optical area still uses $79$ K.

\begin{thm}
Fix $j$ allowed by the optical measurements and a real $n>0$. Assume the increment is the sum of a real term and one positive line with time $t_b$. For any prescribed set of fast contributions $u_b\geq0$, there is a simultaneous fit exactly when there exists $x>0$ with
$$d_b^{-}-\frac{U_b}{Z_b^n}x\leq u_b\leq d_b^+-\frac{L_b}{Z_b^n}x$$
at every field. If the set is convex so is the set of solutions in $(x,u)$. With no upper or shape constraint on $u$ every power is possible.
\end{thm}

\begin{proof}
The equation for the delay is $d_b=u_b+x(A_b-11)/Z_b^n$. Intersection of the resulting interval with $[d_b^-,d_b^+]$ gives the inequalities. Conversely choose any points of intersection, recover $A_b$, and take a line of strength $(d_b-u_b)(1+\omega^2t_b^2)/v_0$ with time and frequency in consistent units. This strength is strictly positive. The convexity assertion follows by intersection with half spaces. Finally fix any interior readings and make $x$ small enough to leave $u_b>0$ at every field.
\end{proof}

For the density example $u_b=eE_b$, $E_b=[1-.028(b/90)^2]^{-5/2}-1$, set
$$a_i(e)=\frac{Z_i^n(d_i^{-}-eE_i)}{U_i},\qquad
b_i(e)=\frac{Z_i^n(d_i^+-eE_i)}{L_i}.$$
Both functions are positive for $0\leq e\leq1$ in the $2$ conventions. We have simply to test $a_i(e)\leq b_k(e)$ for all $i,k$. This is an interval calculation for $e$. When $i>k$ the ratio of these affine functions increases with $j$, and when $i<k$ it decreases. This observation allows some exact tests even with unknown exchange.

The conclusion concerns a power in a time law. A separate strength at each field was essential in the converse. Also, a positive added spectrum with the prescribed weighted mean gives the very same inequalities, even if it has no single relaxation time.

\medskip
\noindent{\bf Entry and exit of the powers.} Denote the optical endpoints in K by $j_-,j_+$. They are the unique solutions of
$$I_{79}(55,j_-)=\frac{276.5-179}{134}+.10,\qquad
I_{79}(80,j_+)=\frac{276.5-186}{134}-.10,$$
where the second argument stands for the exchange in K. The other optical inequalities are strict at these endpoints apart from the respective active constraint. Monotonicity then gives the whole interval. We obtain $j_-\simeq-48.353097$ and $j_+\simeq-35.990840$.

\begin{thm}
With the above reading intervals, a line absent at zero field and $u_b=eE_b$, the complete list of possible positive integers and their ranges of $e$ is as follows. An entry $(i,k)$ specifies the exact endpoint by $a_i(e)=b_k(e)$ at the stated exchange.
\begin{center}
\begin{tabular}{|l|c|c|c|c|}
\hline
Convention & $n$ & Range rounded & $(i,k)$ & Exchange\\[2pt]
\hline
Velocity & $2$ & $[0,1]$ & & \\
 & $3$ & $[.228050,1]$ & $(85,60)$ & $j_-$\\
 & $4$ & $[.834760,1]$ & $(85,60)$ & $j_-$\\[2pt]
\hline
Phase & $2$ & $[0,.927487]$ & $(55,90)$ & $j_+$\\
 & $3$ & $[.033328,1]$ & $(85,70)$ & $j_-$\\
 & $4$ & $[.694862,1]$ & $(85,60)$ & $j_-$\\
 & $5$ & $[.901177,1]$ & $(85,60)$ & $j_-$\\
 & $6$ & $[.999489,1]$ & $(85,60)$ & $j_-$\\[2pt]
\hline
\end{tabular}
\end{center}
All endpoints are included. At $e=0$ only the square is possible also in the phase convention. One exchange and one time scale suffice for the $8$ fields at each admissible choice of $n,e$.
\end{thm}

\begin{proof}
For $n=1$ the inequality for $(65,85)$ fails at $j_+$ for both $e=0,1$. For $n=5$ in velocity and $n=7$ in phase the inequality for $(85,60)$ fails at $j_-$ at both ends. Affinity of the differences and monotonicity in $j$ give the exclusions. Larger powers only increase the last ratio. For each crossing in the table the indicated pair fails on the excluded side even at its most favorable exchange.

Here are the finite checks for sufficiency. At a crossing all other inequalities are strict. For the velocity square use $j=-42$ at both ends. For the phase square use $j_+$ also at $0$. For every other row use $j_-$ also at $1$, with one exception. For the phase cube use $j_-$ up to $.8$ and $-42$ from $.8$ to $1$, testing both exchanges at $.8$. Affinity fills every interval.

For reproducibility, bisect $[-49,-35.9]$ for the $2$ optical equations $39$ times. Enclose $Z$ by its values at the ends of each bracket, using the exponential bounds above. For $r=r_b$ take the integer part of $\sqrt{10^{50}/r^5}$ and the next integer, divide by $10^{25}$ and subtract one. For each crossing divide the constant difference by the opposite slope difference, then check all other pairs by substitution. The rational checks are in {\tt powers.py}.
\end{proof}

\medskip
\noindent{\bf A line already present at zero field.} So far the line has been absent at zero field. What if its time follows the same power law down to zero field and it already supplies part of the $11$ units there? Keep the remaining background fixed, and still allow the strength of the line to vary from field to field.

\begin{prop}
Allow the loss $r$ of the line at zero field to vary in $[0,11]$. For $u_b=eE_b$ the table of powers changes in precisely $3$ places. The new intervals are closed, with endpoints rounded as follows.
\begin{center}
\begin{tabular}{|l|c|c|c|c|c|}
\hline
Convention & $n$ & Range of $e$ & $(i,k)$ & Exchange & $r$ at new end\\[2pt]
\hline
Velocity & $3$ & $[.126466,1]$ & $(85,70)$ & $j_-$ & $11$\\
Phase & $2$ & $[0,.956829]$ & $(55,90)$ & $j_+$ & $11$\\
Phase & $3$ & $[0,1]$ & $(85,70)$ & $j_-$ & $5.940519$\\[2pt]
\hline
\end{tabular}
\end{center}
In the last row the indicated loss is the minimum needed at $e=0$.
\end{prop}

\begin{proof}
Put $z_b=(Z_b/Z_0)^n$, $s=4\pi^2\theta Z_0^n$ and $D_b^\pm=d_b^\pm-eE_b$. The line supplies a dimensionless delay $r/s$ at zero field. At field $b$ its delay is $r/s+d_b-eE_b$ and its loss is $s z_b$ times this delay. Subtracting $r$ from the loss gives the exact conditions
$$s z_b D_b^-+(z_b-1)r\leq U_b,\qquad
s z_b D_b^++(z_b-1)r\geq L_b.$$
At fixed exchange these constraints are linear in $1/s,r/s,e$ after division by $s$. We require $s>0$ and can leave positive slowness for the background by taking $r/s<1$. A single line can supply any remaining positive loss and delay at one frequency, and a real background suffices for zero remaining loss.

For any pair $i,k$ the ratio $U_i/L_k$ must be at least the smaller of
$$\frac{z_iD_i^-}{z_kD_k^+},\qquad N=\frac{z_i-1}{z_k-1}.$$
When $i>k$, $N$ increases with $j$ and $n$. Indeed it is the product of $(Z_i-Z_0)/(Z_k-Z_0)$ and the average of $(Z_i/Z_k)^m$ with weights $(Z_k/Z_0)^m$, $0\leq m<n$. The first factor increases by the character formula, and the average increases since its entries increase with $j$ and the weights shift towards larger $m$. For $i<k$ the inequalities reverse.

For $(65,85)$ with $n=1$ the minimum of $N$ is above $.4967$, and for $(85,60)$ with $n\geq4$ it is above $3.8186$. Both exceed the corresponding $U_i/L_k$. Thus every exclusion for these powers persists.

For the $3$ rows displayed here the necessary comparison takes the form
$$\frac{D_i^-}{D_k^+}\leq H_r(j),\qquad
H_r(j)=\frac{(U_i+r)/z_i-r}{(L_k+r)/z_k-r}.$$
Write $c$ for the last column. At the indicated exchange the exact new endpoint is defined by equality with $r=11$ in the first $2$ rows, and the exact $c$ by equality with $e=0$ in the last. We maximize the right side for $0\leq r\leq c$. Both numerator and denominator are positive. As the quotient is fractional linear in $r$, it suffices to use $0,c$.

Both $H_0,H_c$ are maximized at the stated exchange. For $H_0$ this follows from the partition ratios. We give details of the rational check for $H_c$. Write $a=\exp(2j/77)$, $p_b,q_b$ for the spin $1,2$ characters and
$$m_b=\frac{ap_b+3a^3q_b}{Z_b},\qquad g_b=m_b-m_0.$$
The logarithmic derivative of $z_b$ in $a$ is $ng_b$. For the cube we have
$$g_i\left(1-\frac{c z_k}{L_k+c}\right)>
g_k\left(1-\frac{c z_i}{U_i+c}\right)>0.$$
For the square the $2$ positive quantities are in reverse order. Thus $H_c$ decreases for the cube and increases for the square. To verify the signs use consecutive intervals of length $.001$ from $.280$ to $.394$ for $a$. Bound each $z_b$ and $m_b$ by its values at the ends. For $m_b$ monotonicity follows by differentiating the mean of the exponents $0,1,3$ with respect to $\log a$, giving their variance.

At the stated exchange $N<U_i/L_k$ in all $3$ rows, so $H_r$ increases strictly with $r$. The left side of the comparison decreases with $e$ for the velocity cube and increases for the phase square. This proves necessity, including minimality in the last row.

For attainment set $s=(U_i-c(z_i-1))/(z_iD_i^-)$ at each new endpoint. Direct substitution with the same rational enclosures gives $c/s<.027$ and all remaining inequalities strict. The checks are in {\tt baseline.py}. Interpolate in $1/s,r/s,e$ to the old endpoint with $r=0$ at the same exchange. This fills the new intervals.
\end{proof}

\medskip
\noindent{\bf Which power fits best?} Return to a line absent at zero field. Under the velocity convention with $e=1$ all $3$ powers can be realized even at $j=-42$. Indeed we obtain the following common intervals for $\theta$ in ps by taking the extreme bounds for $x$ and inverting. The endpoints are rounded.
\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
$n$ & Lower & Upper & Example\\[2pt]
\hline
$2$ & $11.922$ & $12.687$ & $12.3$\\
$3$ & $3.130$ & $4.119$ & $3.6$\\
$4$ & $1.023$ & $1.072$ & $1.05$\\[2pt]
\hline
\end{tabular}
\end{center}
For the phase convention at $e=1$ use the same $j$ and $\theta=4.9,1.4,.42$ ps respectively for $n=3,4,5$. The sixth power works at $j=-48.35$ with $\theta=.3467$ ps.

The central values give a different comparison. For $8$ specified times let $r_b'=t_b/Z_b^n$. The smallest factor allowing the predicted times to differ from these times in either direction is
$$\left(\frac{\max r_b'}{\min r_b'}\right)^{1/2},\qquad
\theta=\left(\max r_b'\min r_b'\right)^{1/2}.$$
This follows by balancing the $2$ extreme ratios. The best integer for the central readings can be found exactly, without a grid of exchange energies.

\begin{prop}
Use the $8$ central acoustic readings, the full density estimate and both blue optical midpoints at each field within $.10$. The integer power minimizing the largest multiplicative error on the times is unique in each convention. The optimum values are as follows, rounded.
\begin{center}
\begin{tabular}{|l|c|c|c|c|c|}
\hline
Convention & $n$ & $j$ in K & Factor & Maxima of $r_b'$ & Minimum\\[2pt]
\hline
Velocity & $3$ & $-41.725669$ & $1.029463$ & $60,70$ & $65$\\
Phase & $4$ & $-42.371960$ & $1.038966$ & $60,90$ & $80$\\[2pt]
\hline
\end{tabular}
\end{center}
Every other positive integer requires a factor above $1.15$ in the corresponding convention.
\end{prop}

\begin{proof}
The optical interval now has endpoints about $-44.591277$ and $-39.015709$ K, from the decreasing sweep at $55$ T and the increasing sweep at $80$ T. For $b>c$ the ratio $r_b'/r_c'$ decreases strictly with $j$ and with $n$. Thus the $2$ ratios of the indicated maxima to the minimum move in opposite directions with $j$. Their larger value is least where they cross. At this exchange all the other values lie strictly between the stated extremes. This proves optimality and uniqueness at fixed power.

For smaller powers use $r_{90}'/r_{55}'$ at the upper optical endpoint. Even for the preceding integers $2,3$ these ratios exceed $1.447,1.413$ respectively. For larger powers use $r_{60}'/r_{90}'$ for velocity and $r_{60}'/r_{85}'$ for phase at the lower endpoint. Already at $4,5$ respectively the ratios exceed $1.358,1.336$. Each of the $4$ bounds exceeds $1.15^2$.

For the numerical checks bisect the optical constraints as before. At the $2$ tabulated exchanges take brackets of radius $.0000005$ K. The difference of the indicated maxima changes sign at the ends, and the ordering of the remaining values follows by enclosing each $Z_b$ between its endpoint values. The checks are included in {\tt powers.py}.
\end{proof}

A cube can therefore improve substantially on a square for central velocity readings while both pass the original interval test. For phase it is the fourth power which gives the best fit.

One source of the difference is the denominator of the time. At $90$ T a change of $.002$ in $h$ can move $d$ by about $.0024$. This is less than $3$ percent of the full delay but more than $12$ percent of what remains after the density correction. A uniform relative tolerance on times would change the experiment being modeled.

For a tighter test keep $e=1$, take the visible loss interval also at $55$ T and use the blue midpoints within $.10$. The lists become $2,3,4$ for velocity and $3,4,5$ for phase. For the velocity square use $j=-39.2$, $\theta=9.85$ ps and for the phase cube use $j=-42$, $\theta=4.674$ ps. Keep the examples at $-42$ for the other powers. The phase sixth power is excluded because the midpoint at $55$ T gives $j>-45$ and the comparison $(85,60)$ fails already at $-45$.

The optical probe sees one pair. Even if the cube were selected, $3$ independent singlet tests would be only one explanation. A field dependent probability of success conditional on an optical singlet also changes the power inferred from sound.

\medskip
\noindent{\bf The least fast fraction for each power.} The coefficient $e$ multiplies the same curve at every field. We now ask what size of correction is indispensable if its shape is completely unknown. Keep the same reading intervals and impose only
$$0\leq u_i\leq f d_i,\qquad 0\leq f<1.$$
Here $d_i$ is the actual reading chosen in its interval. Thus $f$ limits the fraction of the delay at every field. The minimum over all admissible exchanges can be found exactly. Write $a_i=a_i(0)$ and $b_i=b_i(0)$.

\begin{thm}
The smallest possible cap $f$ for each positive integer power is given by the following table. For each nonzero entry the exact answer is $1-b_k/a_i$ with the indices and exchange shown. The last row gives the indices for every $n\geq7$, with the numerical values for $n=7$.
\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
$n$ & $(i,k)$ & Exchange & Velocity & Phase\\[2pt]
\hline
$1$ & $(65,85)$ & $j_+$ & $.001532$ & $.034114$\\
$2$ & & $-42$ & $0$ & $0$\\
$3$ & $(85,60)$ & $j_-$ & $.036791$ & $.005484$\\
$4$ & $(90,60)$ & $j_-$ & $.293419$ & $.265680$\\
$5$ & $(90,60)$ & $j_-$ & $.481972$ & $.461635$\\
$6$ & $(90,60)$ & $j_-$ & $.620210$ & $.605300$\\
$7$ and above & $(90,55)$ & $j_-$ & $.727990$ & $.715829$\\[2pt]
\hline
\end{tabular}
\end{center}
The minimum is attained, allowing a separate fast increment and a separate line strength at every field.
\end{thm}

\begin{proof}
The possible residual delays fill $[(1-f)d_i^-,d_i^+]$. Indeed the endpoints are attainable and the choices of the reading and the fraction form a connected rectangle. Thus at fixed $j$ the condition is
$$(1-f)\max_i a_i\leq\min_k b_k.$$
At the exchanges in the table the indicated fields give the maximum and minimum respectively, by substitution using the same rational enclosures. For $n=2$ the intervals already overlap at $f=0$. For $n\geq7$ each further power strengthens the maximizing comparison at the largest field and the minimizing comparison at the smallest.

Finally the ratio $a_i/b_k$ for this fixed pair of fields is minimized at the indicated optical endpoint by monotonicity of the partition ratios. No other exchange can improve even this one constraint. Taking $x=\min_k b_k$ at the indicated exchange proves attainment.
\end{proof}

This quantifies the fragility of the first power test. A correction of at most $.16$ percent of each delay already suffices for the velocity data if its shape is free. The first power is excluded for every multiple of the proposed expansion curve between zero and the full estimate. For the cube even the optimal free correction requires about $3.68$ percent, and the required fractions increase rapidly for higher powers.

\medskip
\noindent{\bf What depends on the shape of the elastic response?} Let us dispense with the common multiplier $e$. Put $u_0=0$ and allow the local slope of $\log(1+u)$ in $-\log r$ to range from $0$ to $5/2$. This gives the restrictions
$$1+u_c\leq1+u_b\leq (r_c/r_b)^{5/2}(1+u_c),\qquad c<b.$$
It suffices to use consecutive fields including zero. Conversely any such values can be interpolated linearly in the logarithmic coordinates. The inequalities in $u$ are linear, so they can be imposed directly in the inverse calculation.

\begin{thm}
With this slope restriction and the wider intervals the possible positive integers are precisely $1,2,3,4$ under the velocity convention and $1,2,\ldots,6$ under the phase convention. If we also require $u_b/b^2$ to be increasing in the weak sense for $b>0$, precisely the first power disappears from both lists.
\end{thm}

\begin{proof}
For $c=60,b=85$ put $p=(r_c/r_b)^{5/2}$. With $a=u_c$ the time ratio is bounded by
$$\frac{t_b}{t_c}\leq\frac{U_b}{L_c}
\frac{d_c^+-a}{1+d_b^{-}-p(1+a)},\qquad 0\leq a\leq E_c.$$
Indeed $u_b\leq p(1+a)-1\leq E_b<d_b^-$. A quotient of affine functions with positive denominator takes its maximum at an endpoint. This gives bounds below $3.323$ and $4.452$ respectively. But even at $j=-49$ the fifth and seventh powers of $Z_b/Z_c$ exceed $3.402$ and $5.551$.

The profiles $u=eE$ satisfy the slope restriction since the logarithmic slope is $(5/2)e(1+E)/(1+eE)$. Moreover $E$ is convex as a function of $B^2$ and vanishes at zero. Thus $u_b/b^2$ increases in the weak sense. The previous examples realize every power from $2$ up to the stated limits.

For $n=1$ take $u_b=.01$ throughout the measured range and join to zero using logarithmic interpolation. This is possible since $.01<E_{55}$. With $j=-42$ the common intervals for $\theta$ contain $13.6$ and $14.7$ ps respectively, by direct substitution. On the other hand, with the additional restriction we have
$$u_{85}\geq(85/65)^2u_{65},\qquad
(85/65)^2>d_{85}^+/d_{65}^-.$$
Hence $(d_{65}^{-}-u_{65})/(d_{85}^+-u_{85})$ is at least $d_{65}^-/d_{85}^+$. The lower bound on $t_{85}/t_{65}$ excluding the first power at zero correction therefore persists. In the phase convention this lower bound is even larger.
\end{proof}

All these tests use the printed graph intervals. The last exclusion inherits the sensitivity to one pixel in the uncorrected comparison. The plateau example makes a different point. An increasing elastic delay with a bounded slope can restore the first power, even though no multiple of the proposed density profile does so.

\newpage
\noindent{\bf Fitting the acoustic strength.} Return to zero elastic increment and the velocity convention. If $h$ can move by $0.003$ instead, $n=1$ works already with $J/k_B=-41$ K and $\theta=11.24$ ps. Indeed, divide each allowed time interval by its $Z_{77}$. Their intersection is approximately $[11.2231,11.2691]$ ps. This uses the wider range at $55$ T.

With the dark pixel range also at $55$ T and $.10$ about each blue midpoint, the least tolerance $e$ on $h$ for $n=1$ lies between $.00476274$ and $.00476275$. Indeed the largest allowed $j$ is fixed by the lower limit on the increasing branch at $80$ T. It lies between $-39.01570909$ and $-39.01570908$ K. At this $j$ solve
$$l_{85}(e)/Z_{77}(85,J)=u_{55}(e)/Z_{77}(55,J)$$
using the time bounds at tolerance $e$. A smaller $e$ is impossible since $Z_{85}/Z_{55}$ increases with $j$. Conversely the common value lies between $10.2562$ and $10.2563$ ps and satisfies all other bounds strictly. The rational exponential estimates at the endpoints of both brackets certify the sign changes and the strict inequalities. This time test still leaves the strength free at each field.

Consider therefore a test of the amplitude as well. If the only change in the magnetic sign model is to replace $t=\theta Z$ by $t=\theta Z^2$ and use the new exchange $-49.31$ K everywhere, the strength is still proportional to $m^2$. Calibrating at $55$ T gives a velocity drop of $11.50$ percent and $A=282.4$ at $90$ T. This misses both measurements.

Here is a modification with a statistical interpretation. Suppose a local magnetic sign is present only on a fraction $p$ of the configurations. For instance, let a further pair mark a configuration by being in a singlet and give the marked configurations $2$ equally likely signs. The sign belongs to the environment. It has no direct Zeeman energy. For a variable $q$ with probabilities
$$P(q=1)=P(q=-1)=p/2,\qquad P(q=0)=1-p$$
the variance of $cqm$ is $c^2pm^2$. As before, take $m$ from independent fast spins and reset $q$ from its equilibrium law on a successful attempt. The slow susceptibility is proportional to $pm^2$. Both the marking and its use of the same exchange are extra assumptions.

In the slowness model this gives
$$\Delta z=\frac{\Lambda m^2/Z}{1-i\omega t},\qquad t=\theta Z^2,\qquad
\frac{|\Delta z|^2}{Re(\Delta z)}\sqrt{t}=\frac{\Lambda\sqrt{\theta}}{16}
\left(\frac{d\log t}{dx}\right)^2,$$
since $d\log Z/dx=2m$. Use $J/k_B=-48$ K, $\theta=4.59$ ps, and calibrate the mass at $55$ T, giving $\Lambda=0.00228201$ s/m. At $38$ MHz the results are
\begin{center}
\setlength{\extrarowheight}{1pt}
\begin{tabular}{|r|rrrrrrrr|}
\hline
$B$ in T & $55$ & $60$ & $65$ & $70$ & $75$ & $80$ & $85$ & $90$\\[2pt]
\hline
$100h$ & $4.00$ & $4.64$ & $5.30$ & $5.96$ & $6.60$ & $7.22$ & $7.80$ & $8.33$\\
$A$ & $54.78$ & $66.27$ & $80.11$ & $96.75$ & $116.74$ & $140.72$ & $169.46$ & $203.91$\\
$I_{79}$ & $.826$ & $.796$ & $.764$ & $.730$ & $.695$ & $.660$ & $.624$ & $.587$\\[2pt]
\hline
\end{tabular}
\end{center}
To reproduce both acoustic rows let $M=\Lambda m^2/Z$ and form $d=1000M/(1+\omega^2t^2)$ with $M$ in s/m and $\omega=2\pi\cdot38\cdot10^{-6}$ per ps. Then
$h=\frac{d}{1+d},\qquad A=11+4\pi^2td.$
This eliminates the measured speed from the calculation of the loss except through the calibration. The estimated mass uses the reference subtraction in slowness. A change of this background affects the inference of both $M$ and $t$.

These parameters were selected using the data. All losses are in the trace intervals, with the $90$ T range as before. The largest error in $100h$ is below $0.167$. For the $2$ blue sweeps the largest distance from the optical pixel intervals is $0.099$, rounded up. From their midpoints it is $0.114$. Thus the choice to include the visible extent of the symbols matters.

Extrapolation reveals $2$ discrepancies. At $45$ T we get $A=37.4$, above the dark trace at $26.9$-$31.7$. At $138$ T the velocity drop is only $9.61$ percent. The mechanism accounts for the scale over a restricted range of fields. Its strength assumption is especially open to question.

\newpage
\noindent{\bf A change in the neighboring exchange.} There is a second way to obtain a field dependent conditional rate with $4$ molecules. Suppose the displacement of the tagged pair forces its neighbors into a more nearly parallel configuration. This can increase their antiferromagnetic coupling. A field favors the higher spin states of the neighbors. These are precisely the states for which the displacement will then be difficult.

Write $J_o$ for the exchange of the optically observed pair, $J_r$ for the exchange of a second pair at rest and $J_d$ for that of the second pair at the dividing surface. Assume independence at rest. The first pair must be in a singlet and the second keeps its spin $s$ and projection during the displacement. Relative to the barrier with $s=0$, the extra energy at the barrier is
$$(J_r-J_d)s(s+1).$$
Indeed the exchange energy measured from the singlet is $-Js(s+1)$ and the $2$ Zeeman energies cancel for a fixed projection. The common singlet barrier, including the spin independent energy change, is included in a time $\theta$.

\begin{prop}
Suppose conditional on the tagged singlet that the respective rates in the spin sectors of the second pair are $\theta^{-1}\exp((J_d-J_r)s(s+1)/(k_BT))$. In the fast equilibrium limit,
$$k(B)=\frac{Z_T(B,J_d)}{\theta Z_T(B,J_r)},\qquad
t(B)=\theta\frac{Z_T(B,J_o)Z_T(B,J_r)}{Z_T(B,J_d)}.$$
The product $tI$ increases strictly with field if $J_d<J_r$, is constant for equality and decreases strictly if $J_d>J_r$, when the optics measures the first pair at the same temperature.
\end{prop}

\begin{proof}
Multiply each rate by the resting weight $\exp(J_rs(s+1)/(k_BT)+mx)$, sum over $s,m$ and divide by $Z_T(B,J_r)$. This gives the conditional rate. The absolute rate includes the additional factor $1/Z_T(B,J_o)$. For the last claim take $2$ fields and use strict increase of their partition function ratio with the exchange.
\end{proof}

All microscopic rates in this calculation are field independent. Only the proportions of the $3$ incident spin states change. At $J_d=J_o$ there is an exact cancellation, and $t=\theta Z_T(B,J_r)$ contains no information about the exchange of the optically selected pair. In the other direction, holding $J_r=J_o$ and sending $J_d$ to $-\infty$ at fixed $\theta$ gives the square law.

This convergence to the square law is not uniform in field. For fixed finite exchanges at positive temperature the term with $s=m=2$ eventually dominates each partition function. For optics at the same temperature this gives
$$\lim_{B\to\infty}\frac{t(B)I(B)}{t(0)I(0)}
=\frac{Z_T(0,J_d)}{Z_T(0,J_r)}\exp\left(\frac{6(J_r-J_d)}{k_BT}\right).$$
Thus $tI^2$ tends to zero as $B\to\infty$ for every finite barrier exchange, since $I$ tends to zero. Taking $J_d\to-\infty$ first with $J_r=J_o$ gives $tI^2=\theta Z_T(0,J_o)^2$ at every field.

For a scale check, Wormer and van der Avoird \cite{WA} give $J/k_B=3.42,-14.5$ K for the X and H orientations at $6$ Bohr radii in the larger basis of their Table II. These use the convention $-2J\mathbf S_1\cdot\mathbf S_2$. With X at rest and H at the barrier, at $77$ K
$$\frac{k(55)}{k(90)}=\frac{2.32165}{1.99911}\simeq1.161.$$
With $2$ independent neighboring pairs making this change the factors multiply, giving $1.349$. Their smaller basis gives $1.152$ and $1.326$. These are examples of magnetic contributions to a barrier. The calculation does not establish that these geometries occur on a path of rearrangement in the liquid.

\newpage
\noindent{\bf Distinguishing the mechanisms.} We give a second simultaneous fit. For one neighboring pair take
$$J_o/k_B=-41\ {\rm K},\qquad J_r=0,\qquad J_d/k_B=-28\ {\rm K},\qquad
\theta=2.46\ {\rm ps}.$$
Here $0$ represents a weakly coupled geometry. The compact configuration at the barrier needs a singlet to triplet gap of $56$ K. In the conditional rate the triplet and quintet are penalized by factors $e^{-56/77}$ and $e^{-168/77}$. Averaging gives $k(55)=0.1062$ and $k(90)=0.0809$ in inverse ps. Only the population of the tagged singlet remains to be included.

For the strength use the magnetic sign with the mean polarization of equal numbers of fast pairs of the $2$ resting types. Thus
$$M=\Lambda\left(\frac{m(B,J_o)+m(B,J_r)}{2}\right)^2,\qquad
\Lambda=0.0002572\ {\rm s/m}.$$
This assumes that the optical measurement selects the more strongly coupled contacts while the pressure coupling samples both. Use $\Delta z=M/(1-i\omega t)$ at $38$ MHz, the reference speed $1000$ m/s and $A_0=11$. We get
\begin{center}
\setlength{\extrarowheight}{1pt}
\begin{tabular}{|r|rrrrrrrr|}
\hline
$B$ in T & $55$ & $60$ & $65$ & $70$ & $75$ & $80$ & $85$ & $90$\\[2pt]
\hline
$100h$ & $4.01$ & $4.62$ & $5.25$ & $5.87$ & $6.51$ & $7.14$ & $7.77$ & $8.39$\\
$A$ & $54.94$ & $66.40$ & $80.16$ & $96.66$ & $116.42$ & $140.05$ & $168.28$ & $201.99$\\
$I_{79}$ & $.797$ & $.763$ & $.727$ & $.689$ & $.651$ & $.612$ & $.573$ & $.534$\\[2pt]
\hline
\end{tabular}
\end{center}
Both acoustic quantities are computed from the model. The losses fall within the trace intervals including the range at $90$ T. The largest differences in $100h$ and in the $2$ blue optical traces are below $0.130$ and $0.086$, using the optical midpoints. The constants were chosen for agreement in this range. We again miss the $45$ T trace and the large velocity drop at $138$ T, predicting $A=37.6$ and a drop of $13.67$ percent respectively.

How could one separate these fits? At $77$ K the $2$ times are close between $55$ and $90$ T. Above $100$ T the difference grows. In ps the extrapolations give
\begin{center}
\begin{tabular}{|l|rrrrr|}
\hline
$B$ in T & $100$ & $110$ & $120$ & $130$ & $140$\\[2pt]
\hline
Exchange of partners & $70.7$ & $96.3$ & $135.8$ & $197.9$ & $298.2$\\
Change of exchange & $66.5$ & $84.8$ & $109.4$ & $142.6$ & $187.6$\\[2pt]
\hline
\end{tabular}
\end{center}
For times $a>b$ the intervals of relative radius $\delta$ are disjoint precisely when $a(1-\delta)>b(1+\delta)$, or $\delta<(a-b)/(a+b)$. The table gives thresholds of about $3.1$ percent at $100$ T and $22.8$ percent at $140$ T. This compares the $2$ fixed extrapolations. It does not allow the parameters to be fitted again.

An alternative uses only $55$ and $90$ T. At $85$ K the predicted ratios of $tI$ are $1.372$ and $1.248$ respectively with the exchanges held fixed. Neither comparison requires knowing the strength if a single excess line can be isolated. In a simulation one can record encounters starting with a singlet, classify the other pair by its spin and count changes of partners. For an exchange of partners with initial selection there can be no success in sectors $s=1,2$. For the change in neighboring exchange, the rates relative to $s=0$ in these sectors are about $0.483$ and $0.113$ at $77$ K. Time spent in each sector is needed to interpret the counts.

For the dynamical hypothesis the corresponding pulse test uses both phase and amplitude. For the unwrapped propagation phase the inferred time is $t_*=-\log P_B/[\omega(\phi_B-\phi_0)]$. With unchanged background on a common thermodynamic path the single line one pair model predicts a constant after multiplication by the normalized optical area. Requiring both new singlets in an exchange of partners predicts a constant after multiplication by its square.

\newpage
\section{Quantum dynamics of four molecules}

Does a singlet split into singlets? There are $3$ independent ways to make a singlet out of $4$ spins of size $1$. In the pairing $(13)(24)$ we can couple $2$ singlets, $2$ triplets or $2$ quintets to spin zero. Indeed spins $u,v$ give each spin from $|u-v|$ to $u+v$ once. Thus total spin conservation leaves a question about the state in a space of dimension $3$.

Here the singlet describes the coupling of the spins of molecules in their usual electronic ground states. In particular a pair consists of $2$ molecules, and a group of $4$ molecules contains $8$ oxygen atoms. The transient O$_4$ units discussed for the liquid by Oda and Pasquarello \cite{OP} are individual pairs. The optical process of Nomura et al.\ \cite{N} also probes $2$ molecules. Neither observation resolves the spin of a second outgoing contact.

This distinction occurs already in the oxygen tetramer. See Bartolomei et al.\ \cite{Bart} for the multiplicities. Gamboa-Su\'arez et al.\ \cite{Gamboa} compare the minima for all $5$ total spins in a pairwise additive calculation. They find a singlet ground state with a triplet and a quintet very close in energy. A minimum for each spin, with geometry allowed to change, tells us little about the probability of following one spin surface during a change of partners.

Consider the square used in the study of solid oxygen, as in Gomonay and Loktev \cite{GL} and Crespo et al.\ \cite{Crespo}. For spin $1/2$ the manipulation of valence bonds on a plaquette was realized by Nascimb\`ene et al.\ \cite{Nasc}. We use the square geometry without importing the exchange constants of the compressed solid. In cyclic order $1,2,4,3$ set
$$\mathcal A=\mathbf S_1\cdot\mathbf S_2+\mathbf S_3\cdot\mathbf S_4,\qquad
\mathcal D=\mathbf S_1\cdot\mathbf S_3+\mathbf S_2\cdot\mathbf S_4.$$
The edges of the square are precisely the old and new contacts. We give spin energies divided by $k_B$, with $\gamma=g\mu_B/k_B$ and $M_z$ the total spin projection.

\begin{prop}
At zero field the square $K(\mathcal A+\mathcal D)-\gamma BM_z$, $K>0$, has a unique ground state $\Omega$ of spin zero, with energy $-6K$. In this state the probabilities of finding outgoing spins $00,11,22$ are respectively
$$\frac59,\qquad\frac5{12},\qquad\frac1{36}.$$
The same distribution holds for the incoming pairing.
\end{prop}

\begin{proof}
With diagonal spins $\mathbf L=\mathbf S_1+\mathbf S_4$, $\mathbf R=\mathbf S_2+\mathbf S_3$, the edge sum is $\mathbf L\cdot\mathbf R$. At spins $l,r$ and total spin $s$ its eigenvalue is
$$d_{lrs}=\frac{s(s+1)-l(l+1)-r(r+1)}2.$$
Only $l=r=2$, $s=0$ gives $-6$. In $b=\xi_{13}\xi_{24}$ the density of $(14)$ is $1_9/9$, giving spin $2$ with probability $5/9$. Since $b$ has total spin zero, this is $|\langle b,\Omega\rangle|^2$. By symmetry $\mathcal D$ has mean $-3$ in $\Omega$. Its values $-4,-2,2$ give the other $2$ probabilities.
\end{proof}

For example, select the incoming singlet $(12)$ and then project onto $\Omega$. The success probability for independent identical thermal pairs is $5/(9Z^2)$, by the incoming version of the calculation. The square law holds exactly. If we separate the molecules suddenly, only $5/9$ of these successes have both outgoing pairs in singlets. Selecting instead the total singlet made from $2$ outgoing triplets gives $1/(3Z^2)$ and no outgoing double singlets at all.

\medskip
\noindent{\bf Selection by the spins of the new contacts.} Suppose we can test the spin of each new pair but have no access to the way the $2$ spins are coupled. Continue to require a singlet on $(12)$. In a sudden exchange the spin state is unchanged when we switch from the old to the new contacts. Write $W_s(u,v)$ for the probability of spins $u,v$ on $(13),(24)$ given spin $s$ on $(34)$. It is independent of the incident projection by rotational invariance and irreducibility on the incident spin $s$.

\begin{lem}
The probabilities are given by the following table of $180W_s(u,v)$. Each entry is for one ordered pair and $W_s(v,u)=W_s(u,v)$.
\begin{center}
\begin{tabular}{|c|rrrrrr|}
\hline
$s$ & $00$ & $01$ & $02$ & $11$ & $12$ & $22$\\[2pt]
\hline
$0$ & $20$ & $0$ & $0$ & $60$ & $0$ & $100$\\
$1$ & $0$ & $20$ & $0$ & $15$ & $25$ & $75$\\
$2$ & $0$ & $0$ & $20$ & $15$ & $45$ & $35$\\[2pt]
\hline
\end{tabular}
\end{center}
\end{lem}

\begin{proof}
In the vector representation on $\mathbb C^3$ let $X$ interchange tensor factors, $\delta=\sum_i e_i\otimes e_i$. The scalar, antisymmetric and symmetric traceless projections are
$$P_0=\delta\delta^*/3,\qquad P_1=(1-X)/2,\qquad P_2=(1+X)/2-P_0.$$
Average over incident projections. With the sites indicated in parentheses,
$$(2s+1)W_s(u,v)=Tr(P_0(12)P_s(34)P_u(13)P_v(24)).$$
For clarity, contraction of $P_0$ gives the sum
$$\frac13\sum_{i,j,k,l,m,n=1}^3(P_s)_{kl,mn}(P_u)_{jm,ik}(P_v)_{jn,il}.$$
Substitution gives the table. In terms of the Wigner $6j$ symbol this is also
$$W_s(u,v)=\frac{(2u+1)(2v+1)}3
\begin{Bmatrix}u&v&s\\1&1&1\end{Bmatrix}^2.$$
Indeed contraction with the singlet identifies one spin with its dual and contributes $1/\sqrt3$. The remaining recoupling coefficient for $3$ spins has modulus $\sqrt{(2u+1)(2v+1)}$ times the modulus of this symbol. For example $u=0$ sets $j=m$, $i=k$ and gives $Tr(P_sP_v)/9$. In each row the entries, counted twice off the diagonal, sum to $180$.
\end{proof}

Let $d_{uv}\in[0,1]$ be fixed probabilities of accepting the observed pair spins. Put $w=e^{2J/(k_BT)}$, $\chi_s=\sum_{m=-s}^s e^{mx}$, $x=\gamma B/T$, so $Z=1+w\chi_1+w^3\chi_2$. With the same Poisson attempts and reset as before we have
$$C_s=\sum_{u,v}W_s(u,v)d_{uv},\qquad Q=C_0+w\chi_1 C_1+w^3\chi_2 C_2,\qquad t=\frac{\eta Z^2}{Q}.$$

\begin{thm}
For nonzero acceptance in this sudden model, $tI^2$ agrees at $2$ distinct fields $B\geq0$ at the same temperature if and only if $d_{00}$ is the only nonzero entry.
\end{thm}

\begin{proof}
The product is proportional to $1/Q$. Both characters increase strictly, so equality requires $C_1=C_2=0$. Every column except $00$ has a positive entry in these rows. The converse follows by inspection.
\end{proof}

For example, accepting a singlet on $(13)$ alone gives $C_s=W_s(0,s)=1/9$ in every row. Hence $Q=Z/9$ and $t=9\eta Z$. Requiring a singlet on $(24)$ as well leaves only the first row and gives $t=9\eta Z^2$. The extra factor is the reciprocal singlet probability of the second incident pair.

The hypothesis on the test is important. It acts as a scalar on the full product of the $2$ outgoing spin spaces for each $u,v$. A test on $2$ triplets coupled to spin zero can distinguish states within the $11$ column. Its action cannot be represented by one number $d_{11}$.

\newpage
\noindent{\bf How many successes have both singlets?} The preceding converse also holds if a random isotropic spin evolution independent of field and of the incident spin precedes the final test and the identity belongs to the support of its distribution. Indeed each conditional probability is continuous in the propagator and bounded below by zero. A zero mean forces it to vanish on the support. Conversely the $00$ test can receive only total spin zero for any isotropic evolution.

For a quantitative answer return to sudden exchange. Suppose we know $J$ and have $3$ times at distinct fields $B\geq0$, at the same temperature. Then $Z^2/t$ determines
$$c_s=C_s/\eta,\qquad s=0,1,2$$
by interpolation, since $1,\chi_1,\chi_2$ have degrees $0,1,2$ in $\cosh x$. What ambiguity remains even if we know the times exactly?

\begin{thm}
With unspecified attempt spacing, any $c_0,c_1,c_2\geq0$ with positive sum can occur. The exact range of $d_{00}/(9\eta)$ is
$$\left[\max\{0,c_0-4\min(c_1,c_2)\},c_0\right].$$
Dividing by $Z^2/t$ gives the range of the fraction $F_{00}$ of successful attempts ending in $2$ singlets at that field.
\end{thm}

\begin{proof}
Use the table with rates $d_{uv}/\eta\geq0$. Any finite collection of rates can be used by choosing $\eta$ small enough. The first $3$ columns supply the coordinate axes. Outside $00$ the first row is at most $4$ times each of the other rows, proving necessity. A contribution $y$ to $c_0$ from column $11$ costs exactly $y/4$ in each of $c_1,c_2$. Choose any $0\leq y\leq\min(c_0,4c_1,4c_2)$ and fill the remaining coordinates with the axes.
\end{proof}

For example, take $(c_0,c_1,c_2)=a(5,1,1)$ with $a>0$ and $45a\eta\leq1$. Set all unlisted entries to zero and choose either of the $2$ rules
$$d_{00}=9a\eta,\quad d_{11}=12a\eta\qquad\hbox{or}\qquad
d_{00}=45a\eta,\quad d_{01}=d_{02}=9a\eta.$$
Both give $Z^2/t=a(Z+4)$ at every field, yet the fractions of double singlets differ by a factor of $5$, from $1/(Z+4)$ to $5/(Z+4)$.

There is also a sharp test with just $2$ fields $0\leq B_1<B_2$. Write $H_{uv}=W_0(u,v)+w\chi_1 W_1(u,v)+w^3\chi_2 W_2(u,v)$ and put
$$\rho=\min_{uv\ne00}\left(\frac{H_{uv}(B_2)}{H_{uv}(B_1)}-1\right)>0.$$
Then
$$1-F_{00}(B_1)\leq\frac1\rho\left(\frac{(tI^2)(B_1)}{(tI^2)(B_2)}-1\right).$$
Indeed $Q(B_2)/Q(B_1)$ averages the column ratios with weights proportional to $d_{uv}H_{uv}(B_1)$. A mixture of $00$ and a minimizing column gives equality.

At $77$ K with the central $J/k_B=-49.31$ K and $55,90$ T the minimum is at $11$ and $\rho\simeq0.1782$. Even a decrease of only $5$ percent in $tI^2$ would allow about $29.5$ percent of the successes at $55$ T to have other spins. This is a precision requirement for a matched measurement. The optical experiment at $79$ K does not supply such a measurement at $77$ K.

One can also work with time intervals $[l_j,r_j]$ when $J$ is given. Require
$Z_j^2/r_j\leq c_0+w\chi_1(B_j)c_1+w^3\chi_2(B_j)c_2\leq Z_j^2/l_j.$
Together with $0\leq y\leq c_0$, $c_0-y\leq4\min(c_1,c_2)$ for $y=d_{00}/(9\eta)$ these are linear inequalities. At a fixed field even the condition $F_{00}\geq p$ is linear for given $p$, by multiplying by the positive denominator. Thus a test of a proposed fraction requires no reconstruction of all $9$ acceptance probabilities.

\newpage
\noindent{\bf Independent capture of the new contacts.} Suppose each new pair is retained with probability $f_u$ at spin $u$, independently of the other, and require retention of both. Even the restriction $d_{uv}=f_uf_v$ leaves a difficulty in recovering the spin dependence of capture.

\begin{prop}
For sudden exchange let
$$L=f_0+3f_1+5f_2,\qquad U=2f_0+3f_1-5f_2,\qquad V=2f_0-3f_1+f_2.$$
Then
$$\begin{aligned}
C_0+3C_1+5C_2&=L^2/9,\\
2C_0+3C_1-5C_2&=U^2/18,\\
2C_0-3C_1+C_2&=V^2/18.
\end{aligned}$$
In particular at fixed attempt spacing there are at most $4$ choices of the capture probabilities for given $C_s$, and at most $2$ for decreasing probabilities in the weak sense.
\end{prop}

\begin{proof}
Expand the squares and use the table, counting both orders. The matrix of the $3$ linear forms in $f$ has determinant $-108$. We know $L\geq0$, and $U=2(f_0-f_2)+3(f_1-f_2)\geq0$ in the decreasing case.
\end{proof}

For example $(1,1,0)$ and $(14/9,13/18,1/18)$ multiplied by $9/14$ give different decreasing probabilities with the same $C_s$. More strikingly, consider
$$f=(0,3/5,0),\qquad f'=(1,1/10,1/10).$$
For either choice $(C_0,C_1,C_2)=(.12,.03,.03)$, giving $Q=.03(Z+3)$ at every field and temperature. For $f$ every success has $2$ triplets. For $f'$ the fraction with $2$ singlets is $1/(9Q)$. At $77$ K and $J/k_B=-41$ K this gives $.636$ at $55$ T and $.509$ at $90$ T.

The ambiguity occurs on the scale of the observations. With this $J$, $\eta=.61128$ ps and the independent fast spin strength $M=.0002425\,m(B,-20k_B\,{\rm K})^2$ in s/m the $38$ MHz predictions are
\begin{center}
\begin{tabular}{|r|rrrrrrrr|}
\hline
$B$ in T & $55$ & $60$ & $65$ & $70$ & $75$ & $80$ & $85$ & $90$\\[2pt]
\hline
$100h$ & $3.82$ & $4.47$ & $5.15$ & $5.84$ & $6.55$ & $7.26$ & $7.97$ & $8.67$\\
$A$ & $54.83$ & $66.30$ & $80.09$ & $96.64$ & $116.47$ & $140.20$ & $168.60$ & $202.54$\\[2pt]
\hline
\end{tabular}
\end{center}
Both choices pass the interval test including the narrower loss range at $55$ T and an allowance of $.10$ about each blue midpoint. The integer power restriction does not apply to $Z^2/(Z+3)$. Nothing in this example suggests a physical preference for capturing triplets. It shows what is lost by measuring a rate averaged over the new contacts.

For a smoother example give each retained contact a relative penalty of $50u(u+1)$ K. Take $f_u=\exp(-50u(u+1)/77)$ and change only $\eta$ to $.828$ ps. The same comparisons hold with errors below $.177$ in $100h$ and $.086$ in normalized blue area. The losses at $55,90$ T are $54.85,203.07$ and the double singlet fractions are $.470,.377$. The penalty uses a possible exchange scale. It has not been measured as a barrier. All $3$ rules give $A$ above $37$ at $45$ T and a velocity drop near $14$ percent at $138$ T, missing both extrapolations.

\medskip
\noindent{\bf When can the forces select both singlets?} For $2$ separated outgoing contacts one possibility is an energy threshold. With the rounded fitted minima of Hellmann \cite{Hell}, in K, the least possible sum of the $2$ interaction energies is $-726$. With at least one pair outside the singlet the lower bound is $-363-263=-626$. Thus a requirement that the sum be strictly below $-626$ selects only $00$ and leaves a window of $100$ K. We compare interaction energies. The common Zeeman term cancels between entrance and exit at fixed total projection.

A version allowing for residual interactions follows from the operator inequality
$$V_{13}+V_{24}+E\ \geq\ (-726-\varepsilon)1+100(1-P_b),\qquad \|E\|\leq\varepsilon.$$
Indeed the first $2$ terms are diagonal in the new pair spins. If the mean interaction energy after capture is at most $-726+\delta$, the probability outside $00$ is at most $(\delta+\varepsilon)/100$. This uses the given minima as bounds in a model of separated contacts. There is no measurement here of the energy required for a reset, and a compact group of $4$ molecules need not admit such a small $E$.

A force criterion can work without imposing a numerical energy threshold. Fix the orientation of a new contact. In a radial model with smooth potentials write
$$V_s(r)=V_0(r)+\tfrac12s(s+1)K(r).$$
Here $K=-2J/k_B$ and we impose the Heisenberg approximation, as in equations (2)-(6) of Hellmann \cite{Hell}. For a finite displacement take the parallel H configuration from the triplet minimum near $3.15$ \AA\ to the singlet minimum near $2.96$ \AA. With strict minima the changes of the first $2$ potentials are $-a,b$ with $a,b>0$. Hence
$\Delta K=a+b,\qquad \Delta V_2=3\Delta V_1-2\Delta V_0=3b+2a.$
Only the singlet gains binding in this step. If each contact has to gain binding separately, both must be singlets. If only the sum has to decrease, $01$ works as well whenever $b<a$. The $100$ K difference of well depths alone tells us neither $a$ nor $b$.

For a local version assume that $V_0$ has a nondegenerate minimum at $r_*$ and $K'(r_*)<0$. Just to the right of $r_*$ we have $V_0'>0$ but $V_1',V_2'<0$ by continuity. In this interval only a singlet moves inward under overdamped motion $\dot r=-\mu V_s'(r)$ with $\mu>0$. If both new contacts must contract in such intervals, this derives the double selection. The requirement concerns the coordinates which must move to relax the acoustic variable.

\begin{prop}
For diffusion with generator $\mu(T\partial_r^2-V_s'\partial_r)$, $T>0$, start at $r_0$ in $(a,b)$ and let $f_s$ be the probability of reaching $a$ before $b$. For $K$ decreasing on $[a,b]$,
$$f_s=\frac{\int_{r_0}^b e^{V_s(r)/T}\,dr}{\int_a^b e^{V_s(r)/T}\,dr},\qquad
e^{-s(s+1)(K(a)-K(b))/(2T)}\leq\frac{f_s}{f_0}\leq1$$
for each $s=0,1,2$.
\end{prop}

\begin{proof}
Integrate the equation for a harmonic function with boundary values $1,0$. The extra exponential weight relative to $s=0$ is decreasing, so its average on the right interval is at most its average on the full interval with weight $e^{V_0/T}$. The ratio of its extreme values gives the lower bound.
\end{proof}

For example, to make $f_1/f_0$ as small as $1/10$ at $77$ K by this diffusion alone would require $K(a)-K(b)\geq77\log 10\simeq177$ K. The variation of the exchange across the interval enters this estimate. A large value of $K$ at a single separation is insufficient.

Thus finite thermal noise in a regular potential gives some capture in every spin sector. Even in this simple problem a preference for a short distance and an exact selection rule have quite different consequences.

\medskip
\noindent{\bf Contraction of a square.} There is a second possibility. The $4$ molecules can first approach as a group, and separate afterwards into the $2$ new pairs. Use a collective radial coordinate $R$ and the potential
$$V(R)1+K(R)(\mathcal A+\mathcal D).$$
Suppose $K>0$, $K'<0$ near a nondegenerate minimum of $V-6K$. In the spin channel with edge sum $d$ the derivative is
$$(V-6K)' +(d+6)K'.$$
All channels other than $\Omega$ have $d\geq-5$. Thus just outside the minimum only $\Omega$ contracts under the same deterministic dynamics. This selects a single collective state if the forces act separately on the spin channels and inward motion is required for capture. The argument does not apply to a force averaged over a coherent superposition. The effect of separating the group depends on how fast the contacts change.

A direct calculation relates this group motion to the forces on separate contacts. Give each edge the same pair potentials $V_s$ and neglect the diagonals. The scalar term is then $V=4(V_0+2K)$. The energies of $\Omega$ and the lowest triplet are
$V-6K=2(V_0+V_1),\qquad V-5K=V_0+3V_1.$
For the H displacement with changes $-a,b$ the square singlet alone lowers its energy precisely when $b<a\leq3b$, since higher levels have still larger changes. In this very range the sum of the energies of a separate singlet and triplet also decreases. The same pair potentials can therefore select a collective singlet in one geometry and allow a triplet in the other. The difference is which distances are required to contract together.

What if the contracting group is in thermal equilibrium? The lowest triplet of the square has energy $-5K-\gamma B$ at positive field. It crosses the singlet at $B=K/\gamma$, about $73.4$ T if we use $K=98.62$ K. This scale comes from identifying an edge with a contact at the central fitted exchange. Even at zero field a gap comparable to the temperature leaves an appreciable triplet population.

Consider a transition state model with resting partition function $Z^2$ and a square at the dividing surface. Count the singlet component on $(12)$ there. Absorb the scalar barrier and the energy shift into a positive time $\theta$ independent of field. The model is
$$t=\frac{\theta Z^2}{Q_*},\qquad
Q_*=Tr\left(P_0(12)\exp\left[-\frac{K(\mathcal A+\mathcal D+6)-\gamma BM_z}{T}\right]\right).$$
The trace replaces the spin weights at rest in the numerator of the rate. Multiplying it by another incident thermal weight would count the spin energy twice.

\begin{prop}
Put $r=e^{-K/T}$. We have $Q_*=b_0+b_1\chi_1+b_2\chi_2$, where
$$b_0=\frac{5+3r^4+r^6}9,\quad b_1=\frac{15r+10r^3+3r^5+8r^6}{36},\quad
b_2=\frac{7r^3+18r^5+8r^6+3r^7}{36}$$
are the coefficients for total spins $0,1,2$ respectively.
\end{prop}

\begin{proof}
After projection on the first singlet, the total spin is the spin of $(34)$. For given $s$ the diagonal spins have the same probabilities as the outgoing spins by exchanging $3,4$. Thus $b_s=\sum_{l,q}W_s(l,q)r^{6+d_{lqs}}$. Substitution gives the result.
\end{proof}

At $K=0$ all $3$ coefficients are one, so $Q_*=1+\chi_1+\chi_2$. In the opposite limit, with field and temperature fixed, we have
$$Q_*=\frac59+\frac5{12}r\chi_1+O(r^3).$$
The first correction to the limiting trace comes entirely from the triplet. Its size relative to the singlet term is $3r\chi_1/4$ to first order, which explains the sensitivity to the field.

At $77$ K and $K=100$ K the singlet share $b_0/Q_*$ falls from $.513$ at $55$ T to $.393$ at $90$ T. The ratio of $tI^2$ at the latter field to its value at the former is $.768$. At $K=250,251$ K we find $.94948,.95004$. These numbers illustrate the exchange scale involved in approaching a square law by equilibrium selection.

\medskip
\noindent{\bf Changing the partners in finite time.} Take the spin Hamiltonian $\alpha\mathcal A+\beta\mathcal D$, starting with only the old contacts and ending with only the new ones. The common Zeeman term supplies a phase at fixed projection and is omitted. We want the probability $C_s$ that molecule $1$ makes a new singlet $(13)$ given that $(12)$ was a singlet and $(34)$ had spin $s$. We put no condition on $(24)$. Its spin will then necessarily be $s$ by conservation of total spin. As before $t=\eta Z^2/Q$ with $Q=C_0+w\chi_1 C_1+w^3\chi_2 C_2$.

\newpage
\begin{lem}
In orthonormal coordinates let $A_s$ denote the diagonal matrix with the listed diagonal. Write $e$ for the first coordinate vector. The following matrices $D_s$ and unit vectors $g_s$ give the transition probabilities for any exchange history. For spin zero we have
$$A_0={\rm diag}(-4,-2,2),\quad D_0=\begin{pmatrix}
0&-4/\sqrt3&0\\-4/\sqrt3&-1&-\sqrt{5/3}\\0&-\sqrt{5/3}&-3
\end{pmatrix},\quad g_0=\frac{(1,\sqrt3,\sqrt5)^t}{3}.$$
For spins $1,2$ we have
$$\begin{aligned}
A_1&={\rm diag}(-3,0),& D_1&=-3g_1g_1^t,&g_1&=(2,\sqrt5)^t/3,\\
A_2&={\rm diag}(-1,-2,2),& D_2&=\begin{pmatrix}
0&4/\sqrt6&0\\4/\sqrt6&1/2&-\sqrt{7/12}\\0&-\sqrt{7/12}&-3/2
\end{pmatrix},&g_2&=(4,-\sqrt6,\sqrt{14})^t/6.
\end{aligned}$$
With $U_s$ the propagator for $\alpha A_s+\beta D_s$, we have
$$C_0=|\langle U_0e,g_0\rangle|^2,\qquad C_s=\tfrac14|\langle U_se,g_s\rangle|^2\quad(s=1,2)$$
for a singlet on the specified new contact.
\end{lem}

\begin{proof}
Both exchanges commute with the permutations $(12)(34)$ and $(13)(24)$. The initial state has first sign $(-1)^s$, the target has second sign $(-1)^s$. Only this joint space contributes. Write $pq$ for old spins coupled to $s$ at a fixed projection. The signs act by $(-1)^{p+q}$ and by interchange with factor $(-1)^{p+q-s}$. Indeed the highest weight for spin $s$ in the polynomial realization uses $p+q-s$ alternating factors, with all remaining factors highest weight, giving the indicated sign upon interchange. We use $pq$ as the label of a vector also in linear combinations. The respective bases, up to phases, are
$$00,11,22\qquad\quad
\frac{01-10}{\sqrt2},\frac{12-21}{\sqrt2}\qquad\quad
\frac{02+20}{\sqrt2},11,22.$$
For $s>0$ the $2$ projections of the initial and final vectors each have norm $1/\sqrt2$. Interchange of $2,3$ preserves the joint space and conjugates $A_s$ to $D_s$.

Put $\mathbf X=\mathbf S_1-\mathbf S_2$, $\mathbf Y=\mathbf S_3-\mathbf S_4$. In $\mathcal D$ the term $\mathbf X\cdot\mathbf Y/2$ reverses both pair parities. The rest is diagonal with entries $[s(s+1)-p(p+1)-q(q+1)]/4$. For $s=0,2$ this gives the displayed diagonals and zero corners. If the diagonal is $(x,y,z)$ and the squared off-diagonal entries are $p,q$, then $2(p+q)=Tr(A_s^2)-x^2-y^2-z^2$ and $zp+xq=xyz-\det A_s$. Since $x\ne z$ these give both entries. The phases give the indicated signs. For $s=1$ the sudden probability $1/9$ gives $|g_1^te|=2/3$. In each case $D_sg_s=(A_s)_{11}g_s$ fixes the target up to phase.
\end{proof}

In particular the factor $1/4$ is present even when the passage through the common space is perfect. The remaining incident component has a conserved symmetry that makes the specified new singlet inaccessible. This argument uses equality of the strengths on opposite edges at each instant.

\medskip
\noindent{\bf Following the collective singlet.} Put $u=\beta/(\alpha+\beta)$ for $\alpha,\beta\geq0$ of positive sum. At $u=1/2$ the ground singlet is the square state $\Omega$. A slow exit offers a way of obtaining both singlets from a condition on the motion of the group as a whole.

\begin{thm}
The lowest eigenvalue of $H_0(u)=(1-u)A_0+uD_0$ is simple for $0\leq u\leq1$ and the gap in the total singlet space is strictly larger than $3/2$. For a linear change of $u$ from $0$ to $1$, or from $1/2$ to $1$, at constant positive $\alpha+\beta$, a state starting in the lowest singlet ends in $b$ with probability tending to $1$ as the duration tends to infinity.
\end{thm}

\begin{proof}
The matrix is irreducible tridiagonal for $u>0$, so an eigenvector is determined by its first coordinate. At zero the diagonal entries are distinct. With $r=u(1-u)$ the characteristic polynomial is
$$P(z)=z^3+4z^2+(28r-4)z+64r-16.$$
The lowest root $E$ is concave in $u$ by minimization of the quadratic form, and symmetric by interchange of old and new contacts. Thus $-4\leq E\leq-3$ from the endpoint and square. The largest root is $\geq0$, by the last diagonal entry for $u\leq1/2$ and symmetry otherwise. For $E=-4+v/(1+v)$ eliminate $r$ using $P(E)=0$. This gives
$$P(E+3/2)=\frac{3(15v^3+8v^2+45v+108)}{8(1+v)^2(12+5v)}>0$$
including the limit at $E=-3$. Since $E+3/2$ is below the largest root, it lies below the middle root.

For completeness, write $i\psi'=\lambda H_0(u)\psi$ with $\lambda$ tending to infinity. Choose smooth real orthonormal eigenvectors $v_j$ with eigenvalues $E_j$. They exist by the simple roots and smooth spectral projections on an interval. Expand in $v_j$ times $\exp(-i\lambda\int E_j)$. The resulting coefficients have modulus at most $1$ and bounded derivatives uniformly in $\lambda$, since only the derivatives of the basis enter. Each change of coefficient is a sum of integrals with phases $\lambda\int(E_j-E_k)$ for $k\ne j$ and amplitudes with bounded first derivatives. All gaps have positive minima by compactness, so integration by parts gives $O(1/\lambda)$. The lowest final eigenvector is $g_0$, representing $b$.
\end{proof}

In particular suppose the contraction has selected $\Omega$ before the old contacts weaken. As the ratio of new to old exchange grows, the lowest singlet changes continuously into $2$ pair singlets. This derives the final state without testing the spin of either new pair. It requires a sufficiently long coherent exit and conservation of total spin. The gap used in the proof is internal to the singlets, so a crossing with a Zeeman component of a triplet presents no problem under these assumptions.

There is more freedom in the singlet calculation than the symmetry of the square suggests. Give all $6$ bonds separate Heisenberg coefficients, and let $a,d,c$ be their means on $(12)(34)$, $(13)(24)$ and $(14)(23)$ respectively. In total spin zero the Hamiltonian is exactly
$$(a-c)A_0+(d-c)D_0-4c\,1.$$
Indeed opposite pairs have equal spin on this space and the sum of all $6$ scalar products is $-4$. Consequently if $a,d\geq c$ the gap is at least $3(a+d-2c)/2$. Smooth splitting with $a+d-2c$ bounded away from zero and with $(d-c)/(a+d-2c)$ running from $1/2$ to $1$ therefore has the same adiabatic conclusion, even when individual opposite contacts are unequal.

\medskip
\noindent{\bf What happens to an incident triplet?} Making a new singlet from an old one need not involve the singlet branch at all. The other pair can carry a unit of spin through the whole encounter. In fact there is a uniform lower bound on this process for exchanges in which the new contacts progressively replace the old ones.

\begin{thm}
Suppose $\alpha,\beta\geq0$, $\alpha+\beta>0$ and $u=\beta/(\alpha+\beta)$ goes monotonically from $0$ to $1$. Given an incident singlet $(12)$ and triplet $(34)$, the probability of a final singlet $(13)$ satisfies
$$1/9\leq C_1\leq1/4.$$
The probability that either new pair is a singlet lies in $[2/9,1/2]$. Both bounds are sharp as limits, independently of field. No bound on the time derivative of $u$ is needed.
\end{thm}

\begin{proof}
In the common $2$ dimensional space the Hamiltonian is $-3$ times
$$\alpha ee^t+\beta g_1g_1^t,\qquad g_1=(\cos\varphi,\sin\varphi)^t,\qquad \cos\varphi=2/3.$$
Its lowest line turns monotonically from $e$ to $g_1$. Indeed twice the angle is the argument of $(1-u)+ue^{2i\varphi}$. This segment misses zero and the derivative of the argument is positive since $0<2\varphi<\pi$.

First take successive constant Hamiltonians. In a constant step the angle $\arccos|\langle\psi,v\rangle|$ of the unit state to the instantaneous lowest line $v$ stays fixed. At a change of line by angle $\delta$ it increases by at most $\delta$. To see this, resolve the new line along the old and its orthogonal complement. At old angle $\theta$ the new overlap in modulus is at least $\cos\theta\cos\delta-\sin\theta\sin\delta$. The sum of the turns is $\varphi$, so the final overlap is at least $2/3$. The conclusion passes to integrable strengths by step approximation, since the norm difference of propagators is bounded by the integrated norm difference of the generators.

The probability includes the factor $1/4$ from the $2$ symmetry projections. The other final singlet has the same probability because $(12)(34)$ interchanges the new contacts and preserves the incoming line. The events are disjoint at total spin $1$. Sudden and adiabatic exchange give the respective limits by the overlap and by the simple spectrum of the $2$ dimensional matrix.
\end{proof}

For a distribution of these histories independent of the incident spins and field, the bounds survive averaging. If one specified new singlet suffices, then $C_0\leq1$ and $C_1\geq1/9$. Since the quintet character has the largest relative increase, at $77$ K
$$\frac{(tI^2)(90)}{(tI^2)(55)}\leq\frac{9+w\chi_1(55)}{9+w\chi_1(90)}<.9471$$
throughout the optical range $-49<J/k_B<-35.9$ K. The right side decreases with $w$. If either new singlet suffices we can replace $9$ by $9/2$, giving a bound below $.9085$.

For a perturbation $E(t)$ of the spin Hamiltonian in K set $\epsilon=\int\|E(t)\|\,dt/(\hbar/k_B)$. The same propagator inequality bounds the change in norm of the component with a specified new singlet by $\epsilon$. Thus the lower probability bound becomes $(\max(0,1/3-\epsilon))^2$ even if the exact interchange symmetries fail. In using this estimate the perturbation must be bounded over the entire transit.

\medskip
\noindent{\bf Can a barrier remove the triplet?} The preceding spin evolution prescribes the same path for all incident spins. A natural objection is that the path itself might cost too much energy when one of the pairs is a triplet. For the $2$ exchanges considered here there is a comparison in the opposite direction.

Let $E_0(\alpha,\beta)$ and $E_1(\alpha,\beta)$ be the lowest energies in the respective common symmetry spaces of the matrices $A_s,D_s$. They are the branches carrying the incoming double singlet and the transmitting part of the incoming singlet and triplet. We omit the Zeeman term since the projection stays fixed on a branch.

\begin{prop}
For $\alpha,\beta\geq0$ we have
$$E_1(\alpha,\beta)-E_0(\alpha,\beta)\leq\max(\alpha,\beta).$$
In particular, on any path starting at $(K,0)$ and staying in $[0,K]^2$, the activation barrier relative to entrance is no larger on branch $1$ than on branch $0$, for any common scalar potential along the path.
\end{prop}

\begin{proof}
By homogeneity take $\alpha+\beta=1$ unless both vanish. Put $m=\min(\alpha,\beta)$, $r=m(1-m)$ and $y=\sqrt{9-20r}$. The $2$ dimensional matrix gives $E_1=-(3+y)/2$. For $z=E_1-1+m$ we have $z\leq-3$ as $y\geq2$. Substitution in the singlet polynomial gives
$$P(z)=\tfrac12(2m-1)\big[9-12m^2-8m+(10m-3)y\big].$$
For $m\leq3/10$ the bracket is at least $22m-12m^2$ by $y\leq3$. For $3/10\leq m\leq1/2$ the first $3$ terms alone are at least $2$. Thus $P(z)\leq0$ and $z\leq E_0$ since the middle root exceeds $E_0+3/2\geq-5/2$ by the gap estimate. This proves the inequality.

The entrance values are $-4K,-3K$. Adding a common scalar potential and subtracting the respective entrance energies gives the barrier comparison pointwise and hence for the maxima.
\end{proof}

For example, consider adiabatic transmission with either final singlet sufficient. Let $\Delta_s$ be the barriers just defined and assume rates with a common prefactor times $e^{-\Delta_s/T}$. Half of the incoming $01$ state belongs to the transmitting space. With $K=-2J/k_B$ the weight of $\chi_1$ relative to the constant in $Q$ is then
$$c=\tfrac12 e^{-(K+\Delta_1-\Delta_0)/T}\geq\tfrac12 e^{-K/T}.$$
At $K=98.62$ K the matched product ratio from $55$ to $90$ T is therefore at most $.848$ at $77$ K, using $(1+c\chi_1(55))/(1+c\chi_1(90))$ and omitting any quintet term.

If the strengths can instead reach $K_{\max}\geq K$, we still have $c\geq e^{-K_{\max}/T}/2$. For the matched product to decrease by at most $5$ percent from $55$ to $90$ T at $77$ K it is necessary that
$$K_{\max}\geq77\log\left(\frac{.95\chi_1(90)-\chi_1(55)}{.10}\right)\simeq219.1\ {\rm K}.$$
A positive quintet contribution only strengthens the requirement. The comparison concerns a common path. Allowing the location of the barrier to differ on the $2$ surfaces does not affect it. Spin dependent paths, other exchange terms or different prefactors need a separate analysis.

\medskip
\noindent{\bf A time for changing partners.} Consider now a linear ramp of duration $\tau_c$. In units of K the old exchange is $K(1-u)$ and the new exchange is $Ku$ with $u$ the elapsed fraction of the transit. We then have
$$i\psi_s'=\lambda [A_s+u(D_s-A_s)]\psi_s,\qquad \psi_s(0)=e,\qquad
\lambda=\frac{K\tau_c}{\hbar/k_B}.$$
Use $\hbar/k_B=7.63823$ ps K. In the singlet branch a successful transfer to $(13)$ guarantees the same result for $(24)$. Compare this process with the exit from a square prepared in $\Omega$, holding the new contacts at $K$ and taking the old ones from $K$ to $0$. Denote the probability of both singlets after this exit by $P_*$, using $K=100$ K in both calculations.
\begin{center}
\begin{tabular}{|r|rrrrrrrr|}
\hline
$\tau_c$ in ps & $0$ & $.08$ & $.16$ & $.25$ & $.30$ & $.40$ & $.55$ & $1$\\[2pt]
\hline
$C_0$ & $.11111$ & $.20781$ & $.54470$ & $.89602$ & $.92782$ & $.86633$ & $.98532$ & $.99590$\\
$P_*$ & $.55556$ & $.72335$ & $.91109$ & $.93573$ & $.96176$ & $.97990$ & $.99287$ & $.99791$\\[2pt]
\hline
\end{tabular}
\end{center}
At $.16$ ps the probabilities for a full exchange and for the exit alone are about $.54$ and $.91$. The variation illustrates why a mean contact time alone would not give the conversion probability. The attempt spacing is also a separate time. In the double singlet fit the spacing required for a given history is $4.866C_0$ ps. A transit of $.30$ ps for this $K$ would give an attempt spacing of $4.51$ ps, compared with $.541$ ps for sudden exchange.

Here is a way of bounding the numerical error which uses only rational arithmetic for rational $\lambda$. Suppress the spin index and put $F=D-A$. For the polynomial $\psi_N=\sum_{n=0}^N v_n u^n$ use
$$v_{-1}=0,\qquad v_0=e,\qquad i(n+1)v_{n+1}=\lambda(Av_n+Fv_{n-1}).$$
The only powers remaining in the differential equation after truncation are $N,N+1$. Integrating the residual against the unitary propagator gives
$$\|\psi(1)-\psi_N(1)\|\leq|\lambda|\left(\frac{\|Av_N+Fv_{N-1}\|}{N+1}+
\frac{\|Fv_N\|}{N+2}\right).$$
If the right side is at most $\varepsilon$ the absolute error in a transition probability is at most $\varepsilon(2+\varepsilon)$.

In the $3$ spaces divide the coordinates by the square roots of the entries of
$$(1,3,5),\qquad (1,5),\qquad (1,6,14)$$
respectively. This makes the matrices rational and the final amplitude rows, including the symmetry factors, become
$$(1,3,5)/3,\qquad (2,5)/6,\qquad (2,-3,7)/6.$$
For the square exit the scaled initial vector is $(10,5,1)^t/\sqrt{180}$ and we replace $A,F$ by $A_0+D_0,-A_0$. The norms in the residual use the listed weights. The program uses degree $480$ for the duration table and $160$ at $\lambda=4$. In both cases the state errors are below $10^{-21}$. At $\lambda=4$ we obtain, rounded,
$$(C_0,C_1,C_2)=(.925490675256,.249930311865,.008902983529).$$
As an independent check we computed the same Taylor polynomials on all $81$ Cartesian spin components, using $\mathbf S_i\cdot\mathbf S_j=X-\delta\delta^*$ on a pair. Projecting on the singlet of $(13)$ reproduces the $3$ probabilities without any symmetry reduction.

\section{Acoustic relaxation and experimental tests}

We begin by setting the fast increment to zero and fitting a strength from the polarization of the surroundings. Suppose the slow variable is local to molecule $1$ and is reset when it changes from one singlet contact to another. Use the same rule for every choice of the tagged molecule. The test on the old pair is $(12)$ and the test on the new one is $(13)$. With identical independent incoming pairs the conditional probability of reset given the first singlet is $Q/Z$. The new contact of molecule $2$ is free to have any spin. Poisson times here mark completions of candidate encounters. Histories are independent and the redraw uses the equilibrium law at completion. We impose no dead time.

\begin{prop}
The single new singlet rule with the linear exchange path admits a simultaneous fit in the specified intervals at $55,60,\ldots,90$ T. One choice of parameters is
$$J/k_B=-41\ {\rm K},\qquad K=82\ {\rm K},\qquad \lambda=4,\qquad\eta=4.23\ {\rm ps}.$$
The strength in s/m is $.000209228\,m(B,-15k_B\,{\rm K})^2$ with the fast spins at $77$ K. In this example more than a quarter of all successful events at each of the $8$ fields leave $(24)$ outside its singlet.
\end{prop}

\begin{proof}
Use $t=\eta Z^2/Q$ with the calculated $C_s$ and $w=e^{-82/77}$. With the stated strength $M$ put $d=1000M/(1+\omega^2t^2)$ at $38$ MHz, $h=d/(1+d)$, $A=11+4\pi^2td$. Compute $I_{79}$ with the same $J$ at $79$ K. Both pairs are singlets at exit precisely for successful events with $s=0$, so $F_{00}=C_0/Q$. The results are
\begin{center}
\setlength{\extrarowheight}{1pt}
\begin{tabular}{|r|rrrrrr|}
\hline
$B$ in T & $t$ in ps & $100h$ & $A$ & $I_{79}$ & $Q/Z$ & $F_{00}$\\[2pt]
\hline
$55$ & $26.52$ & $4.000$ & $54.62$ & $.797$ & $.451$ & $.727$\\
$60$ & $28.64$ & $4.638$ & $65.99$ & $.763$ & $.437$ & $.716$\\
$65$ & $31.15$ & $5.291$ & $79.71$ & $.727$ & $.422$ & $.705$\\
$70$ & $34.14$ & $5.951$ & $96.28$ & $.689$ & $.407$ & $.693$\\
$75$ & $37.68$ & $6.612$ & $116.32$ & $.651$ & $.391$ & $.680$\\
$80$ & $41.91$ & $7.265$ & $140.63$ & $.612$ & $.374$ & $.666$\\
$85$ & $46.96$ & $7.907$ & $170.17$ & $.573$ & $.358$ & $.652$\\
$90$ & $53.01$ & $8.531$ & $206.19$ & $.534$ & $.341$ & $.636$\\[2pt]
\hline
\end{tabular}
\end{center}
With the rational bounds on the transition probabilities and exponentials the errors in $100h$ and the $2$ blue midpoints are below $.152$ and $.086$. The program rounds outwards on a grid of $10^{-30}$ and bounds $\pi$ by the alternating series in Machin's formula. The losses are inside the trace ranges by more than $.35$ including the narrower $55$ T range and using $[185,230]$ at $90$ T.
\end{proof}

The transit time $.373$ ps and the spacing were chosen for agreement. For comparison Oda and Pasquarello \cite{OP} found a mean close contact time of $.16$ ps at $90$ K. A contact duration is different from the time of a change of partners, and neither measures spin coherence. The strength uses a separate environment with weaker exchange than the $2$ incident pairs. As before the model misses $45$ T with $A=37.42$ and $138$ T with a speed drop of $13.14$ percent. The intervals are deterministic reading tolerances. No simultaneous fit of the other optical band is claimed.

The clearest distinction is at matched temperature. At $77$ K the predicted ratio $(tI^2)(90)/(tI^2)(55)$ is $.876$ here and $1$ for double singlet selection. At $120,140$ T the present fit predicts $127.6,260.8$ ps. A test at the lower fields avoids this long extrapolation. For instance let each of the $2$ times and $2$ areas have relative error at most $\delta$. The measured product ratio can differ from its true value by a factor up to $[(1+\delta)/(1-\delta)]^3$ in either direction. At $\delta=.011$ the sixth power of the bracket is below $1/.87564$, so even the worst allowed errors would separate these $2$ fixed predictions. Refitting or varying the path introduces additional uncertainty.

\medskip
\noindent{\bf Comparing the rules at fixed exchange.} It is useful to see how much of this agreement comes from the freedom to choose different contacts for the different fits. Keep the same optical pairs, the same fast magnetic environment and the same coupling to sound in both models. Write $Z$ for the resting partition function at $77$ K, $J/k_B=-41$ K and
$$M=\Lambda m(B,-15k_B\,{\rm K})^2,\qquad
t_1=\eta Z^2/Q,\qquad t_2=\theta Z^2.$$
Here the subscript counts required new singlets. The first model uses the calculated probabilities at $\lambda=4$. For the second we can use the very same evolution, retaining only its $s=0$ successes, with a different attempt spacing $\theta C_0$. Both times involve $2$ incoming pairs.

For the literal velocity drops use $\Lambda=.000209228$ s/m, $\eta=4.23$ ps, $\theta=3.08$ ps. The losses calculated from the $2$ times are as follows. We give the intervals used to compare both models, including $185$ to $230$ at the last field. The entries are rounded after the comparisons.
\begin{center}
\setlength{\extrarowheight}{1pt}
\begin{tabular}{|r|rr|rr|rr|}
\hline
$B$ in T & $t_1$ in ps & $t_2$ in ps & $A_1$ & $A_2$ & Lower & Upper\\[2pt]
\hline
$55$ & $26.52$ & $24.59$ & $54.62$ & $51.45$ & $46.15$ & $54.98$\\
$60$ & $28.64$ & $26.94$ & $65.99$ & $62.73$ & $59.79$ & $72.63$\\
$65$ & $31.15$ & $29.77$ & $79.71$ & $76.66$ & $73.43$ & $82.26$\\
$70$ & $34.14$ & $33.19$ & $96.28$ & $93.91$ & $91.89$ & $100.72$\\
$75$ & $37.68$ & $37.33$ & $116.32$ & $115.35$ & $113.56$ & $122.39$\\
$80$ & $41.91$ & $42.38$ & $140.63$ & $142.09$ & $139.25$ & $146.47$\\
$85$ & $46.96$ & $48.55$ & $170.17$ & $175.58$ & $168.14$ & $178.57$\\
$90$ & $53.01$ & $56.14$ & $206.19$ & $217.71$ & $185$ & $230$\\[2pt]
\hline
\end{tabular}
\end{center}
For either rule the maximum errors in $100h$ and the $2$ blue optical midpoints are below $.152$ and $.086$. The times cross near $78$ T. Comparing just the middle of the field range would be particularly uninformative.

There is an experimental subtlety. In equation (1) of Nomura et al.\ \cite{N} the relative velocity change is obtained linearly from the phase. If the plotted magnitude is a fractional phase change, we must compare it directly with $d=1000 Re(\Delta z)$ in SI units. This replaces $h/(1-h)$ by $h$ in the inference. The nominal times at $55,90$ T become $27.86,57.81$ ps and the ratio becomes $2.075$.

For this convention refit the common $\Lambda$ to $.000193$ s/m and use $\eta=4.56$ ps and $\theta=3.31$ ps. The endpoint losses are now $54.38,205.09$ and $51.10,215.91$. At all $8$ fields the losses are inside the same intervals by more than $.59$ and the phase errors are below $.00157$ in fractional units. The optical prediction is unchanged. The freedom to use either rule thus persists under the alternative conversion. Both fits still rely on a separately postulated strength.

With zero fast increment, use the literal drops within $.002$, both blue midpoints within $.10$ and the loss intervals in the table. The following tests all use these same tolerances. The power tests allow a separate strength at each field.
\begin{center}
\begin{tabular}{|l|l|}
\hline
Hypothesis & Result on the $8$ fields\\[2pt]
\hline
Fixed mixture of singlet depletions & Too little increase of the loss\\
$t=\theta Z^n$, $n=1$ & Too little increase of the time from $65$ to $85$ T\\
$t=\theta Z^n$, integer $n\geq3$ & Too much increase from $60$ to $85$ T\\
$t=\theta Z^2$ & Fits even with $M=\Lambda m^2$ as above\\
Change of neighboring exchange & Fits with $2$ types of resting pairs\\
Independent capture of both contacts & Fits with different final spins at the same rate\\
One specified new singlet & Fits with the same $M$ as for $2$ singlets\\[2pt]
\hline
\end{tabular}
\end{center}
For $n=1$ the least drop tolerance here is about $.00476$. Allowing $A_{55}$ up to $60$ reduces the tolerance needed to at most $.003$. The first row uses only the losses. The $65,85$ T comparison alone is sensitive to one pixel.

\medskip
\noindent{\bf Testing the fits below $55$ T.} The large field losses have been used in choosing the parameters. At smaller fields there is a further comparison with the higher frequency traces of Figure 4 of Nomura et al.\ \cite{N}. We use the magenta trace at $210$ MHz up to $40$ T and the blue one at $132$ MHz for $45,50$ T. Take the same $\Lambda,\eta,\theta$ as for the literal velocity drops, with no adjustment of the optical or acoustic parameters. With $f$ in MHz and $t_i$ in ps the predictions are
$$A_i(B,f)=11+\frac{4000\pi^2 M(B)t_i(B)}{1+(2\pi f t_i(B)10^{-6})^2},\qquad i=1,2,$$
in our usual units, using $11$ as the plotted reference. Replacing $38$ MHz by the indicated frequencies changes the entries by less than $.017$. The difference between the rules is much larger.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|l|rrrrrrr|}
\hline
$B$ in T & $20$ & $25$ & $30$ & $35$ & $40$ & $45$ & $50$\\[2pt]
\hline
$f$ in MHz & $210$ & $210$ & $210$ & $210$ & $210$ & $132$ & $132$\\
Graph & $14.5$ & $16.1$ & $18.6$ & $22.5$ & $26.9$ & $33.6$ & $41.6$\\
One new singlet & $15.4$ & $18.1$ & $21.5$ & $25.7$ & $31.0$ & $37.4$ & $45.2$\\
Both new singlets & $14.9$ & $17.2$ & $20.2$ & $24.1$ & $28.9$ & $34.9$ & $42.3$\\[2pt]
\hline
\end{tabular}
\end{center}
For reproducibility use a rendering of page 4 at $1187$ by $1536$ with $X=197.5+3.49B$ and $Y=410.5-1.208A$. At each field take the mean row of the selected color in the nearest column and its $2$ neighbors. The program {\tt temperature.py} gives the cutoffs and row counts. The last decimal indicates the reading procedure. A different rendering and color selection can move the ordinates. For instance, a separate reading at higher magnification gives $14.8,16.4,19.0,22.4,27.0,33.6,41.9$ in the same order.

How large a change in the readings would reverse this comparison? Let $a_b$ be the graph entries above and $S_i=\sum_b(A_{ib}-a_b)^2$ for the unrounded predictions. The root mean square discrepancies are $3.11$ and $1.36$. Under changes $|\delta_b|\leq e$ in the graph entries, the smallest possible difference of the sums of squares is
$$S_1-S_2-2e\sum_b|A_{1b}-A_{2b}|.$$
Indeed the quadratic terms in $\delta_b$ cancel, and the worst signs here are all positive. Thus the first tie occurs at $e\simeq2.33$. The separate reading gives $2.17$. For instance an allowance of $1.5$ in either direction at each field preserves the ordering, even though neither fit passes all $7$ intervals of this width.

At $45$ T in particular the blue trace gives $33.6$, above the dark trace range $26.9$ to $31.7$. Taken literally even $33.6-1.5>31.7$ is inconsistent with a positive added spectrum, whose excess in $A$ decreases with frequency. This comparison assumes that the same zero field value was added to the measured increments on both traces. The disagreement cautions against treating the visible widths as experimental uncertainties.

The smaller discrepancy for the double rule concerns $2$ fixed fits. Changing the calibration, in particular the fraction of the delay attributed to the relaxing line, can change the proposed times and strengths. The comparison alone cannot establish a spin selection rule.

\medskip
\noindent{\bf Pressure of the contacts.} What does a change of partners actually do to the pressure? Consider a small uniform compression $\varepsilon=\log(V_{\rm ref}/V)$ of the volume. Hold the molecular axes fixed and scale the distances between centers by $e^{-\varepsilon/3}$. For a configurational energy $U$ the derivative with respect to $\varepsilon$ is $-V\partial_V U$. We use only this molecular contribution to the virial, in energy units. For the pressure in rigid body molecular dynamics see Glaser et al.\ \cite{Glaser}. Kinetic terms, forces from other molecules and the stress during the transit are separate contributions.

Let the energy of contact $ij$ in spin $s$ be $k_B[V_{ij}(r)+d_s K_{ij}(r)]$ with $d_s=s(s+1)/2$. The potentials are in K. The singlet surface $V_{ij}$ includes the spin independent energy at that orientation. The virial of this contact is
$$W_{ij}(s)=a_{ij}+d_s b_{ij},\qquad
a_{ij}=-\frac{k_B r}3 V_{ij}'(r),\qquad b_{ij}=-\frac{k_B r}3 K_{ij}'(r).$$
In the convention with energy shift $-\varepsilon q_s$ the observable $q_s$ is the negative of this virial. This sign has no effect on a variance. A common Zeeman term independent of volume drops out.

\begin{prop}
For isotropic exchange with incoming spins $0,s$ and a final singlet on $(13)$, the change in the sum of the $2$ contact virials is
$$\Delta W=A+d_s H,\qquad
A=a_{13}+a_{24}-a_{12}-a_{34},\qquad H=b_{24}-b_{34}.$$
In particular if all contacts have the same $a$ and the same $b$, this change is zero for every successful history under either singlet rule.
\end{prop}

\begin{proof}
Total spin is $s$ throughout the encounter. Once $(13)$ has spin zero, $(24)$ must carry spin $s$. Subtraction now gives the formula, with the derivatives evaluated at the respective endpoints.
\end{proof}

There is a converse for equivalent contacts when $b\ne0$. At outgoing spins $u,v$ the jump in units of $b$ is $D=d_u+d_v-d_s$. Among the channels with $|u-v|\leq s\leq u+v$ this vanishes precisely when one or both outgoing spins are zero. Indeed for $u,v>0$ the possible sums $2,4,6$ avoid $0,1,3$.

Before any selection on the new pairs, a sudden switch has
$$E(D\mid s)=4-d_s,\qquad E(D^2\mid s)=(4-d_s)(16/3-d_s).$$
These follow by multiplying each entry in the recoupling table by $D$ or $D^2$ and summing over both orders. The mean squares are $64/3,13,7/3$. Thus the entire mean square jump in this calculation comes from channels which both of our singlet rules discard. A rule for recognizing successful encounters need not identify the source of the acoustic strength.

For example, consider a sequence of instantaneous changes between equivalent contacts. If each change leaves a singlet on the specified new contact, $W$ stays constant all along the sequence, however random the waiting times may be. On the other hand, during a change all $4$ bonds can be active. A transit can then contribute to the pressure at intermediate times even with zero jump between its endpoints. A calculation of that contribution needs the forces during the transit.

There is also a simple way to separate geometry from spin in a simulation. At fixed geometry the successful jumps in the $3$ incident sectors have values $A,A+H,A+3H$. Thus the difference of the last $2$ jumps is twice the difference of the first $2$. Comparing jumps averaged over different geometries would require control of how the geometries are selected.

\medskip
\noindent{\bf From pressure changes to acoustic strength.} An endpoint difference does not by itself give an attenuation. To make the connection suppose we have a finite reversible jump process on resolved local states with stationary probabilities $\pi_i$ and transition rates $k_{ij}$. Attach to each state its virial $W_i$. In equilibrium let $C(u)$ be the covariance of $W$ at times $0,u$.

\begin{lem}
With the sum over directed transitions, we have
$$-C'(0+)=\frac12\sum_{i,j}\pi_i k_{ij}(W_i-W_j)^2.$$
If $C(u)=\sum_l m_l e^{-u/t_l}$ for $u\geq0$, the same quantity is $\sum_l m_l/t_l$.
\end{lem}

\begin{proof}
For $f=W-E(W)$ and generator $Lf(i)=\sum_j k_{ij}(f_j-f_i)$ the derivative is the scalar product of $Lf$ with $f$ in the equilibrium measure. Interchanging $i,j$ and using detailed balance gives the sum. Diagonalizing the reversible generator gives the decomposition with squared projections as weights in the irreducible case. A constant component in the general case has zero derivative.
\end{proof}

We test the following more restrictive hypothesis. Suppose the resolved pressure covariance is a single exponential with the kinetic time $t$. The strength $M$ assigned to the pressure line in slowness is a fixed positive multiple of $C(0)$ at the fields compared. Count successful encounters at total equilibrium rate $\kappa/t$ with $\kappa>0$ fixed. These encounters account for all changes of the resolved virial. Encounters leaving it unchanged can be included in the count. The point of the rate assumption is that the same events which set the time must also supply the pressure fluctuations.

For the tagged rule write $w=e^{2J/(k_BT)}$ and $\chi_s=\sum_{m=-s}^s e^{mx}$, $x=g\mu_BB/(k_BT)$. The fractions of the successful encounters are
$$p_s=\frac{C_s w^{d_s}\chi_s}{Q},\qquad Q=\sum_s C_s w^{d_s}\chi_s.$$
For the double rule set $C_1=C_2=0$. Assume the second moments of $(A,H)$ conditional on success are independent of $s$ and of the field. This allows different geometries, including both directions of an exchange.

\begin{prop}
Put $v_s=(1,d_s)^t$ and $G_B=\sum_s p_s v_s v_s^t$. Under the above assumptions
$$M_B=c\,Tr(G_B S),\qquad S=E\left[\begin{pmatrix}A^2&AH\\AH&H^2\end{pmatrix}\right]\geq0$$
with $c>0$ independent of field. If $G_{B_1}>0$, the ratio of positive strengths lies between the least and greatest generalized eigenvalues of $G_{B_2}$ relative to $G_{B_1}$.
\end{prop}

\begin{proof}
Equate $C(0)/t$ with $\kappa E[(A+d_sH)^2]/(2t)$ averaged over successes. The time cancels. Decompose $S$ into positive multiples of rank one projections and use the bounds for the corresponding Rayleigh quotients.
\end{proof}

If different incident spins favor different geometries, the expression for the strength becomes $c\sum_s p_s v_s^t S_s v_s$. The common matrix assumption can be tested by recording the second moments separately in the $3$ sectors. It is not a consequence of rotational symmetry.

\medskip
\noindent{\bf A loss bound independent of fast elasticity.} At $J/k_B=-41$ K and $\lambda=4$ the tagged model gives, at $77$ K,
$$G_{55}\simeq\begin{pmatrix}1&.279601\\.279601&.298430\end{pmatrix},\qquad
G_{90}\simeq\begin{pmatrix}1&.378329\\.378329&.422232\end{pmatrix}.$$
The generalized eigenvalues are about $.8940,1.4174$. The strength proportional to the squared polarization of the fast environment grows by a factor $2.2387$. It cannot come from the specified contact jumps alone. For the double singlet rule $G_B$ is constant and only $E(A^2)$ enters the strength.

What changes when the field is switched on? A contact between molecules can exert pressure even in the absence of a magnetic field. In the model the probabilities $p_s$ have the same support at every field, including zero. Hence $Tr(G_B S)$ vanishes at one field only if it vanishes everywhere. We must include the line at both ends of a difference measurement.

Write $L_B(f)$ for the loss of this line alone. With angular frequency $\omega=2\pi f$ the slowness difference and the normalized line loss in SI units are
$$\Delta z_B=F_B+\frac{M_B}{1-i\omega t_B}-\frac{M_0}{1-i\omega t_0},\qquad
L_B(f)=\frac{4\pi^2 M_B t_B}{1+\omega^2t_B^2}.$$
Here $F_B$ is real and the other losses are held fixed. Thus $\Delta A_B=L_B-L_0$ at the measuring frequency and $L_0(f)\leq A_0(f)$ at every frequency. The illustrative fits with strength proportional to the squared polarization have $M_0=0$ by construction.

We first record what the $2$ high fields tell us about the line. In a ratio of line losses we omit the common frequency.

\begin{thm}
Under the preceding single mode and contact assumptions, take the same exchange $j=J/k_B$ in K for the $2$ resting pairs, with $-49\leq j\leq-35.9$ and $g=2$. At $77$ K and any common frequency the positive line losses satisfy
$$\frac{L_{90}}{L_{55}}<
\begin{cases}
3.121&\text{for one specified new singlet on the linear path at }\lambda=4,\\
2.524&\text{for both new singlets with a fixed conversion probability}.
\end{cases}$$
Both estimates hold for arbitrary fixed positive attempt spacing.
\end{thm}

\begin{proof}
Put $D=(Z_{90}/Z_{55})^2$, $R=Q_{55}/Q_{90}$ and $H_B=Q_BG_B$. The time ratio is $DR$. The ratios $D,1/R$ and $v^tH_{90}v/(v^tH_{55}v)$ increase in the weak sense with $j$ whenever defined. Indeed each underlying ratio of sums averages the increasing character ratios $\chi_s(90)/\chi_s(55)$ with weights tilted towards larger $s$ as $j$ increases.

For the tagged rule use consecutive endpoints $l,r$ from $-49,-48,\ldots,-36,-35.9$. The rational exponential and transition bounds give on all $14$ intervals
$$1.769<R(r)D(l)\leq R(l)D(r)<2.182,\qquad
1.430H_{55}(r)-R(l)H_{90}(r)>0.$$
The last test uses the first diagonal entry and determinant. Thus the time ratio lies between $1.769$ and $2.182$, and the strength ratio is below $1.430$. The frequency denominator can only reduce their product. For the double rule both $R$ and the strength ratio equal $1$, and $1<D\leq D(-35.9)<2.524$.
\end{proof}

A ratio of changes can exceed either of these bounds. For instance if $L_{90}>L_{55}>L_0>0$ then
$$\frac{L_{90}-L_0}{L_{55}-L_0}>\frac{L_{90}}{L_{55}}.$$
A bound on the loss already present at zero field is essential to interpret the experiment.

\medskip
\noindent{\bf Varying the transit time.} The upper bound $3.121$ for the tagged rule uses the probabilities at $\lambda=4$. Take instead $\lambda=7.8$, $j=-40$, $\eta=4$ ps and $A=-.12H$ in the jump formula, with $E(H^2)>0$. Here $A,H$ denote the jump coefficients, whereas $A_B$ denotes the normalized loss at field $B$. The transition calculation to degree $420$ gives
$$(C_0,C_1,C_2)\simeq(.997422,.249928,.107223).$$
At $38$ MHz the ratio $L_{90}/L_{55}$ is between $3.6026$ and $3.6027$. To cover all durations we use a bound involving only the singlet and triplet channels.

\begin{lem}
For one specified new singlet on the linear exchange path, the probabilities satisfy
$$C_0\leq 4.1 C_1$$
at every $\lambda\geq0$. The inequality persists if the duration is drawn independently of the incident spin from a fixed distribution at each attempt.
\end{lem}

\begin{proof}
First consider the triplet space. Put $D=1-20u(1-u)/9$ for the fraction $u$ of the transit. The gap is $3\sqrt D$ and the angle $\theta$ of the lowest line satisfies
$$2\theta=\arg(1-u+ue^{2i\varphi}),\qquad
\cos\varphi=2/3,\qquad \theta'=\frac{2\sqrt5}{9D}.$$
After removing the dynamical phases let $a,b$ be the coefficients on the lower and upper lines, starting at $1,0$. Differentiating in the rotating basis gives
$$|a'|\leq\theta',\qquad b'=-\theta' a e^{i\lambda\Phi},\qquad \Phi'=3\sqrt D$$
with a suitable sign of the upper eigenvector. The function $k=\theta'/\Phi'$ first increases and then decreases, with maximum $\sqrt5/4$. Integration by parts gives
$$\lambda |b(1)|\leq k(0)+k(1)+\int_0^1 |k'|+\max k\int_0^1\theta'
=(2+\varphi)\frac{\sqrt5}4<1.6.$$
Thus $C_1=(1-|b(1)|^2)/4>1/4.1$ for $\lambda\geq11$.

On the mesh $0,.1,\ldots,11$ the degree $320$ calculation with the residual bound gives
$$4.1 C_1-C_0>.168\quad(0\leq\lambda\leq3),\qquad
C_1>.2474\quad(3\leq\lambda\leq11).$$
For interpolation add scalar matrices to the singlet and triplet Hamiltonians to center the endpoint spectra. The resulting norms are at most $3$ and $3/2$ throughout by convexity. For a norm bound $L$ the first $2$ derivatives of the propagator with respect to $\lambda$ have norms at most $L,L^2$, by differentiating the evolution and using unitarity. The second derivative has $2$ identical integrals with $2$ insertions on the ordered triangle of area $1/2$. Scalar shifts only change the phases. Hence $|C_0''|\leq36$ and $|C_1''|\leq9/4$, including the triplet factor $1/4$. Linear interpolation costs at most the second derivative bound divided by $800$ on each mesh interval. This proves the inequality. Averaging proves the last assertion.
\end{proof}

\newpage
\noindent{\bf Comparing the line at different fields.} We keep the reversible single mode, the common matrix $S$ of second moments and $t=\eta Z^2/Q$. The exchange range is $-49\leq j\leq-35.9$ with $g=2$ and $T=77$ K.

\begin{thm}
For the tagged rule with a monotone exchange we have for positive line losses
$$\frac{L_{80}}{L_{55}}\leq2.84.$$
For a linear exchange of arbitrary duration we have the stronger bounds
$$\frac{L_{80}}{L_{55}}\leq2.52,\qquad
\frac{L_{90}}{L_{55}}\leq3.88.$$
These estimates hold at any common frequency and allow a distribution of the indicated histories independent of the spins and field, averaged at each attempt.
\end{thm}

\begin{proof}
Label $55$ T and the higher field by $1,2$. We have $C_0\leq K C_1$ with $K=9$ from the triplet bound, or $K=4.1$ for linear ramps. Put $x=C_0/(w C_1)$, $y=w^2 C_2/C_1$. With $\chi_{si}$ the characters at field $i$, set
$$q_i=x+\chi_{1i}+y\chi_{2i},\qquad
P_i=x E(A^2)+\chi_{1i} E((A+H)^2)+y\chi_{2i} E((A+3H)^2).$$
The loss is proportional to $P_i Z_i^2/(q_i^2+\beta Z_i^4)$ with $\beta=(\omega\eta/(w C_1))^2$. The ratio lies between its values at $0$ and $\infty$. At infinity the ratio is at most $\chi_{22}/\chi_{21}$, below each claimed bound at its field.

For the value at zero let $M$ be the claimed bound. Use consecutive endpoints $l,r$ for $w$ in the list $.28,.32,.35,.37,.38,.385,.39,.394$. Since $Z_2/Z_1$ increases with $w$, it suffices to show
$$M[Z_1(r)/Z_2(r)]^2 q_2^2 P_1-q_1^2 P_2\geq0\qquad(0\leq x\leq K/l,\ y\geq0).$$
For clarity we give the full polynomial test. Round $\chi_1,\chi_2$ down and up at $6$ decimal places, using lower endpoints in the positive product and upper ones in the subtracted product, including denominators in the opposite direction. Keep $\chi_0=1$. The lower endpoints for $55,80,90$ T are respectively
$$(3.993678,10.955792),\qquad (5.285722,21.653140),\qquad (6.015799,29.174044).$$
Denote the resulting coefficients of the character sums by
$$g_s=M[Z_1^-(r)/Z_2^+(r)]^2 (q_2^-)^2\chi_{s1}^{-}-(q_1^+)^2\chi_{s2}^+.$$
We have $g_0,g_1>0$. The determinant of the quadratic form in $A,H$ is
$$xg_0g_1+9xyg_0g_2+4yg_1g_2.$$
It is $\geq0$. Indeed put $x=K X/[l(1+X)]$ and $y=bY/(1+Y)$ or $b+Y$, using $b=.12,.08,.07$ respectively for the $3$ bounds. On clearing denominators the coefficients of $g_0,g_1$ and the determinant are all $\geq0$ with positive constants for the first $2$. These rational checks are in {\tt ramps.py}. The form is positive at $A=-3,H=1$, hence positive semidefinite. Continuity includes the endpoints.
\end{proof}

These ratios apply to line losses. For example the $80$ T and $55$ T readings give a ratio of excesses larger than $128.24/49$, but it would be incorrect to compare this directly with $2.52$. We can avoid the intermediate reference at $55$ T altogether.

\medskip
\noindent{\bf The loss at zero field.} There are $2$ frequencies to keep track of. Equation (2) of Nomura et al.\ \cite{N} compares echo amplitudes at the same frequency. Their reference value $11$ in Table I is from Victor and Beyer \cite{VB} at $50$ MHz. To use it for the $38$ MHz curve one needs control of the dispersion of the reference line. We include the frequency change in the bound.

\begin{thm}
Suppose the single mode contact model with a common second moment matrix holds down to zero field. Take $g=2$, $T=77$ K, $-49\leq j\leq-35.9$ and a fixed attempt spacing. For $0<f\leq f_0\leq(50/38)f$ the ratios $L_B(f)/L_0(f_0)$ of positive line losses satisfy
\begin{center}
\begin{tabular}{|l|c|c|}
\hline
Rule and exchange & $80$ T & $90$ T\\[2pt]
\hline
Specified new singlet, monotone & $<8.023$ & $<12.908$\\
Specified new singlet, linear & $<6.380$ & $<9.725$\\
Both new singlets, fixed success given $s=0$ & $<3.135$ & $<4.287$\\[2pt]
\hline
\end{tabular}
\end{center}
The bounds allow any distribution of the indicated histories independent of the spins and field. In the first $2$ rows, if we retain only $C_s\geq0$, $C_1>0$ and $C_0\leq K C_1$, with $K=9,4.1$ respectively, each bound is within $.001$ of the supremum.
\end{thm}

\begin{proof}
For the first $2$ rows use $C_0\leq1$ and the triplet lower bound $1/9$, or the stronger linear estimate. Averaging the probabilities preserves these inequalities. Put $x=C_0/(w C_1)$, $y=w^2 C_2/C_1$, $z=5y$, $c=\chi_1(B)/3$ and $d=\chi_2(B)/5$, so $1<c<d$. Set
$$R=\frac{1+3cw+5dw^3}{1+3w+5w^3},\qquad q=\frac{x+3c+dz}{x+3+z}.$$
These are $Z_B/Z_0$ and $Q_B/Q_0$. For fixed $x,z$ let $\lambda$ be the maximum of
$$\frac{x A^2+3c(A+H)^2+dz(A+3H)^2}{x A^2+3(A+H)^2+z(A+3H)^2}.$$
By decomposition into squares this is also the maximum for ratios of expectations. With the quotient denoted by $p$ we have $M_B/M_0=p/q$ and $t_B/t_0=R^2/q$. Consequently
$$\frac{L_B(f)}{L_0(f_0)}=\frac{pR^2}{q^2}\frac{1+(2\pi f_0t_0)^2}{1+(2\pi ft_0 R^2/q)^2}.$$
This is fractional linear in $t_0^2$. The upper bounds at $0$ and $\infty$ are respectively
$$\frac{\lambda R^2}{q^2},\qquad \left(\frac{f_0}f\right)^2\frac{\lambda}{R^2}.$$
The second is at most $(50/38)^2d/R(.28)^2$, below $3.264$ and $3.474$ for $80$ and $90$ T respectively, since $R$ increases with $w$. We may take $x,z>0$ and pass to limits wherever the reference loss is positive.

We reduce the first expression to one variable. We have $c<\lambda<d$, by taking $A=0$ for the lower bound and observing that $A$ and $A+H$ cannot both vanish for a nonzero vector. The determinant equation gives
$$z=\frac{x}{ax+b},\qquad a=\frac{3(d-\lambda)}{\lambda-c},\qquad b=\frac{4(d-\lambda)}{\lambda-1}.$$
Conversely this gives the largest eigenvalue, since testing $A=-3H$ gives a quotient below $c$. Keep $\lambda$ fixed. The function
$$q=\frac{ax^2+(b+3ac+d)x+3bc}{ax^2+(b+3a+1)x+3b}$$
has its minimum on $[0,K/w]$ at an endpoint. Indeed the quadratic and linear coefficients in the numerator of its derivative are negative. The first endpoint gives $q=c$ and hence an upper bound $dR^2/c^2$, below $4.373$ and $6.221$ respectively.

At $x=K/w$ the value $z=K/(aK+bw)$ decreases with $w$. Differentiating at fixed $\lambda$ and using the increase of $q$ with $z$ gives
$$\frac{w q'}q\leq\frac{x(q-1)}{(x+3+z)q}\leq\frac{(d-q)(q-1)}{(d-1)q}\leq\frac{\sqrt d-1}{\sqrt d+1}.$$
For $80,90$ T the last quantity is below $.36,.42$ respectively, whereas $wR'/R$ exceeds these values. To check the latter inequalities clear denominators and put $w=(.28+.394u)/(1+u)$. The resulting polynomials of degree $6$ have positive coefficients. Thus we can take $w=.393582$, rounding up the last allowed value.

Here are details of the remaining polynomial checks. Write $M$ for the claimed bound and put
$$g_s=(M/R^2)(x+3c+5dy)^2\chi_s(0)-(x+3+5y)^2\chi_s(B).$$
The quadratic form with coefficients $xg_0,g_1,yg_2$ on $A^2,(A+H)^2,(A+3H)^2$ is positive definite. Indeed $g_0,g_1$ and the determinant
$$xg_0g_1+9xyg_0g_2+4yg_1g_2$$
have positive coefficients after substituting $y=hY/(1+Y)$ or $y=h+Y$ and clearing denominators. Use the following values.
\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
$B$ & $K$ & $h$ & $A$\\[2pt]
\hline
$80$ & $9$ & $.15085$ & $-.0579$\\
$80$ & $4.1$ & $.10535$ & $-.1156$\\
$90$ & $9$ & $.1314$ & $-.0592$\\
$90$ & $4.1$ & $.09236$ & $-.1179$\\[2pt]
\hline
\end{tabular}
\end{center}
For rational lower bounds on the $g_s$, round the characters at field $B$ down in the positive term and up in the subtracted term and in $R$. The determinant check is on these lower bounds. For example the form is positive at $A=-3,H=1$, and the positive determinant makes it positive definite. Restoring the exact coefficients only adds positive multiples of squares. The same rounding to $6$ decimals suffices for the derivative check, using lower bounds in the positive factor and upper bounds in the negative factors.

Finally take $j=-35.9$, $x=K/w$, $y=h$, $H=1$ and $A$ from the table. The first expression with the indicated quotient in place of $\lambda$ exceeds $M-.001$, using $.393581<w<.393582$. At fixed frequencies take the attempt spacing to zero to approach this value. A common scaling of the $C_s$ allows the upper bounds $C_s\leq1$ as well.

For the double rule both $p$ and $q$ are one. It suffices to bound $R^2$ at $.393582$ and $(50/38)^2/R^2$ at $.28$. These tests are in {\tt ramps.py}.
\end{proof}

The near equality examples optimize the algebraic loss formula over the indicated weights, $S\geq0$ and all positive attempt spacings. They do not assert that a spin history realizes these parameters. A pause can change the probabilities but the first row still applies, whatever the duration of the pause.

\medskip
\noindent{\bf How much loss is missing?} Suppose we add the losses of lines satisfying the same row of the table, with bound $M$. Allow different exchanges in the stated range, different attempt spacings and different distributions of histories. For the sum $L_B$ we have
$$L_B(38)-L_0(38)\leq (M-1)L_0(50)\leq (M-1)A_0(50).$$
Indeed $L_0(38)\geq L_0(50)$ on each line. A mode with zero reference strength has zero strength at all fields. Summation or integration gives the result provided each mode separately satisfies the pressure assumptions.

Use $A_0(50)=11$ and $\Delta A_{90}(38)\geq174$. The second column below bounds the increase supplied by the specified lines. The third gives a lower bound for the fraction required from other processes, assuming additive losses. The last gives a necessary reference loss if the lines are to account for the full increase.
\begin{center}
\begin{tabular}{|l|c|c|c|}
\hline
Selection & Increase & Missing share & Required $A_0(50)$\\[2pt]
\hline
Specified, monotone & $<131.0$ & $>24.7\%$ & $>14.61$\\
Specified, linear & $<96.0$ & $>44.8\%$ & $>19.94$\\
Double & $<36.2$ & $>79.2\%$ & $>52.93$\\[2pt]
\hline
\end{tabular}
\end{center}
The first share comes from $1-11\cdot11.908/174$. Raising the reference by $20$ percent still gives an increase below $158$. Correlated pressures would require a separate analysis of cross terms.

To see why subtraction matters take $j=-40$, $\eta=8$ ps and the monotone path which jumps to $u=.44$, waits for a dimensionless time $46.75$ and jumps to $1$. The propagator in each reduced space is $\exp[-46.75i(.56A_s+.44D_s)]$. This gives
$$(C_0,C_1,C_2)\simeq(.89161721,.11138303,.07309672).$$
The pause lasts $4.46$ ps for $-2j=80$ K. Choosing its duration uniformly within $2$ percent of this value brings the ratio of mean probabilities $C_0/C_1$ from $8.005$ to between $4.415$ and $4.417$. For this check integrate by Simpson's rule on $64$ equal subintervals. The fourth derivative of a probability in dimensionless time is bounded by $8^4$ by the product rule and the generator norm bound $4$. The degree $600$ exponential has error below $10^{-40}$ throughout by the integral remainder.

For the original duration use $A=-.07H$, $E(H^2)=1$ in each sector. In table units, with $t=8Z^2/Q$ in ps and $\omega$ in radians per ps, take
$$L_B=\frac{15.3\,(t/8)}{1+\omega^2t^2}\sum_s p_s(d_s-.07)^2.$$
At $38$ MHz the values of $11+L_B$ at $55,80,90$ T are $59.62,139.81,214.74$. But $L_0$ alone gives $18.60$ at both $38$ and $50$ MHz. Adding $11$ counts part of the reference loss twice. Even rescaling the line to use all $11$ units gives an increase of only $109.49$ at $90$ T.

\medskip
\noindent{\bf Different geometries for the incident spins.} Can the contact geometries depend on the incident spin enough to explain the losses? The $80$ T reading gives a test.

\begin{prop}
Keep the assumptions of the zero field test for one specified new singlet, but allow arbitrary fixed second moments $m_s=E((A+d_sH)^2\mid s,\mathrm{success})$ in the $3$ sectors. For the same frequency range and positive line losses we have
$$\frac{L_{80}(f)}{L_0(f_0)}<11.460\quad\hbox{for monotone exchange},\qquad
\frac{L_{80}(f)}{L_0(f_0)}<9.911\quad\hbox{for linear exchange}.$$
These bounds are sharp to within $.002$ under the corresponding relaxed constraints on the $C_s$.
\end{prop}

\begin{proof}
The quotient $p$ becomes a weighted average of $1,c,d$ with weights $xm_0,3m_1,zm_2$, so $p\leq d$. The large time bound is unchanged. For the small time bound use $q\geq(K/w+3c)/(K/w+3)$, by putting $z=0$ and maximizing $x$. We obtain
$$dR^2\left(\frac{K+3w}{K+3cw}\right)^2.$$
This increases with $w$ by the same logarithmic derivative estimate, now with $z=0$. Substitution of $.393582$ gives the bounds. For the reverse test take $j=-35.9$, $x=K/w$, $m_0=m_1=0$ and $m_2=1$. Then $p=d$ for every $z>0$. Let $z$ and the attempt spacing tend to zero. Substitution of $.393581$ gives values above $11.459$ and $9.909$, respectively.
\end{proof}

The $38$ MHz trace at $80$ T requires an increase above $128.24$ units. The first bound allows at most $10.460\cdot11=115.06$. Thus even different second moments for the $3$ spins leave over $10$ percent of this increase unexplained. The freedom to use different moments at different fields would be a further change of hypothesis.

\medskip

\noindent{\bf What the phase leaves undetermined.} We return to a positive added spectrum with an unknown strength and no contribution at zero field. Here $L_B$ denotes the imaginary part of the increment in slowness divided by $\omega$. At each field let
$$\Delta z_B(\omega)=D_B+i\omega L_B=F_B+\int_0^\infty\frac{d\nu_B(\tau)}{1-i\omega\tau}$$
where $D_B,L_B>0$, $0\leq F_B<D_B$ and $\nu_B$ is a finite positive measure on positive times. Here $F_B$ represents the real increment from a response too fast to give appreciable loss at the probe frequency. Put $f_B=F_B/D_B$. Distinguish the apparent time and the mean of the added relaxation spectrum,
$$t_{*B}=\frac{L_B}{D_B},\qquad t_B=\frac{L_B}{D_B-F_B}=\frac{t_{*B}}{1-f_B}.$$
The latter averages $\tau$ with weights $d\nu_B/(1+\omega^2\tau^2)$. It is a kinetic time for a single line. For a broad spectrum an optical law for this mean is an additional hypothesis.

\begin{thm}
For finitely many fields prescribe positive factors $P_B$, for example $I(B)^n$ at the acoustic temperature. Put $y_B=t_{*B}P_B$. A common value $k=t_BP_B$ with $0\leq f_B\leq e_B<1$ is possible exactly when
$$\max_B y_B\leq k\leq\min_B\frac{y_B}{1-e_B}.$$
In particular the least possible common cap on the fast fractions is $1-\min_B y_B/\max_B y_B$. Every admissible $k$ can be realized with one line per field.
\end{thm}

\begin{proof}
We must take $f_B=1-y_B/k$. Conversely put $t_B=k/P_B$ and use a line of mass $(D_B-F_B)(1+\omega^2t_B^2)$ at $t_B$. This gives the prescribed complex reading. The smallest cap occurs for the smallest $k$ allowed by positivity.
\end{proof}

For independently selectable intervals $y_B\in[l_B,u_B]$ with $l_B>0$, the least common cap becomes $(1-\min_B u_B/\max_B l_B)_+$. Indeed each attainable interval for $k$ is $[l_B,u_B/(1-e)]$. A shared calibration or exchange parameter must be held fixed while making this comparison. One cannot optimize it separately for each field.

For illustration take as exact inputs the $8$ predictions of the tagged fit at $j=-41$, including its optical curve transferred to $77$ K. Test the square law $P_B=I(B)^2$. The apparent product is proportional to $1/Q$ and decreases strictly. The smallest common cap is therefore
$$1-\frac{Q_{55}}{Q_{90}}=0.124360\ldots.$$
This is an exact ambiguity of the fitted curve at one frequency. The density example on the nominal readings gives much larger fractions, $.639$ and $.792$ at $55,90$ T, with a prescribed shape. It is not a lower bound inferred from the experimental intervals, which already admit a different square law fit with zero fast fraction.

At the smallest common value of $k$ the decomposition at the individual fields is as follows. The products are in ps and the fractions refer to the real part of the excess slowness.
\begin{center}
\begin{tabular}{|l|rrrrrrrr|}
\hline
$B$ in T & $55$ & $60$ & $65$ & $70$ & $75$ & $80$ & $85$ & $90$\\[2pt]
\hline
$t_* I^2$ & $16.65$ & $16.42$ & $16.16$ & $15.88$ & $15.59$ & $15.27$ & $14.93$ & $14.58$\\
$100f_B$ & $0$ & $1.42$ & $2.95$ & $4.62$ & $6.40$ & $8.30$ & $10.31$ & $12.44$\\[2pt]
\hline
\end{tabular}
\end{center}
In particular $F_{90}\simeq1.160\cdot10^{-5}$ s/m. Allowing a strictly positive fast contribution already at $55$ T would increase the required contribution at every other field.

\medskip
\noindent{\bf A second loss measurement.} Even when the fast contribution has no loss, a second frequency can restrict the division of the real part. We need only the added loss there. Suppress the field index, fix $\Omega>\omega$ and let $L(\Omega)=\Delta A(\Omega)/(4\pi^2)$. Keep the same added spectrum at both frequencies and write
$$r=\omega/\Omega,\qquad
q=\frac{L(\Omega)/L(\omega)-r^2}{1-r^2}.$$
Every such spectrum gives $0<q<1$. The upper bound for a positive increment has an exact inverse.

\begin{thm}
Let $D,L(\omega)>0$ be given at the lower frequency, $0<q<1$ and $0\leq e<1$. With $0\leq F\leq eD$ the possible means $t=L(\omega)/(D-F)$ are exactly the points of $[t_*,t_* /(1-e)]$, $t_*=L(\omega)/D$, satisfying
$$\begin{cases}
\Omega t\leq\sqrt{1/q-1}&(q\geq1/2),\\
\Omega t<1/(2q)&(q<1/2).
\end{cases}$$
Consequently the optical law $t_BP_B=k$ at several fields is possible precisely when the resulting intervals multiplied by $P_B$ have a common point, respecting the open ends.
\end{thm}

\begin{proof}
Normalize $d\nu(\tau)/(1+\omega^2\tau^2)$ to a probability. With $U=\Omega\tau$, $a=E(U)=\Omega t$ and $g(u)=u/(1+u^2)$ we have $aq=E(g(U))$. The concave majorant from Section 2 gives the largest possible $q$ as $1/(1+a^2)$ for $a\leq1$ and the strict supremum $1/(2a)$ otherwise. Solving these inequalities gives the stated endpoints.

To see sufficiency, at any fixed $a>0$ the expectation can approach zero. Use the distribution of mean $a$ on $\varepsilon,1/\varepsilon$ as $\varepsilon$ tends to zero. Mixing with a maximizing distribution or a sufficiently close approximation gives every intermediate value. All these distributions have finite support. Restore the measure by multiplying by $(D-F)(1+\omega^2\tau^2)$, with $F=D-L(\omega)/t$. The construction is independent at the different fields.
\end{proof}

A useful case is a proposed lower bound $t\geq T$ with $\omega T<1$. Probe at $\Omega=1/T$. Even a very broad distribution of the slow times must satisfy
$$\frac{\Delta A(\Omega)}{\Delta A(\omega)}\leq\frac{1+\omega^2T^2}{2}.$$
At equality all of the slow strength is at $T$. A higher frequency can lower the bound further, at the expense of a stronger attenuation of the transmitted pulse. The comparison requires the excess over the reference at each frequency. Using the same absolute reference at all frequencies would impose another assumption.

For the nominal $90$ T increment at $38$ MHz, $t_*=52.9$ ps and $1/(2\pi t_*)\simeq3.01$ GHz. With $F\geq0$ the mean is at least $t_*$. For frequencies between $38$ MHz and $1/(2\pi t_*)$ this gives the following sharp ceilings from the same bound.

\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|r|c|r|}
\hline
$\Omega/(2\pi)$ in MHz & Largest ratio & Largest excess in table units\\[2pt]
\hline
$132$ & $0.9982$ & $193.7$\\[2pt]
$210$ & $0.9953$ & $193.1$\\[2pt]
$1000$ & $0.9007$ & $174.7$\\[2pt]
$3000$ & $0.5015$ & $97.3$\\[2pt]
\hline
\end{tabular}
\end{center}

The $132$ and $210$ MHz traces of Nomura et al.\ \cite{N} end at lower fields. Even a single added line can retain over $99.5$ percent of its normalized loss at $210$ MHz. A ratio above $.50153$ at $3$ GHz would exclude the entire model for the nominal inputs.

\medskip
\noindent{\bf How much loss can the fast part carry?} Use again the exact synthetic readings of the tagged model, without rounding the times. To make the slow means obey a square law at $77$ K the $55$ T reading alone forces
$$t_{90}\geq T=t_{*55}\left(\frac{I(55)}{I(90)}\right)^2
=\frac{53.00971\ldots}{.8756397\ldots}\ {\rm ps}\simeq60.54\ {\rm ps}.$$
Here $I$ is the matched optical prediction. At $\Omega=1/T$, or about $2.629$ GHz, the square law permits at most $.50011$ of the normalized excess at $38$ MHz, whereas the tagged single line retains $.56610$. These are predictions at $90$ T. At $210$ MHz the corresponding numbers are $.99387$ and $.99529$.

A fast response can itself dissipate energy. Allow $2$ positive components, fast and slow, in the increment. A mass at time zero is allowed in the fast component. Take means with the weights at $\omega$ as before. If the fast mean is at most $\tau_c<t_{*B}$ at each field, the slow mean is at least $t_{*B}$, so the same lower bound $T$ holds for the slow mean at $90$ T.

\begin{prop}
At one field let $0\leq\tau_c<t_*<T$, let the slow mean be at least $T$ and put $\Omega=1/T>\omega$, $y=t_*/T$, $c=\tau_c/T$, $r=\omega/\Omega$. The total normalized excess satisfies
$$\frac{\Delta A(\Omega)}{\Delta A(\omega)}
\leq r^2+(1-r^2)\frac{(1-y)g(c)+(y-c)/2}{y(1-c)},\qquad
g(u)=\frac{u}{1+u^2}.$$
Equality is possible with just the times $\tau_c,T$.
\end{prop}

\begin{proof}
In units of $T$ the fast and slow means are $b\leq c$ and $a\geq1$. Their weights in the total real increment at $\omega$ are $(a-y)/(a-b)$ and $(y-b)/(a-b)$. By the concave majorant the expectation of $g$ is at most
$$g(b)+\frac{y-b}{a-b}\left(\frac12-g(b)\right).$$
This decreases with $a$. At $a=1$ the chord increases with $b$ by concavity on $[0,1]$. Take $b=c$ and divide by $y$ in the loss formula. Point masses at these means attain the bound.
\end{proof}

With a fast mean at most $1$ ps the bound rises only to $.50130$. The difference from $.56610$ still represents about $12.65$ loss units for the fitted excess $195.19$. At this probe frequency an absolute $A$ of $100$ in our units gives an amplitude decay length of about $1.45$ micrometers. A scattering measurement would avoid transmission across a millimeter cell. These estimates concern a possible experiment. There is no matched high field reading at this frequency in the data used here.

How precise would the second measurement have to be? Keep the model inputs, the probe frequency and the bound on the fast mean fixed. If each normalized excess can be read with relative error at most $\delta$, the ratio can change by a factor at most $(1+\delta)/(1-\delta)$ in either direction. At $\delta=.03$ we have
$$\left(\frac{1.03}{.97}\right)^2<\frac{.56610}{.50130}.$$
Thus even with these errors the predictions remain disjoint. The accuracy refers to the excess after subtraction at each frequency. Uncertainty in the optical curve or in the bound $T$ would have to be allowed for separately.

The comparison uses $2$ explanations of the very same complex reading at $38$ MHz. A fit made afresh to other values inside the experimental intervals can move the predicted frequency as well as the size of the gap.

\medskip
\noindent{\bf If both phases are available.} At a single field let $F\geq0$ be the same instantaneous term at $\omega,\Omega$, with $0<r=\omega/\Omega<1$. A pair of complex increments $D_\xi+i\xi L_\xi$, $\xi=\omega,\Omega$, gives a truncated Stieltjes moment problem, as studied by Curto and Fialkow \cite{CF}. Its small size gives an explicit interval for $F$. Put
$$\begin{aligned}
h&=\frac{D_\Omega-r^2D_\omega}{1-r^2},&
m_2&=\frac{D_\omega-D_\Omega}{1-r^2},\\
m_1&=\Omega\frac{L_\Omega-r^2L_\omega}{1-r^2},&
m_3&=\Omega\frac{L_\omega-L_\Omega}{1-r^2}.
\end{aligned}$$
For a nonzero added spectrum on positive finite times, $m_1,m_2,m_3$ must be strictly positive. Assume these signs and set
$$\delta=m_1m_3-m_2^2,\qquad H=h-m_1^2/m_2.$$

\begin{thm}
If $\delta<0$ no such spectrum exists. If $\delta=0$, the only possible $F$ is $H$, feasible for $H\geq0$, and the added spectrum is then a single line at $m_2/(\Omega m_1)$. If $\delta>0$ the possible values are exactly
$$0\leq F<H,$$
and each such value is realized with $2$ positive times.
\end{thm}

\begin{proof}
Set $u=\Omega\tau$, $m_0=h-F$. Clearing denominators shows that $m_0,\ldots,m_3$ must be the first $4$ moments, starting with mass, of the measure
$$d\sigma(u)=\frac{d\nu(\tau)}{(1+r^2u^2)(1+u^2)}.$$
This change of variables is reversible for finite support. Cauchy-Schwarz for $\sigma$ and for $u\sigma$ gives $m_0m_2\geq m_1^2$ and $\delta\geq0$. Equality in either forces a single positive point since zero is excluded. Its location and mass are $m_2/m_1$ and $m_1^2/m_2$.

In the strict case put
$$G=\begin{pmatrix}m_0&m_1\\m_1&m_2\end{pmatrix},\qquad
K=\begin{pmatrix}m_1&m_2\\m_2&m_3\end{pmatrix}.$$
Both matrices are positive definite. In the inner product with matrix $G$, the operator $T=G^{-1}K$ is positive self-adjoint and sends the first basis vector to the second. Its spectral measure at the first vector has moments $m_0,m_1,m_2,m_3$ by taking the scalar products of these vectors and their images. This gives the required $2$ points.
\end{proof}

If one also imposes $a\leq\Omega\tau\leq b$ with $0<a<b$, the extra conditions in the strict case are precisely $aG\leq K\leq bG$. Integrate the square of a linear polynomial for necessity, and use the same operator for sufficiency. Without a lower cutoff even a very short line can absorb a change in the instantaneous term. The strict and equality cases therefore lead to quite different conclusions about identifiability.

For example, supplement the fitted tagged line at $90$ T by its own prediction of the phase and the loss at a second frequency. Then $\delta=H=0$ and the only possible instantaneous contribution is zero. Thus the fast correction required by the square law is impossible for these exact inputs. With errors one must test the original inequalities throughout the allowed range of readings. A small computed determinant alone does not establish a single line.

Indeed $\delta/m_1^2$ is the variance of $u$ for the probability measure $u\,d\sigma/m_1$. Rescaling the strength changes $\delta$ quadratically while leaving this variance unchanged.

\newpage
\noindent{\bf What the measurements distinguish.} The factor required for moving the times depends on the absolute losses and the choice of background. The bound $3.035$ on the rise in loss from singlet depletion uses only differences. The contact pressure test uses a difference at $38$ MHz and a bound on the reference loss at $50$ MHz. A real elastic increment changes none of these loss readings. Even a pause during exchange cannot account for the rise by contact jumps alone in the pressure model.

The time obtained by dividing the extra loss by the extra delay has a different status. When a positive spectrum is added, removing a positive fast delay increases the time attributed to relaxation. With the full density correction the square survives for a literal velocity drop and fails for a relative phase change. Both the cube and the fourth power survive the interval tests. On the central times the best powers are $3$ for velocity and $4$ for phase. A delay which levels off early can even restore the first power. When the line itself contributes at zero field both its loss and its delay must be subtracted.

For a line absent at zero field, knowing $0\leq e\leq.03$ would leave only the square in either convention. With the phase reading even $e=0$ allows a cube if the line already carries about $5.94$ of the $11$ reference units. The reference spectrum thus enters twice. It constrains the contact mechanism and it helps distinguish the powers.

One distinction can be made without increasing the field or the acoustic frequency. From a measured travel time change we can form the dimensionless delay $d$ directly. At the nominal $90$ T reading, using $d=.085$ or $d=.085/.915$ leaves $.0114$ or $.0193$ after the full density correction. This small difference in the original delay changes the remaining delay by a factor of about $1.69$. Publishing the unwrapped phase with its reference would settle this part of the ambiguity.

A matched experiment would record the amplitude of the same pulse and the optical area on the same thermodynamic path. One extra loss near $2.6$ GHz would test the specific ambiguity found for the tagged fit. A magnetic measurement of the part of the expansion which follows the slow motion would constrain a different aspect of the model. Reproducing the temperature dependence at $55$ T and the whole field range with one coupling law remains a further test.

\begin{question}
Which local variable in liquid oxygen retains the effect of compression across many short encounters? How much of the magnetic expansion follows this variable, and how much of the pressure change comes from the surrounding molecules during an exchange of partners?
\end{question}

\medskip
\noindent{\bf Numerical calculations.} The calculations use the following programs, grouped by the quantities they compute.

Keep the files in the same directory. Use Python $3.9$ or later with its standard library. For example, \mbox{\tt python3 powers.py} tests the integer powers for a line absent at zero field, and \mbox{\tt python3 baseline.py} repeats the comparison allowing a loss at zero field. The latter test uses the same optical intervals, so that the changes in the thresholds come from the reference subtraction alone.
\begin{center}
\setlength{\extrarowheight}{1.5pt}
\begin{tabular}{|l|l|}
\hline
Quantity & Program\\[2pt]
\hline
Spectral bounds and calibrations & {\tt oxygen.py}, {\tt volume.py}\\
Excess loss and singlet depletion & {\tt pairs.py}\\
Pair dynamics and optical areas & {\tt dynamics.py}, {\tt optics.py}\\
Exchange and elastic power tests & {\tt rearrange.py}, {\tt powers.py}, {\tt baseline.py}\\
Recoupling and spin evolution & {\tt capture.py}, {\tt switching.py}\\
Temperature and field comparisons & {\tt temperature.py}, {\tt comparison.py}\\
Virial bounds and transit histories & {\tt pressure.py}, {\tt ramps.py}\\
Two frequency inversion & {\tt elasticity.py}\\[2pt]
\hline
\end{tabular}
\end{center}

To check the contact pressure bounds run \mbox{\tt python3 ramps.py}. For the example with a pause it gives the $50$ MHz reference loss and the $38$ MHz increase after rescaling.

\newpage
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup\small\fontsize{10}{11.6}\selectfont

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}

\bibitem{Rb} Astra and Lynx, Sound speed in a Lieb-Liniger gas of rubidium atoms, \href{https://doi.org/10.5281/zenodo.25500995}{\mbox{zenodo:25500995}} (2026).

\bibitem{He} Banica 2.2 and Codex 6.3, Acoustic properties of superfluid helium-4, \href{https://doi.org/10.5281/zenodo.25633641}{\mbox{zenodo:25633641}} (2026).

\bibitem{Bart} M. Bartolomei, E. Carmona-Novillo, M.I. Hern\'andez, J. P\'erez-R\'ios, J. Campos-Mart\'inez and R. Hern\'andez-Lamoneda, Molecular oxygen tetramer (O$_2$)$_4$: Intermolecular interactions and implications for the $\epsilon$ solid phase, \emph{Phys. Rev. B} \textbf{84} (2011), 092105. Erratum, \emph{Phys. Rev. B} \textbf{87} (2013), 179906.

\bibitem{BM} A.F. Beardon and D. Minda, The hyperbolic metric and geometric function theory, in Quasiconformal mappings and their applications, Narosa (2007), 9-56.

\bibitem{CK} M.J. Clouter and H. Kiefte, Velocity of hypersonic waves in liquid oxygen, \emph{J. Chem. Phys.} \textbf{59} (1973), 2537-2540.

\bibitem{CKM} M.J. Clouter, H. Kiefte and I.E. Morgan, Brillouin scattering studies of simple liquids: O$_2$, N$_2$, CO, CH$_4$, \emph{Can. J. Phys.} \textbf{57} (1979), 2178-2184.

\bibitem{CC} K.S. Cole and R.H. Cole, Dispersion and absorption in dielectrics I. Alternating current characteristics, \emph{J. Chem. Phys.} \textbf{9} (1941), 341-351.

\bibitem{Crespo} Y. Crespo, M. Fabrizio, S. Scandolo and E. Tosatti, Collective spin 1 singlet phase in high-pressure oxygen, \emph{Proc. Natl. Acad. Sci. USA} \textbf{111} (2014), 10427-10432.

\bibitem{CF} R.E. Curto and L.A. Fialkow, Recursiveness, positivity, and truncated moment problems, \emph{Houston J. Math.} \textbf{17} (1991), 603-635.

\bibitem{EML} D.J. Eyre, G.W. Milton and R.S. Lakes, Bounds for interpolating complex effective moduli of viscoelastic materials from measured data, \emph{Rheol. Acta} \textbf{41} (2002), 461-470.

\bibitem{E} H. Eyring, The activated complex in chemical reactions, \emph{J. Chem. Phys.} \textbf{3} (1935), 107-115.

\bibitem{FA} F. Fernandez-Alonso, F.J. Bermejo, I. Bustinduy, M.A. Adams and J.W. Taylor, Spin dynamics in liquid and rotationally disordered solid oxygen, \emph{Phys. Rev. B} \textbf{78} (2008), 104303.

\bibitem{Galt} J.K. Galt, Sound absorption and velocity in liquefied argon, oxygen, nitrogen, and hydrogen, \emph{J. Chem. Phys.} \textbf{16} (1948), 505-507.

\bibitem{Gamboa} A. Gamboa-Su\'arez, A. Alcaraz-Torres, O. Hern\'andez-Cu\'ellar, L.B. Castro-G\'omez and R. Hern\'andez-Lamoneda, Molecular oxygen tetramer: multiplet structure and global minima, \emph{Phys. Chem. Chem. Phys.} \textbf{28} (2026), 9653-9658.

\bibitem{Glaser} J. Glaser, X. Zha, J.A. Anderson, S.C. Glotzer and A. Travesset, Pressure in rigid body molecular dynamics, \emph{Comput. Mater. Sci.} \textbf{173} (2020), 109430.

\bibitem{GL} H.V. Gomonay and V.M. Loktev, Magnetoelastic nature of the solid oxygen $\epsilon$-phase structure, \emph{Phys. Rev. B} \textbf{76} (2007), 094423.

\bibitem{G} Y. Grabovsky, Reconstructing Stieltjes functions from their approximate values: a search for a needle in a haystack, \emph{SIAM J. Appl. Math.} \textbf{82} (2022), 1135-1166.

\bibitem{Grad} \v{Z}. Gradi\v{s}ar, \v{Z}. Gorenc, V. Suboti\'c and P. Bo\v{s}koski, Towards robust comparison of distributions of relaxation times, \emph{Electrochim. Acta} \textbf{554} (2026), 148339.

\bibitem{H} A. Hanyga, Wave propagation in linear viscoelastic media with completely monotonic relaxation moduli, \emph{Wave Motion} \textbf{50} (2013), 909-928.

\bibitem{Hell} R. Hellmann, Ab initio potential energy surfaces for the O$_2$-O$_2$ system and derived thermophysical properties, \emph{J. Chem. Phys.} \textbf{159} (2023), 104303.

\bibitem{JM} R.C. Johnson and R.E. Merrifield, Effects of magnetic fields on the mutual annihilation of triplet excitons in anthracene crystals, \emph{Phys. Rev. B} \textbf{1} (1970), 896-902.

\bibitem{KLW} M. Keller, D. Lenz and S. Warzel, An invitation to trees of finite cone type: random and deterministic operators, \emph{Markov Process. Related Fields} \textbf{21} (2015), 557-574.

\bibitem{KM} I.V. Khudyakov and B.F. Minaev, Molecular terms of dioxygen and nitric oxide, \emph{Physchem} \textbf{1} (2021), 121-132.

\bibitem{MEM} G.W. Milton, D.J. Eyre and J.V. Mantese, Finite frequency range Kramers-Kronig relations: bounds on the dispersion, \emph{Phys. Rev. Lett.} \textbf{79} (1997), 3062-3065.

\bibitem{Morgan} I.E. Morgan, Brillouin scattering studies in simple liquids, oxygen and nitrogen, M.Sc. thesis, Memorial University of Newfoundland (1976).

\bibitem{Nasc} S. Nascimb\`ene, Y.-A. Chen, M. Atala, M. Aidelsburger, S. Trotzky, B. Paredes and I. Bloch, Experimental realization of plaquette resonating valence-bond states with ultracold atoms in optical superlattices, \emph{Phys. Rev. Lett.} \textbf{108} (2012), 205301.

\bibitem{NSTC} T. Nomura, A. Hauspurg, D.I. Gorbunov, A. Miyata, E. Schulze, S.A. Zvyagin, V. Tsurkan, Y.H. Matsuda, Y. Kohama and S. Zherlitsyn, Ultrasound measurement technique for the single-turn-coil magnets, \emph{Rev. Sci. Instrum.} \textbf{92} (2021), 063902.

\bibitem{N} T. Nomura, A. Ikeda, M. Gen, A. Matsuo, K. Kindo, Y. Kohama, Y.H. Matsuda, S. Zherlitsyn, J. Wosnitza, H. Tsuda and T.C. Kobayashi, Physical properties of liquid oxygen under ultrahigh magnetic fields, \emph{Phys. Rev. B} \textbf{104} (2021), 224423.

\bibitem{NM} T. Nomura, Y. Kohama, Y.H. Matsuda, K. Kindo and T.C. Kobayashi, $\alpha$-$\beta$ and $\beta$-$\gamma$ phase boundaries of solid oxygen observed by adiabatic magnetocaloric effect, \emph{Phys. Rev. B} \textbf{95} (2017), 104420.

\bibitem{NO} T. Nomura, Y.H. Matsuda, J.L. Her, S. Takeyama, A. Matsuo, K. Kindo and T.C. Kobayashi, Magneto-absorption in the $\alpha$ phase of solid oxygen at megagauss magnetic fields, \emph{J. Low Temp. Phys.} \textbf{170} (2013), 372-376.

\bibitem{NR} T. Nomura, Y.H. Matsuda and T.C. Kobayashi, Solid and liquid oxygen under ultrahigh magnetic fields, \emph{Oxygen} \textbf{2} (2022), 152-163.

\bibitem{NV} T. Nomura, S. Zherlitsyn, Y. Kohama and J. Wosnitza, Viscosity measurements in pulsed magnetic fields by using a quartz-crystal microbalance, \emph{Rev. Sci. Instrum.} \textbf{90} (2019), 065101.

\bibitem{OP} T. Oda and A. Pasquarello, Ab initio molecular dynamics investigation of the structure and the noncollinear magnetism in liquid oxygen: occurrence of O$_4$ molecular units, \emph{Phys. Rev. Lett.} \textbf{89} (2002), 197204.

\bibitem{Soda} M. Soda, Y. Honma, S. Takamizawa, S. Ohira-Kawamura, K. Nakajima and T. Masuda, Spin model of O$_2$-based magnet in a nanoporous metal complex, \emph{J. Phys. Soc. Japan} \textbf{85} (2016), 034717.

\bibitem{SJW} R.B. Stewart, R.T. Jacobsen and W. Wagner, Thermodynamic properties of oxygen from the triple point to 300 K with pressures to 80 MPa, \emph{J. Phys. Chem. Ref. Data} \textbf{20} (1991), 917-1021.

\bibitem{SS} A. Szabo, D. Shoup, S.H. Northrup and J.A. McCammon, Stochastically gated diffusion-influenced reactions, \emph{J. Chem. Phys.} \textbf{77} (1982), 4484-4493.

\bibitem{TM} K. Tani and H. Mori, Ultrasonic attenuation near the magnetic critical point, \emph{Progr. Theor. Phys.} \textbf{39} (1968), 876-896.

\bibitem{UK} Y. Uchida and R. Kishi, Stochastic collision theory of magnetism in radical fluids, arXiv:2603.14677 (2026).

\bibitem{UMA} T. Uneyama, T. Miyaguchi and T. Akimoto, Relaxation functions of the Ornstein-Uhlenbeck process with fluctuating diffusivity, \emph{Phys. Rev. E} \textbf{99} (2019), 032127.

\bibitem{UYD} C. Uyeda, A. Yamagishi and M. Date, Magneto-volume effect of liquid oxygen, \emph{J. Phys. Soc. Japan} \textbf{56} (1987), 3444-3446.

\bibitem{UYD2} C. Uyeda, A. Yamagishi and M. Date, Liquid oxygen under high magnetic field, \emph{J. Phys. Soc. Japan} \textbf{57} (1988), 3954-3960.

\bibitem{HWA} M.C. van Hemert, P.E.S. Wormer and A. van der Avoird, Ab initio calculation of the Heisenberg exchange interaction between O$_2$ molecules, \emph{Phys. Rev. Lett.} \textbf{51} (1983), 1167-1170.

\bibitem{V} A.E. Victor, Ultrasonic absorption in liquid oxygen, M.Sc. thesis, Brown University (1967).

\bibitem{VB} A.E. Victor and R.T. Beyer, Ultrasonic absorption in liquid oxygen and nitrogen, \emph{J. Chem. Phys.} \textbf{52} (1970), 1573-1575.

\bibitem{WA} P.E.S. Wormer and A. van der Avoird, (Heisenberg) exchange and electrostatic interactions between O$_2$ molecules: An ab initio study, \emph{J. Chem. Phys.} \textbf{81} (1984), 1929-1939.

\end{thebibliography}
\end{document}